\documentclass[reqno,oneside]{amsart}
\usepackage[a4paper]{geometry}
\usepackage{tikz}
\usepackage{float}
\usetikzlibrary{decorations.markings}

\usepackage{graphicx}
\usepackage{centernot}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{needspace}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Complemented Subspaces of Lp and the Bourgain-Rosenthal-Schechtman Index},
    pdfauthor={Gang Cai, Jinghao Huang, Longfa Sun, Bentuo Zheng}}
\ifdefined\pdfglyphtounicode
\input{glyphtounicode}
\fi

\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{remark}[theorem]{Remark}

\theoremstyle{definition}
\newtheorem{problem}[theorem]{Problem}
\newtheorem{example}[theorem]{Example}

\newcommand{\E}{\mathbb E}
\newcommand{\N}{\mathbb N}

\newcommand{\K}{\mathbb K}

\newcommand{\cc}{\mathfrak c}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\byeq}[2]{\overset{\text{\hyperref[#1]{\textup{(\ref*{#1})}}}}{#2}}
\newcommand{\byres}[3]{\overset{\text{\hyperref[#2]{\textup{#1~\ref*{#2}}}}}{#3}}
\newcommand{\comp}{\mathrel{\stackrel{c}{\hookrightarrow}}}
\newcommand{\one}{\mathbf 1}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\B}{\mathcal B}

\newcommand{\I}{\mathcal I}
\newcommand{\Ainf}{[\N]^\infty}

\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\ran}{ran}

\newcommand{\D}{\mathcal D}
\newcommand{\Lp}{L_p[0,1]}

\newcommand{\R}{\mathbb R}
\newcommand{\pr}{\mathbb P}

\title[Complemented subspaces of $L_p$ and the BRS index]{Complemented subspaces of $L_p$\\
and the Bourgain--Rosenthal--Schechtman index}

\author{Gang Cai}
\address[Gang Cai]{School of Mathematical Sciences, Chongqing Normal University,
	Chongqing 401331, China}
\email{caigang-aaaa@163.com}

\author{Jinghao Huang}
\address[Jinghao Huang]{Institute for Advanced Study in Mathematics,
	Harbin Institute of Technology, Harbin 150001, China}
\email{jinghao.huang@hit.edu.cn}

\author{Longfa Sun}
\address[Longfa Sun]{School of Mathematics and Physics, North China Electric Power University, Baoding 071003, China}
\email{sun.longfa@ncepu.edu.cn}

\author{Bentuo Zheng}
\address[Bentuo Zheng]{School of Mathematical Sciences, Hebei Normal University, Shijiazhuang 050016, China}
\email{bentuo@gmail.com}

\thanks{Gang Cai is supported by the National Natural Science
	Foundation of China (grant no. 12571141) and the Natural Science Foundation of Chongqing (Grant No. CSTB2026NSCQ-GPX308).
	Jinghao Huang was supported by the National Natural
	Science Foundation of China (grant nos. 12301160, 12471134 and 12671159). Longfa Sun was supported by the Fundamental Research Funds for the Central Universities (Grant No. 2025MS178)}
\makeatletter
\@ifundefined{subjclassname@2020}{%
  \@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}}{}
\makeatother
\subjclass[2020]{Primary 46B03, 46E30. Secondary 46B20, 46B28}
\keywords{Bourgain--Rosenthal--Schechtman spaces, ordinal $L_p$-index,
complemented subspaces, martingale differences, Orlicz spaces}
\date{}
\begin{document}
\begin{abstract}
We study four questions of Bourgain, Rosenthal and Schechtman about
the spaces $R_p^\alpha$ and the ordinal index $h_p$.
For $1<p<\infty$, $p\ne2$, we construct a family
$(X_A)_{A\in\Ainf}$ of complemented $\mathcal L_p$-subspaces
of $R_p^{\omega^2}$ such that $X_A$ embeds complementably into
$X_B$ if and only if $A\setminus B$ is finite. We also construct
a complemented $\mathcal L_p$-subspace of $L_p[0,1]$ that is
not isomorphic to $L_p[0,1]$ and does not embed into any
$R_p^\alpha$ with $\alpha<\omega_1$.
For $1\le p<\infty$, $p\ne2$, we compute $h_p(R_p^\alpha)$ for
every countable ordinal $\alpha$ and prove that
$h_p(\ell_p)=h_p(\ell_p(\ell_2))=\omega^2$.
Finally, for $1<p<\infty$, $p\ne2$, we construct two separable
Orlicz spaces with countable $h_p$-indices whose direct sum
contains an isomorphic copy of $L_p[0,1]$.
\end{abstract}
\maketitle

\begingroup
\small
\setlength{\baselineskip}{10.5pt}
\tableofcontents
\endgroup

\section{Introduction}
Throughout this paper, we write $L_p$ for the Lebesgue space
$\Lp$ and $\ell_p$ for $\ell_p(\N)$, where $\N=\{1,2,\ldots\}$.
All Banach spaces are over the scalar field $\K=\R$ or $\mathbb C$.
For Banach spaces $X$ and $Y$, we write $X\hookrightarrow Y$ if
$X$ is isomorphic to a subspace of $Y$ and $X\comp Y$ if it is
isomorphic to a complemented subspace of $Y$.

In 1981, Bourgain, Rosenthal and Schechtman \cite{BRS} proved
that, for $1<p<\infty$, $p\ne2$, $L_p$ admits uncountably many
mutually nonisomorphic complemented subspaces. In the proof they
constructed a transfinite sequence $(R_p^\alpha)_{\alpha<\omega_1}$
and introduced an ordinal $L_p$-index $h_p$. They showed that
\[
 R_p^\alpha\comp L_p,\qquad
 \alpha+1\le h_p(R_p^\alpha)<\omega_1\qquad(\alpha<\omega_1).
\]
Since $h_p$ is an isomorphic invariant, the second assertion
yields uncountably many isomorphism types as $\alpha$ varies.
We consider four questions that Bourgain, Rosenthal and
Schechtman posed in \cite[p.~227]{BRS}. The first two concern
$\mathcal L_p$-spaces and the other two concern the index $h_p$. We state the parts of the questions that we address.

\subsection{Complemented subspaces of \texorpdfstring{$L_p$}{Lp}}
Recall that a Banach space $X$ is an $\mathcal L_p$-space if
there exists $C\ge1$ such that every finite-dimensional subspace
$E$ of $X$ is contained in a finite-dimensional subspace $F$ of
$X$ with $d(F,\ell_p^{\dim F})\le C$, where $d$ denotes the
Banach--Mazur distance.

The construction in \cite{BRS} starts with the constants. At
a successor ordinal one takes the $\ell_p$-sum of two copies
of the preceding space, and at a limit ordinal one takes the
closed linear span of independent copies of the earlier spaces.
In particular, $R_p^\alpha$ embeds isometrically into $R_p^\beta$
whenever $\alpha<\beta$. By taking the supremum of a countable
set of ordinals, one obtains a single $R_p^\beta$ containing
infinitely many mutually nonisomorphic $\mathcal L_p$-spaces
\cite[p.~227]{BRS}. The following question arises naturally.

\begin{problem}\label{prob6}
\cite[Problem~6]{BRS}
Let $1<p<\infty$, $p\ne2$. Does some $R_p^\alpha$,
$\alpha<\omega_1$, contain uncountably many mutually
nonisomorphic $\mathcal L_p$-spaces?
\end{problem}

Rosendal \cite[p.~272]{Rosendal} suggested that $L_p$ should have
a continuum of pairwise nonisomorphic complemented subspaces.

We answer Problem~\ref{prob6} affirmatively and confirm Rosendal's
expectation. In fact, we construct a family of complemented
subspaces of $R_p^{\omega^2}$ for which complemented embeddability
is equivalent to inclusion modulo finite sets.
Let $\Ainf$ denote the family of infinite subsets of $\N$.
For $A,B\in\Ainf$ write
\[
 A\subseteq^*B\ \Longleftrightarrow\ |A\setminus B|<\infty,
 \qquad
 A=^*B\ \Longleftrightarrow\ |A\triangle B|<\infty .
\]

\begin{theorem}\label{t6}
Let $1<p<\infty$, $p\ne2$. There is a family
$(X_A)_{A\in\Ainf}$ of $\mathcal L_p$-spaces with
$X_A\comp R_p^{\omega^2}$ for every $A\in\Ainf$. For all
$A,B\in\Ainf$,
\[
 \begin{aligned}
 X_A\comp X_B &\quad\Longleftrightarrow\quad A\subseteq^*B,\\
 X_A\simeq X_B&\quad\Longleftrightarrow\quad A=^*B .
 \end{aligned}
\]
In particular, the family contains an antichain of cardinality
$2^{\aleph_0}$ under complemented embeddings.
\end{theorem}

Indeed, if $\mathcal A\subseteq\Ainf$ is an almost disjoint
family, then for distinct $A,B\in\mathcal A$,
\[
 |A\cap B|<\infty
 \quad\Longrightarrow\quad
 |A\setminus B|=|B\setminus A|=\aleph_0 .
\]
The sets of initial segments of the infinite binary sequences
give such a family of cardinality $2^{\aleph_0}$ after identifying
the finite binary sequences with $\N$. Moreover,
$X_A\comp R_p^{\omega^2}\comp L_p$ for every $A\in\Ainf$.

We next ask which $\mathcal L_p$-spaces embed into at least one
of the spaces $R_p^\alpha$. Since $L_p$ does not embed
into any $R_p^\alpha$ \cite[Proposition~2.7]{BRS}, it is natural
to exclude $L_p$ itself.

\begin{problem}\label{prob4}
\cite[Problem~4]{BRS}
Let $1\le p<\infty$, $p\ne2$, and let $B$ be a separable
$\mathcal L_p$-space nonisomorphic to $L_p$. Does there exist
$\alpha<\omega_1$ such that $B\hookrightarrow R_p^\alpha$?
\end{problem}

For $2<p<\infty$, Alspach \cite[Corollary~8.4]{A} proved over
the real field that $X_p\otimes X_p$, where $X_p$ is Rosenthal's
space, does not embed complementably into any $R_p^\alpha$.
We explain after \eqref{brsdef} why the same conclusion holds
over the complex field. Problem~\ref{prob4} allows arbitrary
isomorphic embeddings. The following theorem gives a negative
answer even when $B$ is complemented in $L_p$.

\begin{theorem}\label{t4}
Let $1<p<\infty$, $p\ne2$. There exists a separable
$\mathcal L_p$-space $B$ such that
\[
 B\comp\Lp,\qquad B\not\simeq\Lp,\qquad
 B\not\hookrightarrow R_p^\alpha\quad(\alpha<\omega_1).
\]
\end{theorem}

For $p=1$, a negative answer follows from a construction of
Acuaviva \cite{Ac}. See Remark~\ref{acuend}.

\subsection{The ordinal \texorpdfstring{$L_p$}{Lp}-index}
Let $1\le p<\infty$, $p\ne2$. For a separable Banach space $X$,
the index $h_p(X)$ measures how far embeddings of finite
dyadic step function spaces into $X$ can be extended with a
common bound on their distortions. We recall the definition in
Section~\ref{sec:sequence}. By \cite{BRS}, for separable Banach spaces $X,Y$,
\[
 X\hookrightarrow Y\ \Longrightarrow\ h_p(X)\le h_p(Y),
 \qquad h_p(X)=\omega_1\ \Longleftrightarrow\ L_p\hookrightarrow X .
\]
The family in Theorem~\ref{t6} can be chosen to have a common
countable index. Choose $M\in\Ainf$ minimizing $h_p(X_M)$ and
let $\varphi:\N\to M$ be the increasing bijection. For every
$A\in\Ainf$,
\[
 h_p(X_M)\le h_p(X_{\varphi(A)})\le h_p(X_M)
 \le h_p(R_p^{\omega^2})<\omega_1 .
\]
Since $\varphi(A)\setminus\varphi(B)=\varphi(A\setminus B)$,
the reindexed family $(X_{\varphi(A)})_{A\in\Ainf}$ retains both
equivalences in Theorem~\ref{t6}.

For the spaces $R_p^\alpha$ themselves, the lower bound
$h_p(R_p^\alpha)\ge\alpha+1$ leaves open even the value at the
first infinite ordinal. Bourgain, Rosenthal and Schechtman asked for an explicit formula.

\begin{problem}\label{prob5}
\cite[Problem~5]{BRS}
What is the exact value of $h_p(R_p^\alpha)$ for
$\alpha<\omega_1$? In particular, what is $h_p(R_p^\omega)$?
\end{problem}

For $1<p<\infty$, $p\ne2$, Alspach \cite[Corollary~3.13]{A}
settled the isomorphism question in \cite[Problem~5]{BRS} over
the real field. As we verify after \eqref{brsdef}, the following
criterion holds over both scalar fields. For
$\omega\le\alpha<\alpha'<\omega_1$,
\[
 R_p^\alpha\simeq R_p^{\alpha'}\quad\Longleftrightarrow\quad
                   \alpha'<\alpha+\omega .
\]
In particular, $R_p^\omega$ and $R_p^{\omega\cdot2}$ are
nonisomorphic. Our computation shows that both have index
$\omega^2$. More generally, the index is constant on
$[\omega,\omega^2)$ for every $p$ under consideration.
At $\omega^2$ its value is $\omega^3$ for $1\le p<2$ and
$\omega^\omega$ for $2<p<\infty$.
For the question concerning embeddings in the reverse direction
we refer to Remark~\ref{revembed}.

To state the general formula, put
\[
 \mathfrak P=\{\omega^{\omega^\tau}:0<\tau<\omega_1\},\qquad
 \mathfrak B=\{\omega^2\}\cup\mathfrak P .
\]
Let $d(\omega^2)=\omega$ and $d(\theta)=\theta$ for
$\theta\in\mathfrak P$. For every $\theta\in\mathfrak B$ we have
\[
 \omega d(\theta)=\theta,\qquad
 \theta^+=\min\{\lambda\in\mathfrak B:\lambda>\theta\}
          =d(\theta)^\omega .
\]
For $1<p<2$ we also use the following decomposition of $\alpha$.
Starting with $r=\alpha$, whenever $\theta\le r<\theta\omega$
for some $\theta\in\mathfrak B$, write $r=\theta+r'$,
record $\theta$ and replace $r$ by $r'$. Since $r'<r$ by Cantor
normal form, the procedure terminates. Denote the successive
terms by $\theta_1,\ldots,\theta_l$ and the remainder by $\beta$.
Thus $\beta<\omega^2$ or $\theta\omega\le\beta<\theta^+$ for
some $\theta\in\mathfrak B$. Write
\[
 A=\theta_1+\cdots+\theta_l,\qquad
 \alpha=A+\beta,\qquad D=\omega\,d(\theta_1)\cdots d(\theta_l),
\]
with $A=0$ and $D=\omega$ if $l=0$. All ordinal sums and products
are taken in the indicated order.

We can now state our answer to Problem~\ref{prob5}.

\begin{theorem}\label{t5}
Let $1\le p<\infty$, $p\ne2$. With the ordinal notation above,
\[
 h_p(\ell_p)=h_p(\ell_p(\ell_2))=\omega^2,\qquad
 h_p(R_p^m)=m+1\quad(0\le m<\omega).
\]
For $\omega\le\alpha<\omega_1$ we have
\begin{align}
 h_1(R_1^\alpha)&=\omega^{\xi+1}
       &&(\omega^\xi\le\alpha<\omega^{\xi+1}),\label{ans1}\\
 h_p(R_p^\alpha)&=
 \begin{cases}
 D\omega,&\beta<\omega^2,\\
 D\theta^+,&\theta\omega\le\beta<\theta^+
 \end{cases}
       &&(1<p<2),\label{ans2}\\
 h_p(R_p^\alpha)&=
 \begin{cases}
 \omega^2,&\alpha<\omega^2,\\
 \min\{\Lambda\in\mathfrak P:\Lambda>\alpha\},&\alpha\ge\omega^2
 \end{cases}
       &&(2<p<\infty).\label{ans3}
\end{align}
\end{theorem}

For example, if $\omega^2 k\le\alpha<\omega^2(k+1)$, where
$1\le k<\omega$, then $\theta_1=\cdots=\theta_k=\omega^2$,
$\beta<\omega^2$ and $D=\omega^{k+1}$. Hence
\[
 h_p(R_p^\alpha)=
 \begin{cases}
 \omega^3,&p=1,\\
 \omega^{k+2},&1<p<2,\\
 \omega^\omega,&2<p<\infty.
 \end{cases}
\]
Thus only for $1<p<2$ does the index distinguish these intervals.

For $2<p<\infty$, Dutta and Khurana
\cite[Proposition~2.5 and Theorem~2.2]{DK} give the values
$\omega$ and $\omega\cdot2$ for $\ell_p$ and $R_p^\omega$,
respectively. The discrepancy can be seen already from
Lemma~\ref{lower} with $b=2$. Indeed, since
$\ell_p\hookrightarrow R_p^\omega$, we obtain
\[
 h_p(R_p^\omega)\ge h_p(\ell_p)\ge\omega\cdot2+1 .
\]
In Section~\ref{sec:dk} we first check that the two definitions
of the index agree (Remark~\ref{dkremark}). We then examine the
uniformity in $n$ asserted in \cite[Lemma~2.1]{DK}. For each of
two fixed spaces $X$, one of
which is $R_p^\omega$, Proposition~\ref{dksharp} shows that the
infimum of the distortions of the embeddings in that lemma is
comparable to $2^{n(1/2-1/p)}$, with constants depending only on $p$.
In Example~\ref{dkparent} the extensions have the common
restriction required in \cite[Eq.~(2)]{DK}. Even on mean-zero
inputs, no uniformly bounded family of linear maps acting
coordinatewise into the corresponding descendant spaces gives
a lower bound on independent sums. We also show how to obtain
an embedding by regrouping the output coordinates.

Our last question concerns the behavior of $h_p$ under direct
sums. For separable Banach spaces $U$ and $V$, the implication
\[
 h_p(U),h_p(V)<\omega_1\quad\Longrightarrow\quad
 h_p(U\oplus V)<\omega_1
\]
is equivalent, by the characterization of $h_p(X)=\omega_1$,
to an affirmative answer to the following question for such spaces.

\begin{problem}\label{prob8}
\cite[Problem~8]{BRS}
Let $1\le p<\infty$, $p\ne2$, and let $U,V$ be Banach spaces.
Does the following implication hold?
\[
 L_p\hookrightarrow U\oplus V
 \quad\Longrightarrow\quad L_p\hookrightarrow U\quad\text{or}\quad
 L_p\hookrightarrow V .
\]
\end{problem}

If all embeddings are required to be complemented, the answer
is affirmative by the operator ideal property recalled in
\cite{DJS}. For arbitrary embeddings, Talagrand \cite{Tal}
answered Problem~\ref{prob8} in the negative for $p=1$.
The following theorem gives a negative answer for every
$1<p<\infty$, $p\ne2$, even for separable Orlicz spaces on $[0,1]$.

\begin{theorem}\label{t8}
Let $1<p<\infty$, $p\ne2$. There exist separable Orlicz spaces
$U,V$ on $[0,1]$ such that
\[
 \Lp\hookrightarrow U\oplus_\infty V,\qquad
 \Lp\not\hookrightarrow U,\qquad \Lp\not\hookrightarrow V.
\]
Consequently,
\[
 \max\{h_p(U),h_p(V)\}<\omega_1=h_p(U\oplus_\infty V).
\]
In particular, every $f:\omega_1\times\omega_1\to\omega_1$ satisfies
\[
 f\big(h_p(U),h_p(V)\big)<h_p(U\oplus_\infty V).
\]
\end{theorem}

The embedding in Theorem~\ref{t8} is the diagonal map
$f\mapsto(f,f)$. We choose two Young functions $M_+,M_-$ with
$M_+(t)+M_-(t)=t^p$. This identity gives the required embedding.
The main point is to exclude every embedding of $L_p$ into
either summand. The last assertion of Theorem~\ref{t8} also
answers the question in \cite[p.~227]{BRS} concerning an ordinal
bound for the index of a direct sum. For the cases $p=2$ and
$p=\infty$ over the real field see Remark~\ref{sumend}.

We begin with Theorem~\ref{t5}, since the computation of
$h_p(\ell_p(\ell_2))$ will also be used in the proof of
Theorem~\ref{t4}. Section~\ref{s5} treats the sequence spaces,
establishes the rank transfer lemma and compares the first
index values with those of Dutta and Khurana. The tree
representation in Section~\ref{paths} gives the formula for
$p=1$ and supplies the common framework for the cases
$1<p<2$ and $2<p<\infty$, treated in Sections~\ref{smindex}
and~\ref{bigindex}, respectively.

We then turn to the two questions about $\mathcal L_p$-spaces.
In Section~\ref{s6} we construct the family in Theorem~\ref{t6}.
The factorization estimates that distinguish its members are
proved in Appendix~\ref{sec:model}. A different choice of graphs
in the same construction gives the example in Theorem~\ref{t4}
for $1<p<2$ (Section~\ref{s4}). For $2<p<\infty$ we use a
product of two trees (Section~\ref{big4}). Finally, in
Section~\ref{s8} we prove Theorem~\ref{t8} by constructing two
Orlicz spaces whose direct sum contains a copy of $L_p$ although
neither summand does.

In what follows, the constants in $\lesssim_p$ and $\asymp_p$
depend only on $p$, and similarly for other subscripts.
Estimates for scalar martingales and independent sums over
$\mathbb C$ follow from the real case by taking real and imaginary
parts and using $|z|\le|\Re z|+|\Im z|\le\sqrt2\,|z|$.

\section{The ordinal \texorpdfstring{$L_p$}{Lp}-index and its first values}\label{s5}

We first compute the indices of $\ell_p$ and $\ell_p(\ell_2)$.
For $p>2$, every $R_p^\alpha$ with $\alpha<\omega^2$ embeds
into $\ell_p(\ell_2)$. To obtain a matching lower bound on the
first infinite levels of the hierarchy, we shall transfer ranks
from one tree of operators to another.

\subsection{The indices of \texorpdfstring{$\ell_p$ and $\ell_p(\ell_2)$}{ell-p and ell-p(ell-2)}}\label{sec:sequence}
We prove that $h_p(\ell_p)=h_p(\ell_p(\ell_2))=\omega^2$
for $1\le p<\infty$, $p\ne2$. The inclusion
$\ell_p\hookrightarrow\ell_p(\ell_2)$ reduces the proof to a
lower bound for the first space and an upper bound for the second.

For $2<p<\infty$, Haydon, Odell and Schlumprecht \cite{HOS}
proved that every closed subspace $X$ of $\Lp$ satisfies
\[
 X\hookrightarrow\ell_p\oplus\ell_2
 \qquad\text{or}\qquad
 \ell_p(\ell_2)\hookrightarrow X .
\]
The two spaces $\ell_p\oplus\ell_2$ and $\ell_p(\ell_2)$ have
the same $h_p$-index. This follows
from the bounds below and the embeddings
$\ell_p\hookrightarrow\ell_p\oplus\ell_2\hookrightarrow\ell_p(\ell_2)$.
The distinction between the sequence and function space norms is
important here. For $1<p<\infty$, $p\ne2$, the mixed-norm
classifications in \cite[Theorems~A and~C]{AB} give
\[
 \ell_p(\ell_2)\not\simeq\ell_p(\ell_p)\simeq\ell_p,\qquad
 L_p(L_2)\simeq L_p(L_p)\simeq\Lp .
\]

The index used here tests for isomorphic copies of $L_p$.
For an index that detects complemented embeddings in related
hierarchies of rearrangement-invariant and Hardy spaces,
see Konstantos, Motakis and Speckhofer \cite{KMS}.

For $m\ge0$ put
\[
 \D_m=\{[j2^{-m},(j+1)2^{-m}):j=0,\ldots,2^m-1\},
 \qquad D_m=\spn\{\one_I:I\in\D_m\}.
\]
Write $E_m f=\E(f\mid\sigma(\D_m))$. In the notation of
\cite[pp.~207--208]{BRS}, a node $T$ of level $m$ corresponds
to the array $(2^{m/p}T\one_I)_{I\in\D_m}$. For $0<\delta\le1$ let
\[
 \begin{aligned}
 \mathcal H_m^\delta(X)
   &=\{T\in\B(D_m,X):\delta\|f\|_p\le\|Tf\|\le\|f\|_p
                                  \text{ for all } f\in D_m\},\\
 H_0^\delta(X)&=\bigcup_{m\ge0}\mathcal H_m^\delta(X).
 \end{aligned}
\]
For $T\in\mathcal H_m^\delta(X)$ and $S\in\mathcal H_n^\delta(X)$,
\[
              T\prec S\quad\Longleftrightarrow\quad
                   m<n\ \text{ and }\ S|_{D_m}=T .
\]
Suppressing $X$, define
\[
 \begin{aligned}
 H_{\xi+1}^\delta
   &=\{T\in H_\xi^\delta:\exists\,S\in H_\xi^\delta,\ T\prec S\},\\
 H_\lambda^\delta&=\bigcap_{\xi<\lambda}H_\xi^\delta
                    \qquad(\lambda\text{ a nonzero limit}).
 \end{aligned}
\]
For separable $X$ the index is
\[
 h_p(X)=
 \begin{cases}
 \displaystyle\sup_{0<\delta\le1}\min\{\xi:H_\xi^\delta(X)=\varnothing\},
                                     &\Lp\not\hookrightarrow X,\\
 \omega_1,                           &\Lp\hookrightarrow X .
 \end{cases}
\]
The second line is a convention. To compare this definition with
the one based on stabilization, suppose that
$\varnothing\ne H_\xi^\delta=H_{\xi+1}^\delta$. Every node in
this set starts an infinite chain of strict extensions in
$H_\xi^\delta$. The levels tend to infinity, and all the maps
satisfy the same two-sided estimates. Their union therefore defines
an operator on $\bigcup_m D_m$ with these bounds. By density, it
extends to an isomorphic embedding of $\Lp$ into $X$.
Conversely, the restrictions of a suitably rescaled embedding
form a chain that survives every derivative.
For completeness, countability when $\Lp\not\hookrightarrow X$
follows by the same approximation argument over either scalar
field. Fix $\delta>0$. For each $j$ choose a map $a_j$ assigning
to each operator $U:D_j\to X$ an operator within $2^{-j-2}$ of
$U$ from a fixed countable dense subset of $\B(D_j,X)$.
Such a subset exists by finite dimensionality of $D_j$ and
separability of $X$. Code each node $T$ at level $m$ by
\[
       \big(a_j(T|_{D_j})\big)_{0\le j\le m}.
\]
These codes form a countable tree under proper initial segments,
and coding preserves strict extensions. Along an infinite branch
$(A_j)_{j\ge0}$, for $i<j$ a node realizing the code through $j$
witnesses the first inequality below. The second follows by
restriction to $D_k$ for $k\le i<j$.
\[
 \|A_j|_{D_i}-A_i\|\le2^{-i-2}+2^{-j-2},\qquad
 \|A_j|_{D_k}-A_i|_{D_k}\|\le2^{-i-2}+2^{-j-2}.
\]
Thus $T_k=\lim_{j\to\infty}A_j|_{D_k}$ exists in operator norm.
For $f\in D_k$ and $j\ge k$, the defining approximation gives
\[
 (\delta-2^{-j-2})\|f\|_p\le\|A_jf\|
 \le(1+2^{-j-2})\|f\|_p .
\]
Passing to the limit yields $T_k\in\mathcal H_k^\delta(X)$ and
$T_{k+1}|_{D_k}=T_k$. Their union would extend to an embedding
of $\Lp$ into $X$, a contradiction. A well-founded
countable tree has countable rank by recursion from its terminal
vertices. Induction on derivatives shows that each node survives
no longer than its code. Taking the supremum over $\delta=1/n$,
$n\ge1$, suffices by monotonicity.

For an isomorphic embedding $J:X\to Y$ with $X\ne\{0\}$, let
$K=\|J\|\|J^{-1}\|$, where the inverse is taken on the range.
Composition preserves strict extensions, so induction gives
\[
 T\in H_\gamma^\delta(X)
 \quad\Longrightarrow\quad
 \|J\|^{-1}JT\in H_\gamma^{\delta/K}(Y).
\]
Hence $h_p(X)\le h_p(Y)$ for separable $X,Y$, the case $X=\{0\}$ being immediate.
A node has rank at least $\gamma$ if it lies in $H_\gamma^\delta$.
Restrictions cannot decrease rank. Writing $\operatorname{lev}(T)$ for the level
of $T$, we obtain by successive extensions
\begin{equation}\label{highlevels}
 T\in H_{\beta+\omega}^\delta
 \ \Longrightarrow\
 \forall N\in\N\ \exists S\in H_\beta^\delta:
             \quad T\prec S,\quad \operatorname{lev}(S)\ge N .
\end{equation}

We first give a lower estimate for $h_p(\ell_p)$. The point is
that the lower bound for the operators below depends only on
the number of martingale differences and is independent of
the levels at which they are taken.

\begin{lemma}\label{lower}
Let $1\le p<\infty$. For every integer $b\ge1$,
\[
      H_{\omega\cdot b}^{\delta_b}(\ell_p)\ne\varnothing,
      \qquad \delta_b=\frac{1}{2(b+1)} .
\]
\end{lemma}
\begin{proof}
Choose isometries $J_{i,m}:D_m\to\ell_p$ with mutually disjoint
coordinate supports. For $\boldsymbol m=(0=m_0<m_1<\cdots<m_j)$,
$0\le j\le b$, and $f\in D_{m_j}$, set
\[
 \begin{aligned}
 d_0f&=E_0 f,\qquad d_i f=(E_{m_i}-E_{m_{i-1}})f\quad(1\le i\le j),\\
 T_{\boldsymbol m} f&=\frac{\sum_{i=0}^j J_{i,m_i}d_if}{2(b+1)^{1/p}} .
 \end{aligned}
\]
Since $f=\sum_{i=0}^j d_i f$, disjointness and H\"older's inequality give
\[
 \begin{aligned}
 (j+1)^{1/p-1}\|f\|_p
 &\le\Big(\sum_{i=0}^j\|d_if\|_p^p\Big)^{1/p}
       =2(b+1)^{1/p}\|T_{\boldsymbol m}f\|_p\\
 &\le 2(j+1)^{1/p}\|f\|_p .
 \end{aligned}
\]
Thus $\delta_b\|f\|_p\le\|T_{\boldsymbol m}f\|_p\le\|f\|_p$.

For $j<b$ and $m>m_j$, put $S=T_{(\boldsymbol m,m)}$. Since
$(E_m-E_{m_j})|_{D_{m_j}}=0$, we have
$T_{\boldsymbol m}=S|_{D_{m_j}}$ and
\[
 S|_{D_t}\prec S|_{D_{t+1}}\qquad(m_j\le t<m).
\]
We claim that
\[
 T_{\boldsymbol m}\in H_{\omega\cdot(b-j)}^{\delta_b}(\ell_p)
 \qquad(0\le j\le b).
\]
For $j=b$, this follows from the preceding norm estimates.
Assume that the assertion holds for $j+1$ and put
$\gamma=\omega\cdot(b-j-1)$. Given $r\in\N$, take $m=m_j+r$.
By the induction hypothesis, $S\in H_\gamma^{\delta_b}(\ell_p)$.
Restricting $S$ successively to the preceding $r$ levels yields
$T_{\boldsymbol m}\in H_{\gamma+r}^{\delta_b}(\ell_p)$. Since
$T_{\boldsymbol m}$ is independent of $r$, we obtain
\[
 T_{\boldsymbol m}\in\bigcap_{r\ge1}H_{\gamma+r}^{\delta_b}(\ell_p)
 = H_{\gamma+\omega}^{\delta_b}(\ell_p)
 = H_{\omega\cdot(b-j)}^{\delta_b}(\ell_p).
\]
Taking $j=0$ proves the assertion.
\end{proof}

We next prove the converse estimate for the larger space
$\ell_p(\ell_2)$. Here we fix the distortion and bound the number
of successive groups of levels.

\begin{lemma}\label{upper}
Let $1\le p<\infty$, $p\ne2$, and $Z=\ell_p(\ell_2)$. Then
\[
       \forall\,\delta\in(0,1]\quad\exists\,n\in\N
        \quad H_{\omega\cdot n}^\delta(Z)=\varnothing .
\]
\end{lemma}
\begin{proof}
Fix $0<\delta\le1$. Suppose, to the contrary, that
$H_{\omega\cdot n}^\delta(Z)\ne\varnothing$ for every $n\in\N$.
For each $n\in\N$, it follows from \eqref{highlevels} that we
can choose
\[
 T_0\prec T_1\prec\cdots\prec T_n,\qquad
 T_i:D_{m_i}\to Z,\qquad T_i\in H_{\omega\cdot(n-i)}^\delta(Z).
\]
For $i\ge1$, a lower bound on $m_i$ may be imposed after choosing
$T_{i-1}$. Write $P_M$ for the projection onto the first $M$
Hilbert coordinates, with $P_0=0$.

First suppose $1\le p<2$. Fix $\epsilon=\delta/(8n)$ and $M_0=0$.
For $M=M_{i-1}\ge1$ and independent signs $\varepsilon_I$, put
$f=\sum_{I\in\D_{m_i}}\varepsilon_I\one_I$. Then
\[
 \E\|P_M T_i f\|_Z^2
 \le M^{2/p-1}\sum_{I\in\D_{m_i}}\|T_i\one_I\|_Z^2
 \le M^{2/p-1}2^{m_i(1-2/p)}.
\]
For $M=0$ the left side vanishes. Choose $m_i$ sufficiently large,
then a realization $f_i$ and $M_i>M$ so that
\[
 \|P_M T_i f_i\|_Z<\epsilon,\qquad
 \|(I-P_{M_i})T_i f_i\|_Z<\epsilon .
\]
With $z_i=(P_{M_i}-P_M)T_i f_i$ we obtain
$\|z_i\|_Z\ge\delta-2\epsilon$ and $\|T_i f_i-z_i\|_Z<2\epsilon$.
Since $\|f_i\|_2=1$ for every $i$, we have
$\E_\varepsilon\|\sum_i\varepsilon_i f_i\|_2^2=n$. Choose signs
for which $\|\sum_i\varepsilon_i f_i\|_2\le\sqrt n$. Using the
disjoint supports of the $z_i$ and $T_n f_i=T_i f_i$, we obtain
\[
 \begin{aligned}
 (\delta-2\epsilon)n^{1/p}-2n\epsilon
 &\le \Big(\sum_i\|z_i\|_Z^p\Big)^{1/p}-2n\epsilon
 \le \Big\|T_n\sum_i\varepsilon_i f_i\Big\|_Z\\
 &\le\Big\|\sum_i\varepsilon_i f_i\Big\|_2\le\sqrt n ,
 \end{aligned}
\]
a contradiction as $n\to\infty$.

Now suppose $p>2$ and set $r=p/2$. Let $K_p$ be a Hilbert space
Khintchine constant. Choose integers $B,K\ge2$ and $\epsilon>0$ so that
\begin{equation}\label{budgetindex}
 n=B^K,\qquad 2\epsilon+K^{-1/r}+B^{1/r-1}<\delta^2/K_p^2 .
\end{equation}
For this value of $n$, choose the levels of the chain
successively as specified below.
Write $T_{i,h}$ for coordinate $h$ of $T_i$ and define a positive map
on $D_{m_i}$ by
\[
 (A_i g)_h=\sum_{I\in\D_{m_i}}g|_I\,\|T_{i,h}\one_I\|_2^2,\qquad
 a_i=A_i\one.
\]
For $g\ge0$, set $f_g=\sum_{I\in\D_{m_i}}\varepsilon_I
\sqrt{g|_I}\one_I$. Jensen's inequality gives
\[
 \|A_i g\|_r^r=\sum_h\big(\E\|T_{i,h}f_g\|_2^2\big)^r
 \le \E\|T_i f_g\|_Z^p\le\int g^r .
\]
In particular $\|a_i\|_r\le1$. Starting with $M_0=0$, choose $m_i$
and then $M_i>M_{i-1}$ so that
\begin{equation}\label{cuts}
 M_{i-1}2^{-m_i(1-1/r)}\le\epsilon^r,\qquad
 \|\one_{(M_i,\infty)}a_i\|_r\le\epsilon .
\end{equation}
For $1\le j\le n$ let $Q_j=P_{M_j}-P_{M_{j-1}}$, acting also on scalar sequences.
Disjointness of the bands gives
\[
 \sum_{k=1}^K\sum_{i=1}^n
 \Big\|\sum_{\substack{1\le j\le n\\B^{k-1}\le i-j<B^k}}Q_j a_i\Big\|_r^r
 \le\sum_{i=1}^n\|a_i\|_r^r\le n .
\]
Consequently, there exists $1\le k\le K$ such that the inner sum
is at most $n/K$. Put $l=B^{k-1}$ and $L=B^k$. Since $L$ divides
$n$, one of the $n/L$ successive intervals $J=[u,u+L-1]$ satisfies
\[
 \sum_{i\in J}\Big\|\sum_{\substack{1\le j\le n\\l\le i-j<L}}Q_j a_i\Big\|_r^r\le L/K .
\]

For $D\in\D_{m_u}$ and $i\in J$, let $v_{i,D}=A_i\one_D$.
Randomize independently over all pairs $(i,I)$ with $i\in J$,
$I\in\D_{m_i}$ and $I\subseteq D$. Since $T_n$ extends every $T_i$,
\[
 \delta^p L^{p/2}|D|
 \le \E\Big\|\sum_{i,I}\varepsilon_{i,I}T_i\one_I\Big\|_Z^p
 \le K_p^p\Big\|\sum_{i\in J}v_{i,D}\Big\|_r^r .
\]
Indeed, on $D$ the scalar sum has exactly $L$ nonzero terms
and hence second moment $L$. The first inequality follows from
$p>2$ and the lower bound for $T_n$. The second follows by
applying Khintchine's inequality in each Hilbert coordinate.
Put $v_i=(v_{i,D})_D\in\ell_r(\D_{m_u}\times\N)$. Summing over
$D$ and taking the $r$th root, we obtain
\begin{equation}\label{big}
                    \Big\|\sum_{i\in J}v_i\Big\|_r\ge L\delta^2/K_p^2 .
\end{equation}
Since $\sum_Dv_{i,D}=a_i$ and $0\le v_{i,D}(h)\le
\|A_i\one_D\|_r\le2^{-m_u/r}$, for $S\subseteq\N$ we have
\[
 \begin{aligned}
 \|\one_S v_i\|_r^r&\le\|\one_S a_i\|_r^r,\qquad
       \|\one_{(M_i,\infty)}v_i\|_r\le\epsilon,\\
 \sum_{h\le M_{u-1}}\sum_D v_{i,D}(h)^r
 &\le 2^{-m_u(1-1/r)}\sum_{h\le M_{u-1}}a_i(h)\le\epsilon^r
 \end{aligned}
\]
by \eqref{cuts}. On the remaining coordinates write
\[
 w_i=\sum_{u\le j\le i-l}Q_jv_i,\qquad
 z_i=\sum_{\substack{u\le j\le i\\i-j<l}}Q_jv_i .
\]
Then $\sum_{i\in J}\|w_i\|_r^r\le L/K$ and each coordinate belongs
to at most $l$ supports of the $z_i$. Hence
\[
 \begin{aligned}
 \Big\|\sum_{i\in J}v_i\Big\|_r
 &\le 2L\epsilon+
 L^{1-1/r}\Big(\sum_{i\in J}\|w_i\|_r^r\Big)^{1/r}
 +l^{1-1/r}\Big(\sum_{i\in J}\|z_i\|_r^r\Big)^{1/r}\\
 &\le L(2\epsilon+K^{-1/r}+B^{1/r-1}),
 \end{aligned}
\]
contradicting \eqref{big} and \eqref{budgetindex}.
\end{proof}

Combining Lemmas~\ref{lower} and~\ref{upper} with monotonicity gives
\[
 \omega^2\le h_p(\ell_p)\le h_p(\ell_p(\ell_2))\le\omega^2
 \qquad(1\le p<\infty,\ p\ne2).
\]

\subsection{Rank transfer and the first levels of the hierarchy}\label{sec:ranks}
We now pass from the sequence spaces to $R_p^\alpha$. At a limit
ordinal we can use independent coordinates for successive groups
of martingale differences. We need to keep track of the rank
available after each group has been chosen. Recall first the
recursion in \cite[Definition~3, p.~213]{BRS}.
\begin{equation}\label{brsdef}
 \begin{aligned}
 R_p^0&=\K\one,\qquad
 R_p^{\xi+m}=L_p(\D_m;R_p^\xi)\quad(m<\omega),\\
 R_p^\lambda&=\overline{\spn}\{R_p^\xi(\omega_\xi):\xi<\lambda\}
                 \quad(\lambda\text{ a nonzero limit}).
 \end{aligned}
\end{equation}
Here $\D_m$ carries uniform probability and $(\omega_\xi)_{\xi<\lambda}$
are independent coordinates. For $\xi\le\gamma$, the inclusion
$R_p^\xi\hookrightarrow R_p^\gamma$ preserves constants and
distributions. At a successor use identical functions on both halves,
and at a limit take a single coordinate.

We recall how the scalar field enters the results of Alspach
\cite{A}, who works over the reals. Write $R_{p,\R}^\xi$ and
$R_{p,\mathbb C}^\xi$ for the two versions of the space, and
$Z_{\R}$ for the underlying real space of a complex space $Z$.
Taking real and imaginary parts commutes with the successor
construction and preserves the closed spans at limit ordinals.
Thus, by induction,
\[
 R_{p,\mathbb C}^\xi=R_{p,\R}^\xi+iR_{p,\R}^\xi,\qquad
 (R_{p,\mathbb C}^\xi)_{\R}
 \simeq R_{p,\R}^\xi\oplus_p R_{p,\R}^\xi
 \byeq{brsdef}{\simeq} R_{p,\R}^{\xi+1}.
\]
Indeed, the map $f+ig\mapsto(f,g)$ and its inverse are bounded,
since $\max\{\|f\|_p,\|g\|_p\}\le\|f+ig\|_p\le\|f\|_p+\|g\|_p$.
In particular, a complex embedding of $L_p$ into $R_p^\xi$
would restrict to a real embedding of real $L_p$ into
$R_{p,\R}^{\xi+1}$, contrary to \cite[Proposition~2.7]{BRS}
for $p\ne2$.

Let $1<p<\infty$, $p\ne2$, and $\omega\le\alpha<\alpha'<\omega_1$.
If $\alpha'<\alpha+\omega$, take a real isomorphism $J$ at
levels $\alpha$ and $\alpha'$ by \cite[Corollary~3.13]{A}.
The preceding inequalities show that $J_{\mathbb C}(f+ig)=Jf+iJg$
and $(J^{-1})_{\mathbb C}$ are bounded, and these maps are
inverses. Conversely, a complex isomorphism gives a real
isomorphism at levels $\alpha+1$ and $\alpha'+1$. Applying the
same corollary at these levels yields
\[
 \alpha'+1<(\alpha+1)+\omega=\alpha+\omega .
\]
This proves the criterion in the introduction over $\mathbb C$.

For $2<p<\infty$ consider also the closed tensor product in the product
$L_p$ space used in \cite[Corollary~8.4]{A}. Its complex version
is the complexification of the real one. Indeed, the generators
of Rosenthal's space may be taken real, and expanding a product
of two complex linear combinations shows that its real and
imaginary parts belong to the real tensor product. The assertion
follows by closure. Taking real parts therefore projects the
underlying real space onto the real tensor product. If the
complex tensor product embedded complementably into
$R_{p,\mathbb C}^\alpha$, the embedding and its left inverse,
viewed as real operators, would give a complemented embedding
of the real tensor product into $R_{p,\R}^{\alpha+1}$ by
restriction and composition with this projection. This
contradicts \cite[Corollary~8.4]{A}.

We shall construct an extension in two stages. We first extend
the current group of digits and then start a new group. If we
stop the first stage at any of its nodes, the second stage still
gives rank at least $\kappa$. The next lemma explains why the
rank of the first stage is added on the right of $\kappa$.
For any of the extension orders below, we write $r(u)\ge\xi$
if $u$ belongs to the $\xi$th derivative. This notation also
applies when the order is not well founded.

\begin{lemma}[Rank transfer]\label{ranktransfer}
Fix an entry node $S_*$ in an extension order. Let $u\mapsto S_u$
map an inner extension order $\mathcal U$ into the outer order.
Suppose that for all $u,v\in\mathcal U$,
\[
 S_*\prec S_u,\qquad r(S_u)\ge\kappa,\qquad
 u\prec v\ \Longrightarrow\ S_u\prec S_v .
\]
Then, for every ordinal $\gamma$,
\begin{equation}\label{rankaddition}
 r(u)\ge\gamma\quad\Longrightarrow\quad r(S_u)\ge\kappa+\gamma .
\end{equation}
Moreover, for every $\rho>0$,
\[
 \big(\forall\gamma<\rho\ \exists u\in\mathcal U\quad r(u)\ge\gamma\big)
 \quad\Longrightarrow\quad r(S_*)\ge\kappa+\rho .
\]
\end{lemma}
\begin{proof}
Write $H_\xi$ for the $\xi$th derivative in either order.
We first verify that
\begin{equation}\label{predecessor}
 x\prec y,\quad y\in H_\xi\quad\Longrightarrow\quad x\in H_{\xi+1}.
\end{equation}
Indeed, we first show by transfinite induction that every
$H_\xi$ is closed under predecessors. This holds for $H_0$.
Suppose it holds for $H_\eta$ and let $x\prec y$ with
$y\in H_{\eta+1}$. Then $y\in H_\eta$, so $x\in H_\eta$ by
induction. Thus $y$ witnesses that $x\in H_{\eta+1}$.
At a limit ordinal the assertion follows by intersection.
Now if $x\prec y$ and $y\in H_\xi$, both nodes lie in $H_\xi$,
and $y$ witnesses \eqref{predecessor}.

We prove \eqref{rankaddition} by transfinite induction on $\gamma$.
For $\gamma=0$ the assertion is our hypothesis. Suppose that
$r(u)\ge\eta+1$. Choose $v$ such that $u\prec v$ and $r(v)\ge\eta$.
Since $S_u\prec S_v$, the induction hypothesis gives
\[
 S_v\in H_{\kappa+\eta}
 \quad\byeq{predecessor}{\Longrightarrow}\quad
 S_u\in H_{(\kappa+\eta)+1}=H_{\kappa+(\eta+1)} .
\]
For a nonzero limit $\gamma$, suppose $r(u)\ge\gamma$.
By induction and continuity of ordinal addition in the right variable,
\[
 S_u\in\bigcap_{\eta<\gamma}H_{\kappa+\eta}
      =H_{\sup_{\eta<\gamma}(\kappa+\eta)}
      =H_{\kappa+\gamma}.
\]
Finally, for each $\gamma<\rho$ choose $u_\gamma$ of inner rank
at least $\gamma$. The choice may depend on $\gamma$, but the
entry node is the same for every choice. Hence
\[
 r(u_\gamma)\ge\gamma
 \quad\byeq{rankaddition}{\Longrightarrow}\quad
 r(S_{u_\gamma})\ge\kappa+\gamma
 \quad\byeq{predecessor}{\Longrightarrow}\quad
 r(S_*)\ge\kappa+\gamma+1.
\]
For a successor $\rho$ take $\gamma+1=\rho$. For a limit $\rho$
use the cofinality of $\{\gamma+1:\gamma<\rho\}$ in $\rho$.
In both cases,
\[
 r(S_*)\ge\sup_{\gamma<\rho}(\kappa+\gamma+1)
          =\kappa+\rho .\qedhere
\]
\end{proof}

We shall also use two consequences of the derivative definition.
Let $F$ map a partially ordered set $\mathcal S$ into a partially
ordered set $\mathcal T$. If $u\prec v$ implies $F(u)\prec F(v)$,
then for every ordinal $\gamma$,
\[
 F(H_\gamma(\mathcal S))\subseteq H_\gamma(\mathcal T).
\]
Indeed, at a successor step $F$ carries each witness to a witness
for the image node. At a limit step the image node belongs to
every preceding derivative. This argument imposes no condition
on the images of incomparable nodes.

If a suborder contains $u$ and all its strict extensions, then
the rank of $u$ is the same in both orders. To see this, apply
induction simultaneously to $u$ and all its extensions. At each
successor step the available witnesses for these nodes are
exactly the same in both orders.

In our applications, $u$ records a strict extension of the
entry node of the current group, with the earlier groups fixed. The bound $\kappa$ is supplied
by the option of ending this group immediately and continuing in
fresh coordinates. When this is possible for every
$\kappa=\rho\tau'$ with $\tau'<\tau$, the resulting bound at entry is
\begin{equation}\label{rankproduct}
 \sup_{\tau'<\tau}(\rho\tau'+\rho)=\rho\tau\qquad(\tau>0).
\end{equation}
Indeed, $\rho\tau'+\rho=\rho(\tau'+1)$. For a successor $\tau$
the supremum is attained at its predecessor, and for a limit
$\tau$ the ordinals $\tau'+1$ are cofinal in $\tau$.

We first apply this observation to $R_p^\lambda$ at a limit
ordinal $\lambda$. The independent components allow us to
repeat the construction $b$ times. To obtain rank $\lambda b$
we must keep the same lower norm estimate for all choices of
levels and agree on the entire old domain at each extension.

\begin{lemma}\label{limitlower}
Let $1\le p<\infty$, $p\ne2$, and let $\lambda<\omega_1$ be a nonzero
limit ordinal. For $b\in\N$,
\[
        H_{\lambda\cdot b}^{(2b+1)^{-2}}(R_p^\lambda)\ne\varnothing,\qquad
        h_p(R_p^\lambda)\ge\lambda\cdot\omega .
\]
\end{lemma}
\begin{proof}
Recall that the constant node $1$ belongs to $H_\xi^1(R_p^\xi)$
by \cite[Theorem~2.6]{BRS}. This also follows over either scalar
field by transfinite induction. The assertion is clear at $0$.
At the successor stage $\xi+1$, associate to each isometric
extension $U:D_k\to R_p^\xi$ of the constant node (including
the node itself) the map $\widetilde U:D_{k+1}\to R_p^{\xi+1}$ given by
\[
 (\widetilde U f)(\epsilon,\cdot)=U(f(\epsilon,\cdot))
                \qquad(\epsilon=0,1).
\]
Here $\epsilon$ is the first digit. By \eqref{brsdef},
\[
 \|\widetilde U f\|_p^p
 =\tfrac12\sum_{\epsilon=0}^1\|U(f(\epsilon,\cdot))\|_p^p
 =\tfrac12\sum_{\epsilon=0}^1\|f(\epsilon,\cdot)\|_p^p
 =\|f\|_p^p .
\]
The assignment preserves strict extensions. Writing $T_0$ for
the constant node, we obtain
\[
 T_0\prec\widetilde T_0,\qquad
 \widetilde T_0\in H_\xi^1(R_p^{\xi+1})
 \quad\byeq{predecessor}{\Longrightarrow}\quad
 T_0\in H_{\xi+1}^1(R_p^{\xi+1}).
\]
At a limit $\xi$, the distribution-preserving inclusions fix $T_0$,
so $T_0\in\bigcap_{\eta<\xi}H_\eta^1(R_p^\xi)=H_\xi^1(R_p^\xi)$.
For each isometric extension
$U:D_k\to R_p^\xi$ of this node,
\[
 p\Rea\E Uf
 =\left.\frac{d}{dt}\right|_{t=0}\|1+tUf\|_p^p
 =\left.\frac{d}{dt}\right|_{t=0}\|1+tf\|_p^p
 =p\Rea\E f .
\]
At $p=1$ use $\big||1+tg|-1\big|\le|t|\,|g|$ and dominated
convergence. Applying the identity also to $if$ over $\mathbb C$
gives $\E Uf=\E f$.

Now fix $b\in\N$. For $0=m_0<m_1<\cdots<m_s$, $s\le b$,
set $k_i=m_i-m_{i-1}$ and choose $\xi_i<\lambda$ successively so that
\[
       \nu_i=\xi_i+m_{i-1}<\lambda,\qquad
       \nu_i\notin\{\nu_1,\ldots,\nu_{i-1}\}.
\]
At each step the admissible $\xi_i$ are cofinal in $\lambda$.
For $f\in D_{m_s}$, let $d_i=(E_{m_i}-E_{m_{i-1}})f$ and put
\[
 \begin{aligned}
 V_i&=\Id_{D_{m_{i-1}}}\otimes U_i,\qquad
 U_i:D_{k_i}\to R_p^{\xi_i}\ \text{isometric},\quad U_i1=1,\\
 g_i&=(V_i d_i)(\omega_{\nu_i}),\qquad
 Sf=E_0 f+\sum_{i=1}^s g_i .
 \end{aligned}
\]
By \eqref{brsdef}, $g_i\in R_p^{\nu_i}(\omega_{\nu_i})$.
Within a group, extending $U_i$ preserves all preceding values.
On starting a new group, its difference vanishes on the old domain.
Independence and preservation of means yield
\[
 \E g_i=0,\qquad
 g_i=\E(Sf\mid\omega_{\nu_i})-\E Sf,\qquad
 \|d_i\|_p=\|g_i\|_p\le 2\|Sf\|_p .
\]
Since $\E Sf=E_0f$ and $\|d_i\|_p\le 2\|f\|_p$, we obtain
\[
 (2b+1)^{-1}\|f\|_p\le\|Sf\|_p\le(2b+1)\|f\|_p .
\]
Thus $S/(2b+1)$ is a node with lower constant $(2b+1)^{-2}$.

Finally, fix any completed prefix, including its chosen components,
and let $j\le b$ be the number of groups still available. We prove
by induction on $j$ that the scaled map at this prefix has rank
at least $\lambda j$. For $j=0$ this is the node estimate above.
For $j>0$ fix an admissible $\xi_i$ and its component $\nu_i$.
For the inner order take all linear isometries
$U_i:D_k\to R_p^{\xi_i}$ with $k\ge1$ and $U_i1=1$.
Deleting the constant root leaves every strict extension
of each such $U_i$ in the order. We keep $\nu_i$ fixed throughout
these extensions. The map to the scaled operators $S/(2b+1)$
preserves strict extension by the difference formula. After any
such node we can close the group, so induction gives the lower
bound $\kappa=\lambda(j-1)$ at each of these nodes. Given
$\gamma<\lambda$, choose an admissible $\xi_i>\gamma$. Since
the constant node has rank at least $\gamma+1$ in $R_p^{\xi_i}$,
it admits a strict extension of rank at least $\gamma$. The
entry node $S_*$ is independent of this choice, since the new
difference vanishes on the completed prefix. Taking the disjoint
union of the inner orders over the admissible components gives
\[
 r(S_*)\byres{Lemma}{ranktransfer}{\ge}
 \sup_{\gamma<\lambda}\big(\lambda(j-1)+\gamma+1\big)
 =\lambda(j-1)+\lambda=\lambda j .
\]
At the empty prefix $j=b$. Taking the supremum over $b$ proves
the claim.
\end{proof}

For $p>2$ we obtain the matching upper bound below $\omega^2$
by embedding one interval of ordinals at a time into
$\ell_p(\ell_2)$. The embedding constants must be uniform on
each such interval in order to pass to the next limit.

\begin{proposition}\label{firstbig}
For $2<p<\infty$ and $\omega\le\xi<\omega^2$,
\[
            R_p^\xi\hookrightarrow\ell_p(\ell_2),\qquad
            h_p(R_p^\xi)=\omega^2 .
\]
\end{proposition}
\begin{proof}
Put $Z=\ell_p(\ell_2)$. We prove by induction on $k\ge1$ that there
exist embeddings $J_\xi:R_p^\xi\to Z$ satisfying
\[
 \|f\|_p\le\|J_\xi f\|_Z\le C_k\|f\|_p
                  \qquad(\xi<\omega k,\ f\in R_p^\xi).
\]
For $k=1$ take $C_1=1$ since $R_p^m$ is isometric to $\ell_p^{2^m}$.
At $\lambda=\omega k$ write $f=c+\sum_{\xi<\lambda}f_\xi$ with
finitely many nonzero independent centered terms. Rosenthal's
inequality \cite{R} gives
\[
 \|f\|_p^p\asymp_p |c|^p+
       \Big(\sum_\xi\|f_\xi\|_2^2\Big)^{p/2}+\sum_\xi\|f_\xi\|_p^p .
\]
Consequently the map
\[
 f\longmapsto (c,(f_\xi)_\xi,(J_\xi f_\xi)_\xi)
       \in\K\oplus_p\Big(\bigoplus_\xi L_2\Big)_2
       \oplus_p\ell_p(Z)\hookrightarrow Z
\]
extends to an embedding $J_\lambda$, after rescaling. For $m<\omega$,
\[
 R_p^{\lambda+m}\simeq\ell_p^{2^m}(R_p^\lambda)
   \xrightarrow{\ \Id\otimes J_\lambda\ }\ell_p^{2^m}(Z)
   \hookrightarrow Z
\]
with the same bounds for every $m$, since reindexing the
$\ell_p$ coordinates identifies $\ell_p^{2^m}(Z)$ isometrically
with $Z$. This completes the induction. Hence
\[
 \omega^2\overset{\text{Lemma~\ref{limitlower}}}{\le}
 h_p(R_p^\omega)\le h_p(R_p^\xi)\le h_p(Z)
 \overset{\text{Lemma~\ref{upper}}}{\le}\omega^2 .
 \qedhere
\]
\end{proof}

\begin{corollary}
For $2<p<\infty$ and $\xi<\omega_1$,
\[
       R_p^\xi\hookrightarrow\ell_p(\ell_2)
                     \quad\Longleftrightarrow\quad \xi<\omega^2 .
\]
\end{corollary}
\begin{proof}
For $\xi<\omega^2$ the construction in
Proposition~\ref{firstbig} gives the required embedding, including
the finite-dimensional case. If $\xi\ge\omega^2$, monotonicity
of the index rules out such an embedding, since
\[
 h_p(R_p^\xi)\ge h_p(R_p^{\omega^2})
 \byres{Lemma}{limitlower}{\ge}\omega^3
 >\omega^2\byres{Lemma}{upper}{\ge} h_p(\ell_p(\ell_2)).
 \qedhere
\]
\end{proof}

\begin{remark}\label{revembed}
The classification in \cite{A} should be distinguished from the
question about reverse embeddings in \cite[Problem~5]{BRS}.
For $1<p<2$ and $\omega\le\gamma<\omega_1$, Theorem~3.8
of \cite{A} rules out $R_p^{\gamma+\omega}\hookrightarrow R_p^\gamma$
over the reals. A complex embedding would, by restriction to
the real subspace of the domain and the identification following
\eqref{brsdef}, give
\[
 R_{p,\R}^{(\gamma+1)+\omega}
 =R_{p,\R}^{\gamma+\omega}\hookrightarrow R_{p,\R}^{\gamma+1},
\]
contrary to the same theorem at $\gamma+1$. For $p>2$ one has
\[
             R_p^{\omega\cdot3}\hookrightarrow\ell_p(\ell_2)
                       \hookrightarrow R_p^{\omega\cdot2}.
\]
The first arrow follows from the proof of Proposition~\ref{firstbig}.
For the second, also noted in \cite[Remark~1.10(b)]{DK},
use the independent components $R_p^{\omega+j}$,
$j\ge1$. In component $j$ take $2^{j/p}\one_{A_j}g_j$, where
$A_j$ is an atom of the first $j$ digits and $g_j$ is a Rademacher
sum in the remaining $R_p^\omega$. Let $a_j$ be the Euclidean
norm of the coefficient vector of $g_j$. Rosenthal's inequality gives
\[
 \Big\|\sum_j2^{j/p}\one_{A_j}g_j\Big\|_p
 \asymp_p\max\left\{\|(a_j)\|_p,
   \|(2^{-j(1/2-1/p)}a_j)\|_2\right\}\asymp_p\|(a_j)\|_p .
\]
The last comparison follows from H\"older's inequality.
\end{remark}

\subsection{Comparison with the results of Dutta and Khurana}\label{sec:dk}
For $2<p<\infty$, our computations for $\ell_p$ and $R_p^\omega$
differ from those of Dutta and Khurana \cite{DK} (hereafter DK).
We first locate the discrepancy using only the lower estimate
in Lemma~\ref{lower}. For two fixed spaces we then determine
the order of growth of the least possible distortion in
DK Lemma~2.1 as the number of successor steps increases.

\begin{remark}\label{dkremark}
The stabilization argument in Section~\ref{sec:sequence}
shows that the two definitions of the index agree. In array
notation a restriction from level $n$ to level $m<n$ sums the
descendants of each atom with the factor $2^{-(n-m)/p}$.

Already the case $b=2$ of our Lemma~\ref{lower} gives
\[
 H_{\omega\cdot 2}^{1/6}(\ell_p)\ne\varnothing,\qquad
 h_p(R_p^\omega)\ge h_p(\ell_p)\byres{Lemma}{lower}{\ge}\omega\cdot 2+1.
\]
Here one may use the standard embedding of $\ell_p$ into
$R_p^\omega$. For a direct verification, in independent finite
components $R_p^{j+1}$ take centered variables $z_j$ taking the values
$\pm 2^{j/p}$ with probability $2^{-j-1}$ each and zero otherwise.
Then $\|z_j\|_p=1$ and $\|z_j\|_2=2^{-j(1/2-1/p)}$.
For $1/r=1/2-1/p$ we have $\sum_j\|z_j\|_2^r=\sum_j2^{-j}<\infty$.
H\"older's inequality and Rosenthal's inequality \cite{R} give
$\|\sum_j a_jz_j\|_p\asymp_p\|(a_j)\|_p$.
This contradicts the values $\omega$ and $\omega\cdot2$ for
$\ell_p$ and $R_p^\omega$, respectively, in DK Proposition~2.5 (p.~1122)
and DK Theorem~2.2 (stated on p.~1121 and proved on p.~1123).
It also contradicts the implication
$X\hookrightarrow\ell_p\Rightarrow h_p(X)=\omega$ in DK
Corollary~2.8, by taking $X=\ell_p$. No upper estimate for the
index is needed here. The computation of $h_p(1,\ell_p)$ in
DK Lemma~2.4 concerns only the isometric case.
\end{remark}

We next examine the uniformity in $n$ asserted in
\cite[Lemma~2.1]{DK}. For the rest of this subsection we work
over the real field and fix $2<p<\infty$.
For a subspace $X$ of $L_p$ write $W(X)=(X)_{p,2,(1)}$ as in
\cite[Definition~1.1]{DK}, so that
\begin{equation}\label{dknorm}
 \|(f_j)\|_{W(X)}
 =\max\left\{\Big(\sum_j\|f_j\|_p^p\Big)^{1/p},
             \Big(\sum_j\|f_j\|_2^2\Big)^{1/2}\right\}.
\end{equation}
Let $R_{p,0}^\xi$ be the mean-zero part of $R_p^\xi$ and set
\[
 K_n(X)=\inf\{\|J\|\,\|J^{-1}\|:
             J:R_{p,0}^{\omega+n}\hookrightarrow W(X)\},
\]
where the inverse is taken on the range and $\inf\varnothing=\infty$.
For fixed $X,p$ and $0<\delta\le1$, DK Lemma~2.1 asserts
a bound uniform in $n$, namely
\[
 \exists\,K=K(X,p,\delta)<\infty\quad\forall n\in\N\quad
 \big[H_{\omega+n}^\delta(X)\ne\varnothing
          \ \Longrightarrow\ K_n(X)\le K\big].
\]
Indeed, a bound on the distortions gives the same bound on the
infima. Conversely, a bound $K$ on the infima allows us to choose
an embedding of distortion less than $K+1$ for every admissible
$n$. The embeddings may depend on $n$. The point is that $K$
must work for all such $n$ once $X,p,\delta$ are fixed.

Choose disjoint intervals $I_j$ of length $2^{-j}$, $j\ge1$.
Let $w_j$ take the values $2^{j/p}$ and $-2^{j/p}$ on the
two halves of $I_j$ and vanish off $I_j$. Put
$X_{\rm d}=\overline{\spn}\{w_j:j\ge1\}$, where the subscript
stands for disjoint supports, and put $R=R_p^\omega$.

\begin{proposition}\label{dksharp}
Let $2<p<\infty$ and put $a=1/2-1/p$. There exist constants
$0<c_p\le C_p<\infty$ such that for each $X\in\{X_{\rm d},R\}$
one can fix $0<\delta_X\le1$ for which, simultaneously for every
$n\in\N$,
\[
 H_{\omega+n}^{\delta_X}(X)\ne\varnothing,\qquad
 c_p 2^{na}\le K_n(X)\le C_p 2^{na}.
\]
For $X=X_{\rm d}$ one may take $\delta_{X_{\rm d}}=1/6$, and
$K_n(X_{\rm d})\ge 2^{na}$ for every $n\in\N$.
\end{proposition}
\begin{proof}
Let $V_X:\ell_p\to X$ be the map sending the $j$th unit vector
to $w_j$ for $X=X_{\rm d}$ and to $z_j$ for $X=R$.
The former is an isometry by disjointness, and the latter is
an isomorphic embedding by Remark~\ref{dkremark}. Put
$\delta_X=(6\|V_X\|\|V_X^{-1}\|)^{-1}$. For $n\in\N$,
\[
 \begin{aligned}
 H_{\omega\cdot2}^{1/6}(\ell_p)\ne\varnothing
 &\ \Longrightarrow\ H_{\omega+n}^{1/6}(\ell_p)\ne\varnothing\\
 &\ \Longrightarrow\ H_{\omega+n}^{\delta_X}(X)\ne\varnothing .
 \end{aligned}
\]
Here we used Lemma~\ref{lower} with $b=2$, the inequality
$\omega+n<\omega\cdot2$ and the map $T\mapsto V_XT/\|V_X\|$.

We first obtain a lower estimate valid for any Hilbert space $H$
in the target $\ell_p\oplus_\infty H$. Write $d=2^n$. By
\eqref{brsdef}, the map
\[
 (f_i)_{i=1}^d\longmapsto d^{1/p}\sum_{i=1}^d\one_{A_i}f_i
\]
is an isometry from $\ell_p^d(R)$ onto $R_p^{\omega+n}$, where
$A_i$ are the atoms of the first $n$ digits. Take one independent
sign from each of infinitely many components of $R$ and let $E$
be their closed span. By Khintchine's inequality $E\simeq\ell_2$.
Since $E$ consists of mean-zero functions, the displayed map
sends $\ell_p^d(E)$ into $R_{p,0}^{\omega+n}$.

Let $J=(A_0,B_0):\ell_p^d(E)\to\ell_p\oplus_\infty H$ be an
embedding and set $K=\|J\|\,\|J^{-1}\|$, where the inverse is
taken on the range. Rescaling $J$, we may assume that
$\|x\|\le\|Jx\|\le K\|x\|$. We claim that $K\ge d^{1/2-1/p}$.
Indeed, $\ell_2$ does not embed into $\ell_p$. To recall why,
the images of the Hilbert unit vectors under such an embedding
would be weakly null with norms bounded above and away from zero.
Choose a subsequence successively, making its $i$th vector smaller
than $2^{-i}$ in norm on the previously used initial coordinates,
then cut off a tail of norm below $2^{-i}$. The resulting disjoint
blocks have bounded norms and the approximation errors are
summable. Partial sums of this subsequence have norm $O(n^{1/p})$,
contradicting the lower bound of order $\sqrt n$.

For each $i$, the restriction of $A_0$ to the $i$th copy of
$E$ thus fails to be bounded below. Choose a unit vector $x_i$
in that copy with $\|A_0x_i\|_p<1$. Since $\|Jx_i\|\ge1$ and
the target carries the maximum norm, $\|B_0x_i\|_H\ge1$.
The $x_i$ belong to distinct summands, so
$\|\sum_i\varepsilon_i x_i\|=d^{1/p}$ for every choice of signs.
Taking independent symmetric signs and using the Hilbert space
identity for the second moment, we obtain
\[
 d\le\sum_{i=1}^d\|B_0x_i\|_H^2
   =\E\Big\|\sum_{i=1}^d\varepsilon_i B_0x_i\Big\|_H^2
   \le K^2d^{2/p}.
\]
It follows that every embedding of $R_{p,0}^{\omega+n}$ into
$\ell_p\oplus_\infty H$ has distortion at least $d^a$.
For $X_{\rm d}$, \eqref{dknorm} gives an isometric embedding of $W(X_{\rm d})$
into $\ell_p\oplus_\infty(\bigoplus_j L_2)_2$, since
$\ell_p(X_{\rm d})$ is isometric to $\ell_p$. Thus $K_n(X_{\rm d})\ge d^a$.

For $R$ we must also control the $L_2$ norm. Denote the
$\sigma$-field of the $j$th independent finite component by
$\mathcal G_j$. For a finite sum $f=c+\sum_jg_j$ with each
$g_j$ centered and $\mathcal G_j$-measurable, independence gives
\[
 c=\E f,\qquad g_j=\E(f\mid\mathcal G_j)-\E f .
\]
Thus $Af=(c,(g_j)_j)$ defines a linear map into the $\ell_p$-sum
of the scalar field and the finite dyadic $L_p$ spaces, which we
identify isometrically with $\ell_p$. Rosenthal's inequality
\cite{R} applied to $f-c$ gives
\[
 \|f-c\|_p\asymp_p
 \max\left\{\Big(\sum_j\|g_j\|_p^p\Big)^{1/p},
             \Big(\sum_j\|g_j\|_2^2\Big)^{1/2}\right\}.
\]
Since $|c|\le\|f\|_p$ and $\|f-c\|_p\le2\|f\|_p$, we have
$\|Af\|_{\ell_p}\lesssim_p\|f\|_p$. Hence $A$ extends uniquely
to a bounded linear map on $R$. Using
$\|f\|_2^2=|c|^2+\sum_j\|g_j\|_2^2$ on finite sums and passing
to the limit in both norms, we obtain
\begin{equation}\label{dkdiag}
 \|f\|_p\asymp_p\max\{\|Af\|_{\ell_p},\|f\|_2\}\qquad(f\in R).
\end{equation}
Consequently, writing $H=(\bigoplus_i L_2)_2$, we have
\[
 \|(f_i)\|_{W(R)}
 \byeq{dkdiag}{\asymp}_p
 \max\left\{\Big(\sum_i\|Af_i\|_{\ell_p}^p\Big)^{1/p},
                  \|(f_i)\|_H\right\}.
\]
Indeed, in applying \eqref{dkdiag} to the first term of
\eqref{dknorm}, the extra term $(\sum_i\|f_i\|_2^p)^{1/p}$
is bounded by $\|(f_i)\|_H$. Thus $W(R)$ embeds into
$\ell_p\oplus_\infty H$ with distortion depending only on $p$.
Composition with this embedding gives $d^a\lesssim_p K_n(R)$.

For the upper estimate, identify $L_2$ isometrically with $\ell_2$
and apply \eqref{dkdiag} to each of the $d$ sections. Write
$u_i=Af_i$ and let $v_i\in\ell_2$ correspond to $f_i\in L_2$
under this identification. Put
\[
 L=\Big(\sum_{i=1}^d\max\{\|u_i\|_p,\|v_i\|_2\}^p\Big)^{1/p}
       \byeq{dkdiag}{\asymp}_p\|(f_i)\|_{\ell_p^d(R)}.
\]
The norm of the concatenated pair satisfies
\[
 2^{-1/p}L\le
 \max\left\{\Big(\sum_i\|u_i\|_p^p\Big)^{1/p},
             \Big(\sum_i\|v_i\|_2^2\Big)^{1/2}\right\}
 \le d^a L .
\]
Indeed, put $s_i=\|u_i\|_p$, $t_i=\|v_i\|_2$ and
$M=\max\{\|s\|_p,\|t\|_2\}$. Then
\[
 \begin{aligned}
 L^p&=\sum_i\max\{s_i^p,t_i^p\}
       \le\|s\|_p^p+\|t\|_p^p\le2M^p,\\
 M&\le\max\{\|s\|_p,d^a\|t\|_p\}\le d^a L .
 \end{aligned}
\]
Thus the concatenation defines an embedding
$J_d:R_p^{\omega+n}\to\ell_p\oplus_\infty\ell_2$ of distortion
at most $C_p d^a$.

It remains to embed this last sum into $W(X)$ uniformly in $n$.
Normalize $V_X$ to have norm one, so that
$\|V_X^{-1}\|\lesssim_p1$. Take $w=w_1$ in $X_{\rm d}$ and a
Rademacher function in $R$. In either case $\|w\|_p=1$ and
$\|w\|_2\ge2^{-a}$. For $u\in\ell_p$, $v\in\ell_2$ define
$J_X(u,v)=(V_Xu,v_1w,v_2w,\ldots)$. By \eqref{dknorm},
\[
 \max\{\|V_Xu\|_p,2^{-a}\|v\|_2\}
 \le\|J_X(u,v)\|_{W(X)}
 \le\sqrt2\max\{\|u\|_p,\|v\|_2\}.
\]
Here we used $\|V_Xu\|_2\le\|V_Xu\|_p$ and $\|v\|_p\le\|v\|_2$.
For $J=(J_XJ_d)|_{R_{p,0}^{\omega+n}}$, it follows that
\[
 K_n(X)\le\|J\|\|J^{-1}\|
 \le\|J_X\|\|J_X^{-1}\|\,\|J_d\|\|J_d^{-1}\|
 \lesssim_p d^a=2^{na}.\qedhere
\]
\end{proof}

For each of the two spaces the same $\delta_X$ thus gives
\[
 \sup\{K_n(X):n\in\N,\ H_{\omega+n}^{\delta_X}(X)\ne\varnothing\}
 =\infty .
\]
For $X_{\rm d}$ this disproves the uniform bound in DK Lemma~2.1
even when every element of $X$ has mean zero. For $R_p^\omega$
it rules out precisely the uniform bound used on p.~1123
in the proof of DK Theorem~2.2.

We examine the passage from (2) to (3) on p.~1121 of DK.
Equation~(2) expresses the restriction of each extension to a
common parent. The difficulty in passing to independent sums
is that the individual $L_p$ estimates give no corresponding
lower estimate in $L_2$. To see the obstruction first on lines,
let $(\varepsilon_j)$ be independent symmetric signs and let
$z_j$ be as in Remark~\ref{dkremark}.
The maps $a\varepsilon_j\mapsto az_j$ are isometries on the
individual lines. Nevertheless,
\[
 \frac{\|\sum_{j=1}^n z_j\|_p}{\|\sum_{j=1}^n\varepsilon_j\|_p}
 \le\frac{\|\sum_{j=1}^n z_j\|_p}{\|\sum_{j=1}^n\varepsilon_j\|_2}
 \lesssim_p n^{1/p-1/2}\longrightarrow0 .
\]
Thus the induced map on independent sums fails to be bounded below.

The same obstruction arises for the $(p,2,(1))$ sums of these
maps. Put $a=1/2-1/p$. Taking the first $n$ coefficients equal to
one, we get
\[
 \frac{\|(z_j)_{j=1}^n\|_{W(R)}}
      {\|(\varepsilon_j)_{j=1}^n\|_{W(L_p)}}
 \byeq{dknorm}{=}
 \frac{\max\{n^{1/p},(\sum_{j=1}^n 2^{-2ja})^{1/2}\}}{\sqrt n}
 \lesssim_p n^{-a}\longrightarrow0 .
\]

We now construct extensions with a common parent as in (2) of DK.
The obstruction persists if we replace each map by any uniformly
bounded linear map into the same descendant space.

\begin{example}\label{dkparent}
Fix $n\in\N$ and put $m=n$, $\delta=1/6$ and $a=1/2-1/p$.
Let $V:\ell_p\to X_{\rm d}$ be the isometry $Ve_j=w_j$.
Use the maps $T_{\boldsymbol m}$ in the proof of
Lemma~\ref{lower} with $b=2$. Choose the isometries $J_{i,l}$
on pairwise disjoint finite coordinate blocks, with the block
for $J_{2,m+k+1}$ contained in $\{j:j\ge k\}$ for every $k\ge1$.
This is possible by enumerating the pairs $(i,l)$ and placing
each new block sufficiently far out. Put
\[
 \begin{aligned}
 U&=VT_{(0)},& P&=VT_{(0,m)},\\
 W_k&=VT_{(0,m,m+k+1)},& V_k&=W_k|_{D_{m+1}} .
 \end{aligned}
\]
The proof of Lemma~\ref{lower} gives
$U\in H_{\omega\cdot2}^\delta(X_{\rm d})$ and
$P\in H_\omega^\delta(X_{\rm d})$. Since $W_k$ extends $V_k$
by $k$ levels, successive restrictions give
\[
 U\in H_{\omega+n}^\delta(X_{\rm d}),\qquad
 U\prec P\prec V_k\prec W_k,\qquad V_k\in H_k^\delta(X_{\rm d}).
\]
In particular, $W_k|_{D_m}=P$ for every $k$. Fix $I\in\D_m$.
In the normalized array notation, the common parent satisfies
\[
 2^{m/p}P\one_I
 =2^{-(k+1)/p}\!
   \sum_{\substack{J\in\D_{m+k+1}\\J\subseteq I}}
           2^{(m+k+1)/p} W_k\one_J ,
\]
which is precisely (2) in DK. Denote the corresponding
descendant space by
\[
 \mathcal W_k=\spn\{W_k\one_J:J\in\D_{m+k+1},\ J\subseteq I\}
 =\{W_k f:f\in D_{m+k+1},\ f=\one_I f\}.
\]

Let $u$ denote the $k$ digits immediately following the first $m$
digits. Define $L_k:D_k\to D_{m+k+1}$ and $A_k:D_k\to X_{\rm d}$ by
\[
 L_k f=|I|^{-1/p}\one_I f(u),\qquad A_k=W_kL_k .
\]
Then $L_k$ is an isometry, $A_k(D_k)\subseteq\mathcal W_k$ and
\[
 \delta\|f\|_p\le\|A_k f\|_p\le\|f\|_p,\qquad
 A_k\one=|I|^{-1/p}P\one_I .
\]
Thus each $\mathcal W_k$ contains a copy of $\ell_p^{2^k}$ with
distortion at most $6$, and the maps $A_k$ agree on constants.

Put $D_k^0=\{f\in D_k:\E f=0\}$ and write $f^{(k)}$ for the copy
of $f$ on the $k$th coordinate of the relevant product space.
For linear maps $B_k:D_k^0\to\mathcal W_k$ consider the map
on finite sums given by
\begin{equation}\label{dkblocks}
 \sum_k f_k^{(k)}\longmapsto\sum_k(B_k f_k)^{(k)}
 \qquad(f_k\in D_k^0).
\end{equation}
Conditional expectation onto the $k$th input coordinate recovers
$f_k^{(k)}$, so this map is well defined. The restriction to
centered inputs matters here. The constants $1$ and $-1$ on two
input coordinates cancel, whereas two independent copies of
the nonzero centered function $|I|^{-1/p}P\one_I$ have a
difference of positive variance.

First take $B_k=A_k|_{D_k^0}$. Let $r_1(u)=(-1)^{u_1}$ and
put $g_k=A_kr_1$.
Since $E_mL_kr_1=0$, only the last difference contributes, so
\[
 g_k=c\,VJ_{2,m+k+1}L_kr_1,\qquad
 c=\frac1{2\cdot3^{1/p}},\qquad \|g_k\|_p=c .
\]
The functions $w_j$ are centered and have disjoint supports of
measure $2^{-j}$. Hence $\E g_k=0$ and H\"older's inequality gives
\[
 \pr(\supp g_k)\le\sum_{j\ge k}2^{-j}=2^{1-k},\qquad
 \|g_k\|_2\le\pr(\supp g_k)^a\|g_k\|_p\le c\,2^{(1-k)a}.
\]
The copies on distinct coordinates are independent.
By Rosenthal's inequality \cite{R} and orthogonality,
\[
 \begin{aligned}
 \Big\|\sum_{k=1}^N g_k^{(k)}\Big\|_p
 &\lesssim_p c\max\Big\{N^{1/p},
           \Big(\sum_{k=1}^N 2^{-2(k-1)a}\Big)^{1/2}\Big\}
 \lesssim_p N^{1/p},\\
 \Big\|\sum_{k=1}^N r_1^{(k)}\Big\|_p
 &\ge\Big\|\sum_{k=1}^N r_1^{(k)}\Big\|_2=\sqrt N .
 \end{aligned}
\]
Thus the ratio of the output norm to the input norm is
$O_p(N^{-a})$.

We claim that \eqref{dkblocks} fails to be bounded below for
every choice of the $B_k$ with $K:=\sup_k\|B_k\|<\infty$.
Let $Q_{<k}$ be the coordinate projection of $X_{\rm d}$ onto
$\spn\{w_j:1\le j<k\}$. For $f\in D_{m+k+1}$ supported on $I$,
the definition of $T_{\boldsymbol m}$ gives
\[
 \begin{aligned}
 W_k f&=P(E_m f)+cVJ_{2,m+k+1}(f-E_m f),\\
 E_m f&=|I|^{-1}\Big(\int_I f\Big)\one_I .
 \end{aligned}
\]
The second term in the first identity is annihilated by $Q_{<k}$.
Consequently
\[
 Q_{<k}\mathcal W_k\subseteq\spn\{Q_{<k}P\one_I\},\qquad
 \dim Q_{<k}\mathcal W_k\le1 .
\]
For $k\ge2$ restrict $Q_{<k}B_k$ to the three-dimensional
subspace $D_2^0$ of $D_k^0$. Choose $f_k$ in the kernel of this
restriction with $\|f_k\|_p=1$. Since $f_k$ is constant on four
equiprobable atoms and $B_k f_k$ is supported on
$\bigcup_{j\ge k}I_j$, we obtain
\[
 1=\|f_k\|_p\le 4^a\|f_k\|_2,\qquad
 \|B_k f_k\|_2\le 2^{(1-k)a}\|B_k f_k\|_p\le K2^{(1-k)a}.
\]
All the functions in $\mathcal W_k$ are centered. By orthogonality
on the input side and Rosenthal's inequality on the output side,
\[
 \begin{aligned}
 \Big\|\sum_{k=2}^{N+1} f_k^{(k)}\Big\|_p
 &\ge\Big(\sum_{k=2}^{N+1}\|f_k\|_2^2\Big)^{1/2}
 \ge4^{-a}\sqrt N,\\
 \Big\|\sum_{k=2}^{N+1}(B_k f_k)^{(k)}\Big\|_p
 &\lesssim_p K\max\Big\{N^{1/p},
             \Big(\sum_{k=2}^{N+1}2^{-2(k-1)a}\Big)^{1/2}\Big\}
 \lesssim_p K N^{1/p}.
 \end{aligned}
\]
The ratio is at most $C_p K N^{-a}$, proving the claim.
In particular, no embedding of the form \eqref{dkblocks} exists,
since its norm would dominate every $\|B_k\|$.

To see the role of the prescribed coordinates, put
\[
 Y=\overline{\spn}\{w^{(k)}:w\in\mathcal W_k,\ k\ge1\}.
\]
Let $t=(t_1,\ldots,t_m)$ be the binary string corresponding
to $I$. In the notation of DK (pp.~1118 and 1121), the independent
sum $X_{t_1\ldots t_m}$ includes the constants. Thus
\[
 X_{t_1\ldots t_m}=\R\one\oplus Y,\qquad
 (X_{t_1\ldots t_m})_0=Y .
\]
Indeed, every element of each $\mathcal W_k$ has mean zero,
so $Y\subseteq\ker\E$. On the algebraic sum of the constants
and the coordinate spaces, $f\mapsto f-\E f$ deletes the
constant term and fixes each coordinate space. By continuity
and density this projection has range $Y$ on $X_{t_1\ldots t_m}$.
The displayed direct sum is topological.

On the input side, the same projection sends each finite sum
of independent dyadic functions to the sum of their centered
parts. Hence, by \eqref{brsdef},
\[
 R_{p,0}^\omega
 =\overline{\spn}\{f^{(k)}: f\in D_k^0,\ k\ge1\}.
\]
We now show that $R_{p,0}^\omega$ embeds into $Y$ with distortion
depending only on $p$ if the embedding may mix coordinates.

On the odd coordinates take $u_i=g_{2i-1}^{(2i-1)}/c$.
Then $\|u_i\|_p=1$ and $\|u_i\|_2\le2^{-2(i-1)a}$. With $1/r=a$,
H\"older's inequality gives
\[
 \Big(\sum_i |s_i|^2\|u_i\|_2^2\Big)^{1/2}
 \le\|(s_i)\|_p\Big(\sum_i\|u_i\|_2^r\Big)^{1/r}
 \lesssim_p\|(s_i)\|_p .
\]
Hence $\|\sum_i s_i u_i\|_p\asymp_p\|(s_i)\|_p$ for all finitely
supported scalar sequences, by Rosenthal's inequality.

Since $W_k\one_I=P\one_I$ for every $k$, the function
$v=P\one_I/\|P\one_I\|_2$ belongs to every $\mathcal W_k$.
Choose an integer $L$ with $L^{-a}\|v\|_p\le1$ and partition
the even indices into sets $J_i$ of cardinality $L$. Put
\[
 z_i=L^{-1/2}\sum_{k\in J_i}v^{(k)} .
\]
The $z_i$ are independent and centered. Since $\|v\|_2=1$,
\[
 \|z_i\|_2=1,\qquad
 \|z_i\|_p\lesssim_p\max\{1,L^{1/p-1/2}\|v\|_p\}=1 .
\]
Another application of Rosenthal's inequality gives
\[
 \|(t_i)\|_2\le\Big\|\sum_i t_i z_i\Big\|_p
 \lesssim_p\max\{\|(t_i)\|_p,\|(t_i)\|_2\}=\|(t_i)\|_2 .
\]
Conditional expectation onto the odd or the even coordinates
recovers the corresponding sum. Thus
\[
 \Big\|\sum_i s_i u_i+\sum_i t_i z_i\Big\|_p
 \asymp_p\max\{\|(s_i)\|_p,\|(t_i)\|_2\}.
\]
By density this gives an embedding of $\ell_p\oplus_\infty\ell_2$
into $Y$. Although $L$ may depend on $m$ and $I$, the two norm
estimates depend only on $p$. Identifying $L_2$ with $\ell_2$
and applying \eqref{dkdiag} to $f\mapsto(Af,f)$ gives the
required embedding of $R_{p,0}^\omega$ into $Y$.
\end{example}

Example~\ref{dkparent} shows why (3) on p.~1121 of DK does
not follow from (2) by taking the independent sum of the
individual embeddings. It leaves open whether an embedding
that mixes coordinates can attain the particular bound
$1/\delta$ in (3) for this example. Proposition~\ref{dksharp}
addresses the conclusion of DK Lemma~2.1 itself. Its lower
bound applies to every embedding into $W(X)$, with no
restriction on how it acts on the coordinates.

There is a separate obstruction to the identification following
(3) in DK. By the successor definition on p.~1118, the space
$R_{p,0}^{\omega+m}$ consists of $d=2^m$ sections $f_i\in R_p^\omega$
satisfying $\sum_i\E f_i=0$. Its norm is
$(d^{-1}\sum_i\|f_i\|_p^p)^{1/p}$. The independent sum
of $d$ copies of $R_{p,0}^\omega$ embeds isometrically into
$R_p^\omega$, uniformly in $d$. Indeed, assign the $j$th finite
component of copy $i$ to a distinct component $k(i,j)\ge j$,
using only its first $j$ digits and keeping the common constant.
All finite joint distributions are preserved.
By \eqref{dkdiag} $R_p^\omega$ embeds into
$\ell_p\oplus_\infty L_2$ with distortion depending only on $p$.
The lower estimate $2^{m(1/2-1/p)}$ in the proof of
Proposition~\ref{dksharp} therefore precludes even an isomorphism
with distortion bounded independently of $m$.

\section{Tree representations and the index at \texorpdfstring{$p=1$}{p = 1}}\label{paths}

We return to the computation of $h_p(R_p^\alpha)$.
Lemma~\ref{limitlower} gives a lower bound at every nonzero
limit ordinal. For the upper bound we represent the recursion
\eqref{brsdef} by a tree and select extensions of a node according
to the paths on which their mass is concentrated. We develop
this selection argument for use here and in
Sections~\ref{smindex} and~\ref{bigindex}, and then prove
\eqref{ans1}.

We group the variables in \eqref{brsdef} along a countable
well-founded tree $\mathcal T$ with deterministic root $o$.
Let $P_v=\{u:u\preceq v\}$ be the finite path to $v$. The vertex
variables $(x_v)_{v\in\mathcal T}$ are independent. An internal
vertex carries finitely many binary digits, possibly none.
A terminal vertex $v$ may carry any closed subspace $X_v$ of
$L_p$ on its probability space with $\one\in X_v$. For internal vertices
write $X_v$ for the full $L_p$ of their digits. The tree space is
the closed span of constants and terms of the form
\[
 f_v=f_v(x_{P_v\setminus\{v\}},x_v),\qquad
 f_v(x_{P_v\setminus\{v\}},\cdot)\in X_v,\qquad
 \int f_v\,d\pr_v=0\quad(v\ne o),
\]
where $\pr_v$ denotes the law of $x_v$.

Let $A=0$ or a countable limit ordinal and write
$\alpha=A+\beta$, $\beta=\omega\zeta+m$, $m<\omega$.
At the first vertex below $o$ place the $m$ digits in
\[
 R_p^\alpha=L_p(\D_m;R_p^{A+\omega\zeta}).
\]
If $A+\omega\zeta>0$, its independent components have indices
$\xi<A+\omega\zeta$. For $\xi<A$ retain $R_p^\xi$ as a terminal
space. For $\xi=A+\gamma$ with $\gamma<\omega\zeta$, repeat the
construction. When $A=0$ the recursion stops at finite ordinals.
Centering the components at each step gives the stated representation,
and the quotient $\zeta$ decreases strictly at each nonterminal descent.

Identify paths with their indicators and put
\[
 K=\{P_v:v\in\mathcal T\}\subseteq\{0,1\}^{\mathcal T},\qquad
 C_u=\{P_v:u\in P_v\}.
\]
Every pointwise limit of paths is an ancestor-closed chain containing
$o$, hence a finite path. Thus $K$ is compact and metrizable, each
$C_u$ is clopen, and $B_{C(K)^*}$ is weak-star sequentially compact.
Write $K^{(\xi)}$ for the $\xi$th Cantor--Bendixson derivative
of $K$ and $\mathrm{CB}(K)$ for the least $\xi$ such that
$K^{(\xi)}=\varnothing$. For the vertex rank $r(v)=\sup\{r(w)+1:w\text{ a child of }v\}$,
with $\sup\varnothing=0$, induction gives
\[
 P_v\notin K^{(r(v)+1)},\qquad
 r(v)\le 1+\zeta_v\quad(v\ne o\text{ with quotient }\zeta_v),
 \qquad \mathrm{CB}(K)\le 1+\zeta+3 .
\]
Indeed, $C_v\cap K^{(r(v))}\subseteq\{P_v\}$, and nonterminal
children have smaller quotients. The last bound includes the root.

All finite ancestor-closed sets below contain $o$. For $F\subseteq G$
of this kind and a union $D$ of complete descendant subtrees
excluding $o$, put
\[
 [G:F]=\bigcup_{u\in G\setminus F}C_u,\qquad
 P_F=\E_F,\qquad \Pi_D=I-\E_{D^c},\qquad \|\Pi_D\|\le2 .
\]
Here $\E_S$ conditions on $(x_v)_{v\in S}$. By centering,
$P_F$ retains the constants and the terms in $F$, while $\Pi_D$
retains precisely the terms in $D$.

For weak-star compact $L\subseteq C(K)^*$ and $\varepsilon>0$ set
\[
 s_\varepsilon L=
 \{\mu\in L:\operatorname{diam}(U\cap L)>\varepsilon
    \text{ for every weak-star neighborhood }U\text{ of }\mu\}.
\]
Take intersections at limit stages. The map $t\mapsto\delta_t$ is a
weak-star homeomorphism of $K$ onto the point masses in $C(K)^*$,
and $\|\delta_t-\delta_u\|=2$ for $t\ne u$. Thus for $0<\varepsilon<2$,
\[
 s_\varepsilon^\rho\{\delta_t:t\in K\}
       =\{\delta_t:t\in K^{(\rho)}\}.
\]
Causey's formula for $C(K)$ \cite[Theorem~1.1]{Causey}, also
obtained from his convex hull theorem \cite{CauseyHull}, gives
\begin{equation}\label{sz}
 \mathrm{Sz}_\varepsilon(C(K))
 =\min\{\rho:s_\varepsilon^\rho B_{C(K)^*}=\varnothing\}
 \le\mathrm{Sz}(C(K))
 =\min\{\omega^\xi:\mathrm{CB}(K)\le\omega^\xi\}.
\end{equation}
By compactness the first empty derivative has successor order,
so the inequality is strict when $\mathrm{Sz}(C(K))$ is a limit.

At each extension we shall record the mass of the paths that
meet the newly chosen vertices. We need several extensions for
which the mass assigned to earlier choices is small. The next
lemma shows how much rank suffices to make these choices. Its
proof uses the fact that persistent mass on earlier paths would
give a nonempty Szlenk derivative beyond the bound in \eqref{sz}.

\begin{lemma}\label{game}
Consider states $(T,F)$ with $T$ a node in an extension order and
$F$ finite and ancestor-closed. Write $T\in H_\rho$ for rank at
least $\rho$. An admissible move
$(T,F)\longrightarrow(S,F^+)$ has data $(F^-,F^+,\nu)$ satisfying
\[
 T\prec S,\qquad F\subseteq F^-\subseteq F^+,\qquad
 \nu\ge0,\qquad \nu(K)\le1 ,
\]
where $F^\pm$ are finite and ancestor-closed and $\nu$ is a
Borel measure on $K$. Suppose that there is an ordinal $d>0$
with the following property. Given a state $(T,F)$, an ordinal
$\beta$ and a prescribed finite ancestor-closed $F^-\supseteq F$,
\[
 T\in H_{\beta+d}\quad\Longrightarrow\quad
 \exists\,(S,F^+,\nu)\quad\big[
 (T,F)\xrightarrow{\,F^-,\,\nu\,}(S,F^+),\ S\in H_\beta\big].
\]
Here the arrow denotes an admissible move with the specified
first enlargement $F^-$.
For $\eta>0$ and $b\in\N$ put
\[
 \sigma=\mathrm{Sz}_{\eta/2}(C(K)),\qquad
 d_1=d,\qquad d_{j+1}=d+d_j\sigma .
\]
If $T\in H_{\beta+d_b}$, there is a finite sequence of admissible
moves ending in $H_\beta$ from which one can select $b$ moves
in order, including the last move, such that
\begin{equation}\label{thin}
 F_*=F_1^-,\qquad
 \nu_i([F_{i-1}^+:F_*])<\eta\qquad(2\le i\le b).
\end{equation}
The subscripts enumerate only the selected moves. The set $F_1^-$ may be required to contain any prescribed
finite set.
\end{lemma}
\begin{proof}
We proceed by induction on $b$. The case $b=1$ follows from
the assumption on admissible moves. Suppose that the assertion
holds for $b=j$ and fails for $b=j+1$ at some
$T\in H_{\beta+d+d_j\sigma}$. We shall show that this implies
$s_{\eta/2}^\sigma B_{C(K)^*}\ne\varnothing$.

Assign the root label $\sigma$. At a vertex of label $\xi>0$
with node in $H_{\beta+d+d_j\xi}$ choose child labels
\[
 \xi_n=\tau\quad(\xi=\tau+1),\qquad
 \xi_n\uparrow\xi,\quad \xi_n<\xi\quad(\xi\text{ a limit}).
\]
Fix an increasing exhaustion $(E_n)$ of $\mathcal T$ by finite
ancestor-closed sets, eventually constant if $\mathcal T$ is
finite. The labels are countable since $\sigma$ is countable
by \eqref{sz}. For every $n$,
\[
 (\beta+d+d_j\xi_n)+d_j\le\beta+d+d_j\xi .
\]
Apply the induction hypothesis for $j$ from the current state
$(T',F')$, with terminal rank $\beta+d+d_j\xi_n$. Require the
first \emph{selected} move of this block to have $F^-$ containing
$F'\cup E_n$ and, at the root, also the ancestor closure of the
prescribed set. This is a requirement on the selected move
and leaves the starting state unchanged. Keep the entire
sequence of moves in the block. The last move is selected, so
the state it reaches can be used as the starting state at the
child of label $\xi_n$. Label the edge by the clopen set
\[
 U_n=[F_{\rm last}^+:F_{\rm first}^-],\qquad
 \one_{U_n}(P_v)\longrightarrow0\quad(v\in\mathcal T),
\]
using the first and last selected moves. The convergence follows
from the finiteness of $P_v$.

Next, at each leaf take a final move from $H_{\beta+d}$ into
$H_\beta$. Its measure $\nu$ satisfies $\nu(U)\ge\eta$ for each
edge set $U$ on that branch. Indeed, if $\nu(U)<\eta$, retain the entire sequence of moves
along the branch, but select only the $j$ moves on this edge
and the final move. The first $j$ satisfy \eqref{thin} by
induction, and for the final move the set in \eqref{thin} is
precisely $U$. This contradicts our assumption.

Finally, by induction on $\xi$, each vertex of label $\xi$ admits
a measure in $s_{\eta/2}^\xi B_{C(K)^*}$ satisfying all ancestral
constraints. For $\xi>0$ take a weak-star convergent subsequence
$\nu_n\to\nu$ of the child measures. The ancestral indicators are
continuous, and $\nu(U_n)\to0$ by dominated convergence. For
$\tau<\xi$, eventually
\[
 \nu_n\in s_{\eta/2}^\tau B_{C(K)^*},\qquad
 \|\nu_n-\nu\|\ge \nu_n(U_n)-\nu(U_n)\ge\eta-o(1).
\]
Weak-star closedness gives $\nu\in s_{\eta/2}^\tau B_{C(K)^*}$.
Every weak-star neighborhood of $\nu$ contains a $\nu_n$ in this
derivative at distance greater than $\eta/2$ from $\nu$. Thus
\[
 \nu\in\bigcap_{\tau<\xi}s_{\eta/2}^{\tau+1}B_{C(K)^*}
     =s_{\eta/2}^\xi B_{C(K)^*}.
\]
At the root this contradicts $s_{\eta/2}^\sigma B_{C(K)^*}=\varnothing$.
\end{proof}

To use Lemma~\ref{game}, we need a single measure that controls
all the subtree projections of a given vector. The next lemma
provides this measure. We shall also use its second estimate
when the vectors and the projections both vary.

\begin{lemma}\label{capacity}
Let $1\le s\le2$ and let $f=c+\sum_{v\in S}f_v$ be a finite
sum in the tree space for the exponent $s$, with each $f_v$
centered in its last variable as above. Let $\mathcal U$ be the
family of unions of complete subtrees excluding $o$. We also
allow $f$ to depend on an auxiliary variable on a separate
finite measure space. In that case the norm is taken on the product
space and all projections act on the tree variables alone. There exists a
probability measure $\nu$ supported on $\{P_v:v\in S\cup\{o\}\}$
such that
\begin{equation}\label{capineq}
 \|\Pi_D f\|_s^2\le C_s\|f\|_s^2\,\nu(\{P_v:v\in D\})
                            \qquad(D\in\mathcal U).
\end{equation}
For pairwise disjoint $D_1,\ldots,D_b\in\mathcal U$ and arbitrary
$z_1,\ldots,z_b$ in the tree space,
\begin{equation}\label{diagbound}
 \E_\varepsilon\Big\|\sum_i\varepsilon_i\Pi_{D_i}z_i\Big\|_s^s
 \le C_s\E_\varepsilon\Big\|\sum_i\varepsilon_i z_i\Big\|_s^s .
\end{equation}
\end{lemma}
\begin{proof}
First, let the $D_i$ be disjoint and set $D=\bigcup_iD_i$,
$Y_i=\Pi_{D_i}f$. Given the variables outside $D$ and any extra
parameters, the $Y_i$ are independent and centered. For conditionally
independent copies $Y_i'$ and fixed signs $\varepsilon_i$,
\[
 \Big\|\sum_i\varepsilon_iY_i\Big\|_s
 \le\Big\|\sum_i\varepsilon_i(Y_i-Y_i')\Big\|_s
 =\Big\|\sum_i(Y_i-Y_i')\Big\|_s
 \le2\|\Pi_Df\|_s\le4\|f\|_s .
\]
For two independent families of signs, orthogonality gives
\[
 \sum_i\varepsilon'_i\Pi_{D_i}z_i
 =\E_\varepsilon\Big(\sum_i\varepsilon_i\Pi_{D_i}\Big)
                    \Big(\sum_j\varepsilon_j\varepsilon'_j z_j\Big).
\]
By Jensen's inequality and the preceding bound,
\[
 \begin{aligned}
 \E_{\varepsilon'}\Big\|\sum_i\varepsilon'_i\Pi_{D_i}z_i\Big\|_s^s
 &\le4^s\E_{\varepsilon,\varepsilon'}
         \Big\|\sum_j\varepsilon_j\varepsilon'_jz_j\Big\|_s^s\\
 &=4^s\E_{\varepsilon'}\Big\|\sum_j\varepsilon'_j z_j\Big\|_s^s .
 \end{aligned}
\]
This proves \eqref{diagbound} by density. The Minkowski and
Khintchine inequalities give
\[
 \Big(\sum_i\|\Pi_{D_i}f\|_s^2\Big)^{1/2}
 \le\Big\|\Big(\sum_i|\Pi_{D_i}f|^2\Big)^{1/2}\Big\|_s
 \lesssim_s \|f\|_s.
\]

Next, restrict to the finite ancestor closure of $S\cup\{o\}$.
Write $\mathcal U_0$ for the family of distinct restrictions to
this tree. Extending each restricted subtree to all descendants
in $\mathcal T$ preserves disjointness and the projections on $f$.
For $D_1,\ldots,D_l\in\mathcal U_0$ with
$\max_v\sum_i\one_{D_i}(v)\le r$, $r\ge1$, select each $i$
independently with probability $1/(2r)$. Retain a component of a
selected $D_i$ only if its first vertex belongs to no other
selected union. Two intersecting components have comparable first
vertices, and the lower of these belongs to both selected unions.
Thus the retained components are disjoint across
indices, and each survives with probability at least
\[
 \frac1{2r}\Big(1-\frac{r-1}{2r}\Big)\ge\frac1{4r}.
\]
Thin further to give each component probability $1/(4r)$, writing
$D'_i$ for the resulting unions. This can be done by an extra
independent coin for each component, with success probability
$1/(4r)$ divided by its survival probability. Given selection of
$i$, each of its components now has probability $1/2$ of retention.
Since $\Pi$ acts by retaining the corresponding centered terms,
\[
 \E(\Pi_{D'_i}f\mid i\text{ selected})=\tfrac12\Pi_{D_i}f.
\]
The disjoint estimate and Jensen's inequality give
\[
 \frac1{8r}\sum_i\|\Pi_{D_i}f\|_s^2
 \le \E\sum_i\|\Pi_{D'_i}f\|_s^2\lesssim_s\|f\|_s^2 .
\]

To deduce \eqref{capineq}, first take nonnegative integer
weights $a_D$ and repeat each $D$ exactly $a_D$ times in the
preceding estimate. Dividing by a common denominator and then
using continuity, we obtain, for all $a_D\ge0$,
\[
 \sum_D a_D\|\Pi_D f\|_s^2\le
 C_s\|f\|_s^2\max_{v\in S\cup\{o\}}\sum_{D\ni v}a_D .
\]
The maximum may be taken over $S\cup\{o\}$ since membership passes
to descendants. Suppose $f\ne0$. A functional separating the
vector below from the indicated convex set would have nonnegative
coefficients, since the set is closed under subtraction of
nonnegative vectors. The preceding inequality rules out such a
functional. Thus
\[
 \Big(\frac{\|\Pi_Df\|_s^2}{C_s\|f\|_s^2}\Big)_D
 \in\operatorname{conv}\{(\one_D(v))_D:v\in S\cup\{o\}\}
       -\R_+^{\mathcal U_0},
\]
where $D$ ranges over $\mathcal U_0$. The convex coefficients
yield $\nu$ in \eqref{capineq}. For $f=0$ take $\nu=\delta_{P_o}$.
\end{proof}

We can now estimate the index at $p=1$. The key point is that
each extension forces a definite amount of mass on a new set
of paths, even when the mass is measured at a later node.

\begin{proposition}\label{oneexact}
For $1\le\xi<\omega_1$,
\[
 \omega^\xi\le\alpha<\omega^{\xi+1}
 \quad\Longrightarrow\quad h_1(R_1^\alpha)=\omega^{\xi+1}.
\]
\end{proposition}
\begin{proof}
Take $A=0$, so all vertex variables are finite. Write
\[
 \alpha=\omega\zeta+m,\quad m<\omega,\qquad
 \omega^\gamma\le\zeta<\omega^{\gamma+1}.
\]
Since $\omega^{1+\gamma}\le\omega\zeta+m<\omega^{1+\gamma+1}$,
we have $\xi=1+\gamma$. The estimate for the path space gives
$\mathrm{CB}(K)<\omega^{\gamma+1}$, since adding a finite ordinal
to $\zeta$ preserves this strict upper bound.

Fix $0<\delta\le1$. First, given a node in $H^\delta_{\beta+\omega}$
and an enlargement $F^-$, let $\kappa$ be the least positive atom
probability for $F^-$. Choose an extension $T:D_n\to R_1^\alpha$
in $H^\delta_\beta$ with
\[
 M=2^n\ge\frac{64}{\kappa\delta^4},\qquad
 \pr(E)\le\frac4{M\delta^2}
 \ \Longrightarrow\ 
 \|\E_{F^-}\one_E\|_\infty\le\frac4{\kappa M\delta^2}
                                  \le\frac{\delta^2}{16}.
\]
For $I\in\D_n$ put $x_I=T\one_I$. Since $\|x_I\|_1\le M^{-1}$,
\[
 \delta\le \E_\varepsilon\Big\|\sum_I\varepsilon_I x_I\Big\|_1
 \le\int\Big(\max_I|x_I|\sum_I|x_I|\Big)^{1/2}
 \le\Big(\int\max_I|x_I|\Big)^{1/2}.
\]
Choose $F^+\supseteq F^-$ finite and ancestor-closed with
\[
 z_I=P_{F^+}x_I,\qquad \sum_I\|z_I-x_I\|_1<\delta^2/16 .
\]
For $E_I=\{|z_I|>\delta^2/4\}$, Markov's inequality and the last
two estimates give
\[
 \pr(E_I)\le\frac4{M\delta^2},\qquad
 \sum_I\int_{E_I}|x_I|
 \ge\int\max_I|x_I|-\frac{\delta^2}4-\sum_I\|z_I-x_I\|_1
 \ge\frac{\delta^2}2 .
\]

Next, put $D=\{v:P_v\in[F^+:F^-]\}$. For $S=T$ or any extension
of $T$ let $y_J=S\one_J$ on its dyadic atoms. Compatibility and
independence give
\[
 x_I=\sum_{J\subseteq I}y_J,\qquad
 \E_{D^c}\one_{E_I}=\E_{F^-}\one_{E_I}\le\delta^2/16 .
\]
For $J\subseteq I$, the defining property of conditional
expectation gives
\[
 \begin{aligned}
 \int_{E_I}|\E_{D^c}y_J|
 &=\int(\E_{D^c}\one_{E_I})\,|\E_{D^c}y_J|\\
 &\le(\delta^2/16)\|\E_{D^c}y_J\|_1
 \le(\delta^2/16)\|y_J\|_1 .
 \end{aligned}
\]
Since $\sum_J\|y_J\|_1\le1$ and $\Pi_D=\Id-\E_{D^c}$,
\[
 \sum_J\|\Pi_D y_J\|_1
 \ge\sum_I\int_{E_I}|x_I|
      -\sum_I\sum_{J\subseteq I}\int_{E_I}|\E_{D^c}y_J|
 \ge \frac{\delta^2}2-\frac{\delta^2}{16}=\frac{7\delta^2}{16}.
\]

At the end of a finite branch use the last map $S$ and choose
a finite ancestor-closed $G$ with $\sum_J\|P_Gy_J-y_J\|_1<\delta^2/32$.
Put $f(J,\cdot)=P_Gy_J$ with counting measure in $J$. Then
$\|f\|_1\le1$. Lemma~\ref{capacity} supplies one measure $\nu$
for all edges of this branch, including the last, with
\[
 \|\Pi_D f\|_1\ge\frac{7\delta^2}{16}-2\frac{\delta^2}{32}
                 =\frac{3\delta^2}{8},\qquad
 \nu([F^+:F^-])\ge\frac{9\delta^4}{64C_1}=:\eta .
\]

Finally, let $\sigma=\mathrm{Sz}_{\eta/2}(C(K))<\omega^{\gamma+1}$.
Suppose that $H^\delta_{\omega\sigma}\ne\varnothing$. Start
with a node in this derivative and give the root label $\sigma$.
We use the tree from Lemma~\ref{game}, with one extension per
edge. At a vertex labelled $\rho=\tau+1$, give every child the
label $\tau$. At a nonzero limit $\rho$, choose labels
$\rho_n<\rho$ increasing to $\rho$. In both cases
$\omega\rho_n+\omega\le\omega\rho$. Thus, from a node in
$H^\delta_{\omega\rho}$ the preceding construction with
$\beta=\omega\rho_n$ gives the $n$th child in
$H^\delta_{\omega\rho_n}$.

For the $n$th child require $F^-$ to contain $E_n$ from the
exhaustion in the proof of Lemma~\ref{game}. Each finite path
is eventually contained in $E_n$, so the edge indicators
converge pointwise to zero along siblings. The measure at
each leaf satisfies all the constraints along its branch.
The weak-star induction in Lemma~\ref{game} therefore gives
$s_{\eta/2}^\sigma B_{C(K)^*}\ne\varnothing$, a contradiction.
By Lemma~\ref{limitlower} and monotonicity,
\[
 \omega^{\xi+1}\le h_1(R_1^{\omega^\xi})\le h_1(R_1^\alpha)
 \le\omega\cdot\omega^{\gamma+1}
 =\omega^{(1+\gamma)+1}=\omega^{\xi+1}.\qedhere
\]
\end{proof}

\section{The computation of \texorpdfstring{$h_p(R_p^\alpha)$}{hp(Rp alpha)} for \texorpdfstring{$1<p<2$}{1 < p < 2}}\label{smindex}

We use the tree representation of Section~\ref{paths} to prove
the upper bound in \eqref{ans2}. We weaken the lower estimate
required of a node by testing it on a random sign function and
taking the expectation. Every node with a uniform lower bound
passes this test. For the reverse inequality we combine the
rank transfer lemma with a decoupling argument that preserves
norm estimates for independent sums.

Fix $1\le p<2$ and put $a=p/2$. For independent signs
$(\varepsilon_I)_{I\in\D_m}$ and a contraction $T:D_m\to X$, write
\[
 \begin{gathered}
 r^{(m)}=\sum_{I\in\D_m}\varepsilon_I\one_I,\qquad
 e(T)=\E\|Tr^{(m)}\|^p,\\
 \mathcal S_\delta(X)=
 \bigcup_{m\ge0}\{T\in\B(D_m,X):\|T\|\le1,\ e(T)\ge\delta\}.
 \end{gathered}
\]
Let $\mathcal S_\delta^\gamma(X)$ denote the $\gamma$th derivative
under strict extension within $\mathcal S_\delta(X)$. We impose
no sign condition on earlier restrictions. Define
\[
 X\in(S_\lambda)\quad\Longleftrightarrow\quad
 \forall\delta>0\ \exists\gamma<\lambda\quad
                  \mathcal S_\delta^\gamma(X)=\varnothing .
\]
Every $\delta$-node passes the sign test at threshold $\delta^p$.
Induction on $\gamma$ therefore gives
\[
 H_\gamma^\delta(X)\subseteq\mathcal S_{\delta^p}^\gamma(X),
 \qquad
 X\in(S_\lambda)\ \Longrightarrow\ h_p(X)\le\lambda
 \quad(X\text{ separable}).
\]
If $c\|x\|\le\|Jx\|\le\|x\|$ for $J:X\to Y$ and $c>0$, then
\[
 T\in\mathcal S_\delta^\gamma(X)
 \ \Longrightarrow\ JT\in\mathcal S_{c^p\delta}^\gamma(Y).
\]
Thus $(S_\lambda)$ passes to isomorphic subspaces. For
$\dim X<\infty$, comparison with a Euclidean norm gives
\[
 e(T)\le C_X\Big(\sum_{I\in\D_m}\|T\one_I\|^2\Big)^a
      \le C_X 2^{m(a-1)}\longrightarrow0 ,
\]
so each $\mathcal S_\delta(X)$ has bounded levels and $X\in(S_\omega)$.

If $\lambda=\omega^\xi$, $\xi>0$, then
\[
 X_1,\ldots,X_d\in(S_\lambda)
       \quad\Longrightarrow\quad X=\Big(\bigoplus_{j=1}^d X_j\Big)_p
                                      \in(S_\lambda).
\]
Indeed, color each $T\in\mathcal S_\delta(X)$ by a coordinate
$j$ with $e(P_jT)\ge\delta/d$, since $e(T)=\sum_j e(P_jT)$.
Projection preserves strict extension on the set $\mathcal C_j$
of nodes of color $j$. Thus its $\gamma_j$th derivative is empty
for some $\gamma_j<\lambda$. Put
\[
 \rho_j(T)=\sup\{\mathrm{rank}_{\mathcal C_j}(U)+1:
                  T\preceq U,\ U\in\mathcal C_j\}\le\gamma_j .
\]
If $T\prec V$, each $\rho_j(V)\le\rho_j(T)$. For the color $j$
of $T$, every node of color $j$ above $V$, including $V$ itself
if applicable, strictly extends $T$. Hence
$\rho_j(V)\le\mathrm{rank}_{\mathcal C_j}(T)<\rho_j(T)$.
The natural sum $\#$, obtained by adding
coefficients at like powers of $\omega$ in Cantor normal form, gives
\[
 \mathop{\#}_{j=1}^d\rho_j(V)<\mathop{\#}_{j=1}^d\rho_j(T)
       \le\mathop{\#}_{j=1}^d\gamma_j<\lambda .
\]
Put $R(T)=\mathop{\#}_{j=1}^d\rho_j(T)$ and
$\Gamma=\mathop{\#}_{j=1}^d\gamma_j$. Since $R$ decreases
strictly along extensions, transfinite induction gives
\[
 T\in\mathcal S_\delta^\eta(X)\ \Longrightarrow\ \eta\le R(T).
\]
Indeed, at a successor step a witness $V\succ T$ satisfies
$R(T)\ge R(V)+1$, and at a limit we take the supremum.
Hence $\mathcal S_\delta^{\Gamma+1}(X)=\varnothing$.
As $\Gamma+1<\lambda$, this proves the assertion.

The finite sum argument controls the part of the tree supported
on finitely many vertices. We next estimate the rank needed to
pass from these finite parts to the entire space. The extra
factor in the estimate depends on the path space $K$.

\begin{proposition}\label{pay}
Let $1<p<2$, $\lambda=\omega^\xi$ with $\xi>0$, and let $X$
be the tree space of Section~\ref{paths} with path space $K$
and terminal spaces $X_v$. For $\Theta\in\{\omega\}\cup
\{\omega^{\omega^\tau}:\tau>0\}$ we have
\[
 \left.
 \begin{aligned}
 \mathrm{CB}(K)&<\Theta,\\
 X_v&\in(S_\lambda)\quad(v\text{ terminal})
 \end{aligned}
 \right\}
 \quad\Longrightarrow\quad X\in(S_{\lambda\Theta}).
\]
\end{proposition}
\begin{proof}
For each finite ancestor-closed $F$, separating the finitely many
ancestor atoms gives
\[
 P_F X\hookrightarrow\K^l\oplus_p
 \Big(\bigoplus_{v\in F\ \mathrm{terminal}}\ell_p^{n_v}(X_v)\Big)_p
       \quad(l,n_v<\infty),\qquad P_F X\in(S_\lambda).
\]
Indeed, the conditional expectation onto the internal digits
accounts for the finite-dimensional term. The other terms are
centered in a terminal variable and are recovered by conditioning
on that variable and its ancestors and subtracting the conditional
expectation on its ancestors alone. For finite sums each resulting
section belongs to $X_v$. Since each ancestor atom has positive
probability, convergence in $L_p$ implies convergence in $L_p$
on each of the finitely many sections of these conditional
expectations. Closedness of $X_v$ gives the same conclusion on
$P_F X$. These finitely many bounded maps have a bounded inverse
on their joint range by summation.
Only the internal digits will enter the atom estimates below.
Fix $0<\delta\le1$, an integer $b\ge1$ and
$0<\sqrt{C_p\eta}<\epsilon<\delta^{1/p}/8$, with $C_p$ as in
Lemma~\ref{capacity}.

First, we verify the move in Lemma~\ref{game} with
$d=\lambda\cdot2$ on $\mathcal S_\delta(X)$. Given $F^-$,
let $\kappa$ be the least positive atom probability for the internal
digits in $F^-$. Choose $H>0$ and then $M=2^k$ so that
\[
          \frac{b\,2^p}{\kappa H^p}\le\frac12,\qquad
          H^p M^{a-1}\le 2^{-p-1}\delta .
\]
From $S\in\mathcal S_\delta^{\beta+\lambda\cdot2}(X)$ take
$U\succ S$ of level at least $k$ in
$\mathcal S_\delta^{\beta+\lambda}(X)$. Indeed,
$\beta+\lambda+(k+1)\le\beta+\lambda\cdot2$, so we can take
$k+1$ successive strict extensions within $\mathcal S_\delta(X)$
and retain rank at least $\beta+\lambda$. This argument requires
no sign estimate for intermediate restrictions. We claim that
\[
 \exists\,T\succeq U\qquad
 T\in\mathcal S_\delta^\beta(X),\qquad e(P_{F^-}T)<\epsilon^p .
\]
Suppose that no such $T$ exists. We claim that for every
$\gamma\le\lambda$,
\[
 V\succeq U,\quad V\in\mathcal S_\delta^{\beta+\gamma}(X)
 \ \Longrightarrow\
 P_{F^-}V\in\mathcal S_{\epsilon^p}^{\gamma}(P_{F^-}X).
\]
For $\gamma=0$ this follows from our supposition. Assume that the
claim holds for $\gamma$ and let $V\succeq U$ have rank at least
$\beta+\gamma+1$. Take a strict extension $W$ of $V$ of rank
at least $\beta+\gamma$. The induction hypothesis applies to
both $V$ and $W$. Since their domains have different levels,
$P_{F^-}V\prec P_{F^-}W$. This proves the successor step.
The limit step follows by taking intersections. Applying the claim
with $V=U$ and $\gamma=\lambda$ contradicts $P_{F^-}X\in(S_\lambda)$.

For $T$ of level $m$ choose a finite ancestor-closed
$F^+\supseteq F^-$ with
$\|(I-P_{F^+})T\|<\epsilon$. Apply Lemma~\ref{capacity} to
$P_{F^+}Tr^{(m)}$, including the signs as extra parameters, to obtain
the measure $\nu$ of the move.

Next, by \eqref{sz} and compactness,
$\sigma=\mathrm{Sz}_{\eta/2}(C(K))<\Theta$.
The ordinals below $\Theta$ are closed under finite sums and
products. Hence the ranks in Lemma~\ref{game} satisfy
\[
 d_j=\lambda\theta_j,\qquad
 \theta_1=2,\qquad \theta_{j+1}=2+\theta_j\sigma<\Theta .
\]
Suppose $\mathcal S_\delta^{d_b}(X)\ne\varnothing$ and take
$b$ selected moves as in that lemma. Put $F_*=F_1^-=F_0^+$.
For $v\notin F_*$ let $w(v)$ be the first vertex of its path
outside $F_*$. Define the disjoint unions of subtrees
\[
 B_i=\{v\notin F_*: w(v)\in F_i^+\setminus F_{i-1}^+\},
 \qquad B_{<i}=\bigcup_{j<i}B_j .
\]
Write $r_i$ for an independent random sign function at the level
of $T_i$ and put $z_i=P_{F_i^+}T_ir_i$. With joint norms over
the signs and the tree variables, we have
\begin{align*}
 z_i&=P_{F_*}z_i+\Pi_{B_{<i}}z_i+\Pi_{B_i}z_i,\\
 \|P_{F_*}z_i\|_p&\le e(P_{F_i^-}T_i)^{1/p}<\epsilon,\\
 \|\Pi_{B_{<i}}z_i\|_p^2&\byeq{capineq}{\le}
 C_p\nu_i([F_{i-1}^+:F_*])\byeq{thin}{\le} C_p\eta .
\end{align*}
Here $P_v$ meets $F_{i-1}^+\setminus F_*$ exactly when its
first vertex outside $F_*$ lies in that set.
Since $P_{F_i^+}$ commutes with $\Pi_{B_i}$, we obtain
\begin{equation}\label{egood}
 \|\Pi_{B_i}T_i r_i\|_p
 \ge\|\Pi_{B_i}z_i\|_p
 \ge\delta^{1/p}-2\epsilon-\sqrt{C_p\eta}\ge\delta^{1/p}/2 .
\end{equation}

Finally, take $M,H,\kappa$ from the first selected move and
$\mathcal P=\D_{\log_2 M}$. For $I\in\mathcal P$ put
\[
 y_{iI}=M^{1/p}\Pi_{B_i}T_i(r_i\one_I),\qquad
 \|y_{iI}\|_p\le2\quad\text{for each realization of }r_i .
\]
Multiplying $r_i$ by independent signs on $\mathcal P$ preserves
its law. The second moment estimate and $a<1$ give
\begin{align*}
 2^{-p}\delta
 &\le M^{-1}\E_{r_i}\int\Big(\sum_I |y_{iI}|^2\Big)^a\\
 &\le H^pM^{a-1}
       +M^{-1}\sum_I\E_{r_i}\int_{\{|y_{iI}|>H\}}|y_{iI}|^p .
\end{align*}
Indeed, since $0<a=p/2<1$,
\[
 \Big(\sum_I|y_{iI}|^2\Big)^a
 \le (MH^2)^a+\sum_{I:\,|y_{iI}|>H}|y_{iI}|^p .
\]
As $H^pM^{a-1}\le2^{-p-1}\delta$, it follows that
\[
 M^{-1}\sum_I\E_{r_i}\int_{\{|y_{iI}|>H\}}|y_{iI}|^p
 \ge 2^{-p-1}\delta .
\]
Fix $I$ and a realization of each sign function $r_i$. Let $\mathcal G$ be the
$\sigma$-field generated by the internal digits of $F_*$.
Conditionally on $\mathcal G$, the variables $(y_{iI})_{i=1}^b$
are independent, since the $B_i$ are disjoint and no terminal
vertex in $F_*$ is an ancestor of another vertex. Put
$A_i=\{|y_{iI}|>H\}$ and $A'_i=A_i\setminus\bigcup_{j\ne i}A_j$.
Each atom of $\mathcal G$ has probability at least $\kappa$.
Hence Markov's inequality gives
\[
 \pr(A_i\mid\mathcal G)\le\frac{2^p}{\kappa H^p}\le\frac1{2b}.
\]
By conditional independence,
\[
 \begin{aligned}
 \E\big(|y_{iI}|^p\one_{A'_i}\mid\mathcal G\big)
 &=\E\big(|y_{iI}|^p\one_{A_i}\mid\mathcal G\big)
   \prod_{j\ne i}\big(1-\pr(A_j\mid\mathcal G)\big)\\
 &\ge\tfrac12\E\big(|y_{iI}|^p\one_{A_i}\mid\mathcal G\big),
 \end{aligned}
\]
since the product is at least $1-(b-1)/(2b)$. Taking expectations
gives $\int_{A'_i}|y_{iI}|^p\ge\tfrac12\int_{A_i}|y_{iI}|^p$.
On $A'_i$, we first average over all signs other than
$\varepsilon_i$. Jensen's inequality gives
$\E_\varepsilon|\sum_j\varepsilon_j y_{jI}|^p\ge|y_{iI}|^p$.
By disjointness of the $A'_i$, \eqref{diagbound} and
$T_b|_{\mathrm{dom}(T_i)}=T_i$, we obtain
\begin{align*}
 2^{-p-2}\delta b
 &\le M^{-1}\sum_I\E_{r,\varepsilon}
             \Big\|\sum_i\varepsilon_i y_{iI}\Big\|_p^p\\
 &\overset{\eqref{diagbound}}{\le} C_p\sum_I\E_{r,\varepsilon}
        \Big\|T_b\Big(\sum_i\varepsilon_i r_i\one_I\Big)\Big\|_p^p
 \le C_p b^a .
\end{align*}
Here the last inequality follows from $\|T_b\|\le1$ and
$\E_\varepsilon|\sum_i\varepsilon_i r_i|^p\le b^{p/2}$ pointwise.
Since $a=p/2<1$, we can choose $b$ so that
$b^{1-a}>2^{p+2}C_p/\delta$, a contradiction. For this $b$,
$\mathcal S_\delta^{d_b}(X)=\varnothing$ and $d_b<\lambda\Theta$,
as desired.
\end{proof}

For the lower estimate we need a comparison for independent sums.
Let $(u_i)$ be independent input blocks and $(v_i)$ an independent
copy. Write $u_{<i}=(u_1,\ldots,u_{i-1})$. For martingale
differences $d_i=d_i(u_{<i},u_i)$ and $1<p<\infty$,
\begin{equation}\label{decoup}
 \Big\|\sum_i d_i(u_{<i},v_i)\Big\|_p
          \asymp_p\Big\|\sum_i d_i(u_{<i},u_i)\Big\|_p .
\end{equation}
To see this, reveal at step $i$ first the unordered pair
$\{u_i,v_i\}$ and then its order. Consider the two successive
increments
\[
 d_i^\pm=\tfrac12\big(d_i(u_{<i},u_i)\pm d_i(u_{<i},v_i)\big).
\]
The first, $d_i^+$, is measurable once the unordered pair is
known and has conditional mean zero given the past by centering.
The second, $d_i^-$, has conditional mean zero given the past
and the unordered pair by exchangeability. Thus these increments
form a martingale difference sequence. Changing the sign of
each $d_i^-$ takes $\sum_i d_i(u_{<i},u_i)$ to
$\sum_i d_i(u_{<i},v_i)$. The martingale transform inequality
\cite{Bur} gives \eqref{decoup} in both directions.
Concatenating finitely many independent sequences preserves
the martingale difference property and gives the same bound.

To iterate a lower estimate, we need more than norm bounds for
each individual map. At the next limit ordinal, the images of
different maps occur in an independent sum. The following lemma
preserves the comparison of such sums while multiplying the
root rank by a prescribed ordinal.

\begin{lemma}\label{decouplift}
Let $1<p<\infty$, let $\lambda$ be a nonzero countable limit ordinal,
and let $\mathcal U$ be a tree of linear maps ordered by
extension and rooted at $\Id_{D_0}$. Assume that
\[
 \mathrm{rank}_{\mathcal U}(\Id_{D_0})\ge\rho,\qquad
 \mathcal U\subseteq\bigcup_{m\ge0}\B(D_m,R_p^\lambda),
\]
and that $U\one=\one$ and $\E Uf=\E f$ for every $U\in\mathcal U$
and $f\in\operatorname{dom}U$. Suppose there is a constant
$C\ge1$ such that for every $n\in\N$ and every choice of
\[
 U_i\in\mathcal U,\qquad f_i\in\operatorname{dom}U_i,\qquad
 \E f_i=0\quad(1\le i\le n),
\]
we have the following estimate. The maps may be repeated, and
the summands in each sum are evaluated on independent coordinates.
\begin{equation}\label{uniformind}
 C^{-1}\Big\|\sum_i f_i\Big\|_p\le
 \Big\|\sum_i U_i f_i\Big\|_p\le C\Big\|\sum_i f_i\Big\|_p .
\end{equation}
Then there is a constant $C'=C'(p,C)$ such that for each
$0<\tau<\omega_1$ there is a tree $\mathcal V$ of mean-preserving
linear maps fixing constants, ordered by extension, with
\[
 \mathcal V\subseteq\bigcup_{m\ge0}\B(D_m,R_p^{\lambda+\omega\tau}),
 \qquad \mathrm{rank}_{\mathcal V}(\Id_{D_0})\ge\rho\tau .
\]
The nodes of $\mathcal V$ satisfy \eqref{uniformind} with $C'$
in place of $C$.
\end{lemma}
\begin{proof}
First, group the input digits into successive blocks $u_i$ of
lengths $b_i=m_i-m_{i-1}$, where $0=m_0<\cdots<m_n$.
The lengths may be chosen as the maps are extended. Choose
$U_i:D_{b_i}\to R_p^\lambda$ in $\mathcal U$. For $f\in D_{m_n}$ put
\[
 d_i=(E_{m_i}-E_{m_{i-1}})f,\qquad
 \E_{u_i}d_i(u_{<i},u_i)=0 .
\]
On independent coordinates $y_i$, independent also of the simulated
input blocks $u_i$, define
\begin{equation}\label{groupmap}
 Sf=E_0 f+\sum_{i=1}^n [U_i(d_i(u_{<i},\cdot))](y_i).
\end{equation}
Then $S1=1$ and $\E Sf=\E f$. Extending $U_n$ preserves all old
values, and starting a new group adds zero on $D_{m_n}$.

In $R_p^{\lambda+\omega\tau}$ use the component $R_p^\lambda$
for the first group. If the group ends at $m_1>0$, we may stop or
choose any $0<\tau'<\tau$. The recursion \eqref{brsdef} gives
\[
 \lambda<\lambda+\omega\tau'+m_1<\lambda+\omega\tau,\qquad
 R_p^{\lambda+\omega\tau'+m_1}
      =L_p(\D_{m_1};R_p^{\lambda+\omega\tau'}).
\]
In this independent component the first $m_1$ digits supply $u_1$,
and the remaining space supports the construction with parameter
$\tau'$. The parameters decrease strictly, leaving completed groups
unchanged. More explicitly, all continuations of a fixed first
group of length $m_1$ with chosen parameter $\tau'$ use the same
component. Let $A$ denote the tail map with parameter $\tau'$.
We use the same $A$ on every atom $a$ of the simulated first
block. The function
\[
 a\longmapsto A\big(f(a,\cdot)-(E_{m_1}f)(a)\one\big)
\]
belongs to the displayed vector-valued space and vanishes for
$f\in D_{m_1}$. Iterating this construction yields \eqref{groupmap}.
The digits used to simulate the histories remain independent
of all the $y_i$ under every subsequent extension. When computing
norms, we may adjoin the unused last input block on an auxiliary
probability space.

We next verify \eqref{uniformind} for the new family. Let $S_j$
be maps of the form \eqref{groupmap} on independent coordinates
and let $f_j$ be centered. Denote the corresponding differences
by $d_{ji}$ and the corresponding block maps by $U_{ji}$.
For a fixed history $u$, put
$g_{ji}^u=d_{ji}(u_{j,<i},\cdot)$. Since $\E g_{ji}^u=0$ and the
output coordinates remain independent given $u$, we have
\[
 \E_y\Big|\sum_{j,i}(U_{ji}g_{ji}^u)(y_{ji})\Big|^p
 \byeq{uniformind}{\asymp}_{p,C}
 \E_v\Big|\sum_{j,i}g_{ji}^u(v_{ji})\Big|^p .
\]
The same $C$ works for every $u$. We integrate in $u$, take
$p$th roots and apply \eqref{decoup} to the concatenation of
the independent sequences. Thus
\begin{align*}
 \Big\|\sum_j S_j f_j\Big\|_p
 &\byeq{uniformind}{\asymp}_C\Big\|\sum_{j,i} d_{ji}(u_{j,<i},v_{ji})\Big\|_p\\
 &\byeq{decoup}{\asymp}_p\Big\|\sum_{j,i} d_{ji}(u_{j,<i},u_{ji})\Big\|_p
 =\Big\|\sum_j f_j\Big\|_p ,
\end{align*}
where the $v_{ji}$ are independent copies of the input blocks,
independent also of all the $u_{ji}$.
The constants are independent of all block lengths and ordinal
parameters. Restrictions preserve these estimates.

For each $\tau>0$, let $\mathcal V_\tau$ consist of the identity
on constants, all maps given by the preceding construction with
initial parameter $\tau$, and all their restrictions to dyadic
levels. We prove by induction on $\tau$ that the root of this
particular tree has rank at least $\rho\tau$. We may suppose
$\rho>0$. Fix $\tau'<\tau$ and a first group
$U:D_m\to R_p^\lambda$ in $\mathcal U$, $m\ge1$.
Let $I$ place $R_p^\lambda$ in its designated component and
put $S_U=IU$. We claim that
\[
             \mathrm{rank}_{\mathcal V_\tau}(S_U)\ge\rho\tau'.
\]
For $\tau'=0$ this is immediate. For $\tau'>0$, let $J$ be the
inclusion of the component
$L_p(\D_m;R_p^{\lambda+\omega\tau'})$ of index
$\lambda+\omega\tau'+m$. For $A:D_l\to R_p^{\lambda+\omega\tau'}$
in $\mathcal V_{\tau'}$ and $f\in D_{m+l}$ define
\[
 \begin{aligned}
 G_U(A)f&=IU(E_m f)+Jg_f,\\
 g_f(a,\cdot)&=A\big(f(a,\cdot)-(E_m f)(a)\one\big)
                                  \qquad(a\in\D_m).
 \end{aligned}
\]
Here $a$ specifies the first $m$ digits. The same $A$ acts on
every section. For a map constructed by \eqref{groupmap}, the
input to $A$ on each section is centered, and its successive
differences are precisely the remaining differences of $f$ on
that section. Thus $G_U(A)$ is the construction with first group
$U$ followed by the groups of $A$. Moreover, for $0\le t\le l$,
\[
                G_U(A)|_{D_{m+t}}=G_U(A|_{D_t}).
\]
Indeed, if $f\in D_{m+t}$, each centered section of $f$ lies
in $D_t$. The identity proves membership in $\mathcal V_\tau$
also when $A$ is a restriction. In particular,
\[
 G_U(\Id_{D_0})=S_U,\qquad
 \operatorname{lev}(G_U(A))=m+\operatorname{lev}(A),\qquad
 A\prec A'\ \Longrightarrow\ G_U(A)\prec G_U(A').
\]
By the derivative comparison following Lemma~\ref{ranktransfer}
and the induction hypothesis,
\[
 \mathrm{rank}_{\mathcal V_\tau}(S_U)
 \ge\mathrm{rank}_{\mathcal V_{\tau'}}(\Id_{D_0})
 \ge\rho\tau',
\]
as claimed.

For the first group the assignment $U\mapsto S_U$ preserves
strict extensions. For every $\gamma<\rho$ the root of
$\mathcal U$ has a strict extension of rank at least $\gamma$,
and this rank is unchanged on deleting the root. Applying
Lemma~\ref{ranktransfer} with $\kappa=\rho\tau'$ at the same
identity on constants for all $\tau'<\tau$, we get
\[
 \mathrm{rank}_{\mathcal V_\tau}(\Id_{D_0})
 \byres{Lemma}{ranktransfer}{\ge}\sup_{\tau'<\tau}(\rho\tau'+\rho)
 \byeq{rankproduct}{=}\rho\tau .\qedhere
\]
\end{proof}

\begin{proof}[Proof of \eqref{ans2}]
We first prove the upper estimate. With the notation introduced
before Theorem~\ref{t5}, put
\[
 A_0=0,\quad \Delta_0=\omega,\qquad
 A_{j+1}=A_j+\theta_{j+1},\quad \Delta_{j+1}=\Delta_j d(\theta_{j+1})
                  \quad(j<l).
\]
We show by induction that $R_p^\gamma\in(S_{\Delta_j})$ for all
$\gamma<A_j$. The assertion is vacuous at $j=0$, and the finite
terminal spaces satisfy $(S_\omega)$. Given the assertion at $j$,
ordinals $\gamma<A_j$ retain the property at the larger bound
$\Delta_{j+1}$. For $A_j\le\gamma<A_{j+1}$ write
$\gamma=A_j+\nu$ with $\nu<\theta_{j+1}$. In the grouped
model cut at $A_j$, the path estimate of Section~\ref{paths} gives
\[
 \mathrm{CB}(K)<d(\theta_{j+1})=
 \begin{cases}
 \omega,&\theta_{j+1}=\omega^2,\\
 \theta_{j+1},&\theta_{j+1}\in\mathfrak P .
 \end{cases}
\]
Indeed, the quotient of $\nu$ by $\omega$ on the left is finite
when $\theta_{j+1}=\omega^2$ and is at most $\nu$ otherwise.
The extra finite terms in the path bound preserve the strict
inequality. The only terminal spaces are finite-dimensional
or are copies of $R_p^\xi$ for $\xi<A_j$.
Proposition~\ref{pay} therefore gives
\[
 R_p^\gamma\in(S_{\Delta_{j+1}}),\qquad
 \Delta_{j+1}=\Delta_j d(\theta_{j+1}).
\]
Applying it again at $A=A_l$ with $D=\Delta_l$ gives
\[
 R_p^\alpha\in(S_{D\Theta}),\qquad
 h_p(R_p^\alpha)\le D\Theta,\qquad
 \Theta=
 \begin{cases}
 \omega,&\beta<\omega^2,\\
 \theta^+,&\theta\omega\le\beta<\theta^+ .
 \end{cases}
\]

We now prove the reverse inequality. For each $m\ge1$, embed
$D_m$ into the component $R_p^m$ of $R_p^\omega$ by the
distribution-preserving inclusion. Take the union of the chains
of restrictions of these embeddings. They have the same root,
which has rank at least $\omega$ since the chains have
arbitrarily large finite lengths. The nodes satisfy
\eqref{uniformind} with $C=1$, since each input is evaluated
on a separate independent coordinate.
Denote this tree by $\mathcal U_0$ and apply
Lemma~\ref{decouplift} successively with parameters
$d(\theta_1),\ldots,d(\theta_l)$. Write $\lambda_j$ for the
ambient ordinal and $\mathcal U_j$ for the tree at step $j$.
Since $\omega d(\theta_j)=\theta_j$, we obtain
\[
 \begin{aligned}
 \lambda_0&=\omega,\qquad
 \lambda_j=\lambda_{j-1}+\omega d(\theta_j)=\omega+A_j,\\
 \mathcal U_j&\subseteq\bigcup_{m\ge0}\B(D_m,R_p^{\lambda_j}),
 \qquad \mathrm{rank}_{\mathcal U_j}(\Id_{D_0})
       \ge\Delta_{j-1}d(\theta_j)=\Delta_j\quad(1\le j\le l).
 \end{aligned}
\]
For $j\ge1$, $\omega+A_j=A_j$ because $\theta_1\ge\omega^2$.
At every fixed step, including $j=0$, \eqref{uniformind} holds
with a single constant $C\ge1$.
Applying \eqref{uniformind} to $f-\E f$ and using
$U\one=\one$ and $\E Uf=\E f$, we have
\[
 \begin{aligned}
 \|Uf\|_p&\le |\E f|+C\|f-\E f\|_p\le(1+2C)\|f\|_p,\\
 \|f\|_p&\le |\E Uf|+C\|Uf-\E Uf\|_p\le(1+2C)\|Uf\|_p .
 \end{aligned}
\]

Hence the maps $U/(1+2C)$ are nodes with the same lower
constant $(1+2C)^{-2}$.

Suppose first that $\theta\omega\le\beta<\theta^+$. For each
$n\in\N$, apply Lemma~\ref{decouplift} another $n$ times with
parameter $d(\theta)$. The constant is fixed for each $n$.
By monotonicity of $h_p$,
\[
 \omega+A+\theta n=A+\theta n\le\alpha,\qquad
 h_p(R_p^\alpha)\ge\sup_{n\ge1}D\,d(\theta)^n
                  =D\,d(\theta)^\omega=D\theta^+ .
\]

Finally, suppose $\beta<\omega^2$. Use the tree of root rank at least
$D$ in $R_p^\lambda$, where $\lambda=\omega+A\le\alpha$.
For $b\ge1$, enumerate the pairs $(j,\xi)$ and choose an injection
\[
 \varphi:\{1,\ldots,b\}\times\lambda\longrightarrow\lambda,
 \qquad \xi\le\varphi(j,\xi)<\lambda .
\]
This is possible since each $[\xi,\lambda)$ is infinite. By
\eqref{brsdef}, the assigned components give $b$ independent
distribution-preserving copies of $R_p^\lambda$.

Denote these embeddings by $I_i$ for $1\le i\le b$.
Close the original tree under restrictions, which preserves
\eqref{uniformind} and can only increase ranks. At a completed
level $m$ take as inner nodes the maps $U$ of this tree of level
greater than $m$. Every strict extension of such a map remains
in the inner order. For $\xi<D$, we have $\xi+m+1<D$ since $D$
is a limit ordinal. Taking $m+1$ successive extensions from the
root gives a map of level greater than $m$ and rank at least $\xi$.
For a prefix of $l\le b$ groups ending at levels $m_i$, choose
such maps $U_i$ with domain $D_{m_i}$ and put
\[
 Sf=E_0f+\sum_{i=1}^l I_iU_i(E_{m_i}-E_{m_{i-1}})f,\qquad m_0=0 .
\]
For the $\sigma$-field $\mathcal F_i$ of the $i$th copy, $i\le l$,
\[
 \E(Sf\mid\mathcal F_i)-\E Sf=I_iU_i(E_{m_i}-E_{m_{i-1}})f .
\]
The centered comparison \eqref{uniformind} for a single input
and the displayed projection identity give, for every partial
choice of at most $b$ groups,
\[
 (1+2bC)^{-1}\|f\|_p\le\|Sf\|_p\le(1+2bC)\|f\|_p .
\]
Indeed, each output difference has norm at most $2\|Sf\|_p$,
and each input difference has norm at most $2\|f\|_p$.
Use the common scaling $(1+2bC)^{-1}$. In a group starting at
$m$, the new term is $I_{l+1}U(f-E_mf)$ on the full current
domain of $U$. It vanishes on $D_m$ and extends compatibly as
$U$ extends. Induct on the number $j=b-l$ of remaining groups,
keeping all earlier choices fixed. At $j=0$ the bound is zero.
For $j>0$, each inner node may end the current group. By
induction the remaining $j-1$ groups give rank at least $D(j-1)$
at its image. With the cofinal inner ranks just established,
the scaled entry node $S_*$ satisfies
\[
 r(S_*)\byres{Lemma}{ranktransfer}{\ge}D(j-1)+D=Dj.
\]
Taking the empty prefix gives rank at least $Db$ at the scaled root.
Since the lower constant $(1+2bC)^{-2}$ is independent of the
chosen levels, we conclude that
\[
 h_p(R_p^\alpha)\ge\sup_{b\in\N}Db=D\omega .\qedhere
\]
\end{proof}

\section{The computation of \texorpdfstring{$h_p(R_p^\alpha)$}{hp(Rp alpha)} for \texorpdfstring{$2<p<\infty$}{2 < p < infinity}}\label{bigindex}

We now prove \eqref{ans3}. For $p>2$, the square function $S$
of an $L_p$-bounded martingale satisfies $S^2\in L_{p/2}$ with
$p/2>1$. Using the selection argument of Section~\ref{paths},
we decompose the sums of squares associated with successive
nodes into conditionally independent terms and an error
of small $L_{p/2}$ norm. This gives the upper bound in
Proposition~\ref{upperall}. For the lower bound we shall use
conditional second moments to control the norm of an extension.

We record the moment estimate needed here and in
Section~\ref{s6}. Let $s>1$ and let $Z_1,\ldots,Z_n$ be
independent nonnegative random variables in $L_s$. Put
$S=\sum_{i=1}^n Z_i$. Then
\begin{equation}\label{positive}
 \E S^s\lesssim_s\sum_{i=1}^n\E Z_i^s+(\E S)^s .
\end{equation}
Indeed, $Z_i$ and $S-Z_i$ are independent. Applying
$(u+v)^{s-1}\lesssim_s u^{s-1}+v^{s-1}$ for $u,v\ge0$ and
then H\"older's inequality, we obtain
\[
 \begin{aligned}
 \E S^s
 &=\sum_{i=1}^n\E(Z_i S^{s-1})\\
 &\lesssim_s\sum_{i=1}^n\E Z_i^s
       +\sum_{i=1}^n(\E Z_i)\E\big[(S-Z_i)^{s-1}\big]\\
 &\le\sum_{i=1}^n\E Z_i^s+(\E S)(\E S^s)^{1-1/s}.
 \end{aligned}
\]
By Young's inequality, the last product, including its implicit
constant, is at most $\tfrac12\E S^s+C_s(\E S)^s$.
Absorbing the first term proves \eqref{positive}.

We apply \eqref{positive} on the atoms of a finite
$\sigma$-field to estimate the contributions of disjoint
subtrees. The constant in the estimate is independent of
the number of subtrees and the probabilities of the atoms.

\begin{proposition}\label{upperall}
Let $2<p<\infty$ and $\Lambda\in\mathfrak P$. Then
\[
                \sup_{\alpha<\Lambda}h_p(R_p^\alpha)\le\Lambda .
\]
\end{proposition}
\begin{proof}
Fix $\alpha<\Lambda$, $0<\delta\le1$ and $q=p/2$. In the model of
Section~\ref{paths} with $A=0$, all vertex variables have finite
range and $\mathrm{CB}(K)<\Lambda$. Enumerate the vertices with
ancestors first. By independence the martingale differences
$\Delta_v$ are the vertex terms, with expectation at the root.

First, let $T:D_m\to R_p^\alpha$ be a $\delta$-node and let $D$ be
a union of atoms of $\D_m$. Write $\Omega=[0,1)$ and
\[
 G_v(D)=\sum_{\substack{I\in\D_m\\ I\subseteq D}}
        |\Delta_v T\one_I|^2,\qquad
 G(D)=\sum_v G_v(D),\qquad G=G(\Omega).
\]
The square function inequality and Hilbert-valued Khintchine
inequality give
\begin{equation}\label{gupper}
 \int G(D)^q\asymp_p
 \E_\varepsilon\Big\|T\sum_{\substack{I\in\D_m\\ I\subseteq D}}
              \varepsilon_I\one_I\Big\|_p^p\le |D|.
\end{equation}
Take $C_p$ such that $\int G(D)^q\le C_p|D|$.

Next, fix $\eta>0$ and $b\in\N$. Apply Lemma~\ref{game} with
$d=\omega$. For each prescribed enlargement $F^-$ let $\kappa$ be
the least positive atom probability of its variables. Choose a
dyadic integer $M$ with $\kappa^{-1}M^{1/q-1}\le\eta$. From rank
at least $\beta+\omega$ take a strict extension $T$ of level
$m\ge\log_2 M$ and rank at least $\beta$. Choose a finite
ancestor-closed $F^+\supseteq F^-$ and define $\nu$ by
\[
 \int\Big(\sum_{v\notin F^+}G_v(\Omega)\Big)^q<\eta,\qquad
 \nu(\{P_v\})=C_p^{-1}\int G^{q-1}G_v(\Omega).
\]
Such $F^+$ exists by dominated convergence, and
$\nu(K)=C_p^{-1}\int G^q\le1$. By \eqref{sz},
\[
 \sigma=\mathrm{Sz}_{\eta/2}(C(K))<\Lambda,\qquad
 d_1=\omega,\quad d_{j+1}=\omega+d_j\sigma<\Lambda ,
\]
since ordinals below $\Lambda$ are closed under sums and products.

Suppose $H_{d_b}^\delta(R_p^\alpha)\ne\varnothing$. For the $b$
moves selected by Lemma~\ref{game}, denote the maps by $T_i$, their
levels by $m_i$, and their square sums by $G_{i,v}(D)$ and $G_i(D)$.
Use $\kappa,M$ from the first selected move. Set
\[
 \mathcal P=\D_{\log_2 M},\qquad F_0^+=F_*=F_1^-,\qquad
 U_i=[F_{i-1}^+:F_*].
\]
By \eqref{thin} and $U_1=\varnothing$, $\nu_i(U_i)<\eta$ for all $i$.
For $D\in\mathcal P\cup\{\Omega\}$ put
\[
 V_i(D)=\sum_{\substack{v\in F_i^+\\P_v\notin U_i}}G_{i,v}(D),
 \qquad W_i(D)=G_i(D)-V_i(D).
\]
Since $0\le\sum_{P_v\in U_i}G_{i,v}(\Omega)\le G_i(\Omega)$,
\[
 \begin{aligned}
 \sum_{D\in\mathcal P}\int W_i(D)^q
 &\le\int W_i(\Omega)^q\\
 &\le 2^{q-1}\Big(\eta+
      \int G_i(\Omega)^{q-1}\sum_{P_v\in U_i}G_{i,v}(\Omega)\Big)\\
 &=2^{q-1}\big(\eta+C_p\nu_i(U_i)\big)\lesssim_p\eta .
 \end{aligned}
\]

Consider a retained path $P_v$ for $i$ with $v\notin F_*$.
Its first vertex outside $F_*$ belongs to $F_i^+$ and, if $i>1$,
does not belong to $F_{i-1}^+$, since $P_v\notin U_i$.
The first such vertices for different $i$ are therefore distinct.
They are incomparable, since all their proper ancestors belong
to $F_*$. Consequently the variables used outside $F_*$ lie in
disjoint subtrees for different $i$. This proves that the
$V_i(D)$ are conditionally independent given the variables in $F_*$.

For $D\in\mathcal P\cup\{\Omega\}$ put $a_D=\sum_{i=1}^b\E_{F_*}V_i(D)$.
Each atom of the $\sigma$-field generated by $F_*$ has probability
at least $\kappa$. Hence, for $g\ge0$, H\"older's inequality gives
$\E_{F_*}g\le\kappa^{-1/q}\|g\|_q$. Since $0\le V_i(D)\le G_i(D)$
and $|D|=1/M$ for $D\in\mathcal P$, we obtain
\[
 \begin{aligned}
 \max_{D\in\mathcal P}a_D
 &\le\kappa^{-1/q}\sum_{i=1}^b\max_{D\in\mathcal P}\|G_i(D)\|_q
 \byeq{gupper}{\le} b\Big(\frac{C_p}{\kappa M}\Big)^{1/q},\\
 \sum_{D\in\mathcal P}a_D
 &=a_\Omega\le\kappa^{-1/q}\sum_{i=1}^b\|G_i(\Omega)\|_q
 \byeq{gupper}{\le} b\Big(\frac{C_p}{\kappa}\Big)^{1/q}.
 \end{aligned}
\]
Here the equality follows from
$\sum_{D\in\mathcal P}V_i(D)=V_i(\Omega)$.
Consequently, almost everywhere,
\[
 \sum_{D\in\mathcal P}a_D^q
 \le\Big(\max_{D\in\mathcal P}a_D\Big)^{q-1}a_\Omega
 \le C_p b^q\kappa^{-1}M^{1/q-1}.
\]
For each $D\in\mathcal P$ apply \eqref{positive} with $s=q$
to the variables $V_i(D)$ on each atom of the conditioning
$\sigma$-field, using the normalized conditional probability.
Integrating and summing over the partition gives
\[
 \begin{aligned}
 \sum_{D\in\mathcal P}\int\Big(\sum_{i=1}^b V_i(D)\Big)^q
 &\byeq{positive}{\lesssim}_q
   \sum_{i=1}^b\sum_{D\in\mathcal P}\int V_i(D)^q
        +\int\sum_{D\in\mathcal P}a_D^q\\
 &\byeq{gupper}{\lesssim}_p b+b^q\kappa^{-1}M^{1/q-1}
 \le b+b^q\eta .
 \end{aligned}
\]
In the last line we used $\sum_{D\in\mathcal P}|D|=1$ and the
choice of $M$ at the first selected move.

Finally, for $D\in\mathcal P$ and independent signs set
\[
 f_D=\sum_{i=1}^b\sum_{\substack{I\in\D_{m_i}\\ I\subseteq D}}
          \varepsilon_{i,I}\one_I,\qquad
 \E_\varepsilon|f_D|^2=b\one_D .
\]
Since $T_b|_{D_{m_i}}=T_i$, Jensen's inequality and the
square function argument of \eqref{gupper} give
\[
 \delta^p b^q |D|\le \delta^p\E_\varepsilon\|f_D\|_p^p
 \le\E_\varepsilon\|T_b f_D\|_p^p
 \lesssim_p\int\Big(\sum_i G_i(D)\Big)^q .
\]
Summing over $D\in\mathcal P$ and using $G_i(D)=V_i(D)+W_i(D)$,
we obtain
\[
 \begin{aligned}
 \delta^p b^q
 &\lesssim_p\sum_{D\in\mathcal P}\int\Big(\sum_{i=1}^b V_i(D)\Big)^q
              + b^{q-1}\sum_{i=1}^b\sum_{D\in\mathcal P}\int W_i(D)^q\\
 &\lesssim_p b+b^q\eta .
 \end{aligned}
\]
Thus $\delta^p\le C'_p(b^{1-q}+\eta)$ with $C'_p$
independent of $b$ and $\eta$. Choose
\[
 0<\eta<\frac{\delta^p}{2C'_p},\qquad
 b>\Big(\frac{2C'_p}{\delta^p}\Big)^{1/(q-1)} .
\]
This is a contradiction. For each $\alpha<\Lambda$ we have proved
\[
 \forall\delta\in(0,1]\quad\exists\,d_b<\Lambda\qquad
 H_{d_b}^\delta(R_p^\alpha)=\varnothing .
\]
Taking the supremum first over $\delta$ and then over
$\alpha<\Lambda$ proves the assertion.
\end{proof}

For the converse estimate the independent sum of the images
controls $\sum_i\|d_i\|_p^p$. To recover the full martingale
norm we must also control the conditional second moments. We
use a separate copy of the space for this purpose and keep the
$L_2$ bound needed for the next iteration.

\begin{lemma}\label{amplarge}
Let $2<p<\infty$ and $\lambda\in\mathfrak B$. Then
\[
                 h_p(R_p^\lambda)\ge d(\lambda)^\omega=\lambda^+ .
\]
\end{lemma}
\begin{proof}
Put $R=R_p^\lambda$ and $\theta=d(\lambda)$, so that
$\omega\theta=\lambda$ and $\theta^\omega=\lambda^+$. For $C\ge1$
let $\mathcal U_C$ be the tree of all linear maps $T:D_m\to R$ satisfying,
for every $f\in D_m$,
\begin{equation}\label{strongbig}
 T1=1,\quad \E Tf=\E f,\quad
 C^{-1}\|f\|_p\le\|Tf\|_p\le C\|f\|_p,\quad
 \|Tf\|_2\le C\|f\|_2 .
\end{equation}
Write $r_C(T)$ for the rank under strict extension and $T_0$ for
the identity on constants. Restrictions preserve \eqref{strongbig}
and cannot decrease rank. Since $C^{-1}T$ is a $C^{-2}$-node and
$R$ contains every finite dyadic copy,
\[
 r_C(T_0)\le h_p(R),\qquad r_1(T_0)\ge\omega .
\]
We prove that for every nonzero countable limit ordinal $\rho$,
\[
 r_C(T_0)\ge\rho\quad\Longrightarrow\quad
 r_{C'}(T_0)\ge\rho\theta,\qquad C'=C'(p,C).
\]

First, for martingale differences $(d_i)_{i=1}^n$ at levels
$0=m_0<m_1<\cdots<m_n$ we use the conditional square function
estimate recalled in \cite[Theorem~2.3]{HOS}, in the form
\begin{equation}\label{predict}
 \Big\|\sum_{i=1}^n d_i\Big\|_p^p\asymp_p
 \sum_{i=1}^n\|d_i\|_p^p+
 \Big\|\sum_{i=1}^n E_{m_{i-1}}|d_i|^2\Big\|_{p/2}^{p/2}.
\end{equation}
Indeed, put $s=p/2$, $a_i=|d_i|^2$, $S_0=0$,
$S_j=\sum_{i=1}^j a_i$ for $1\le j\le n$ and
$V=\sum_{i=1}^n E_{m_{i-1}}a_i$. Since
$(x+y)^s-x^s\lesssim_s y^s+x^{s-1}y$ for $x,y\ge0$, summing
this inequality with $x=S_{i-1}$ and $y=a_i$ gives
\[
 \begin{aligned}
 \E S_n^s
 &\lesssim_s\sum_i\E a_i^s+
     \sum_i\E\big(S_{i-1}^{s-1}E_{m_{i-1}}a_i\big)\\
 &\le\sum_i\E a_i^s+\|S_n\|_s^{s-1}\|V\|_s .
 \end{aligned}
\]
Young's inequality allows us to absorb half of $\|S_n\|_s^s$
on the left. Conversely, $\sum_{i=1}^n a_i^s\le S_n^s$. To
estimate $V$, let $0\le g\in L_{s'}$, where $s'=s/(s-1)$, and put
\[
 g^*=\max_{0\le j<n} E_{m_j}g .
\]
In particular, $E_{m_{i-1}}g\le g^*$ for every $1\le i\le n$,
including $i=1$. By H\"older's inequality and Doob's maximal
inequality in $L_{s'}$,
\[
 \begin{aligned}
 \E(gV)&=\sum_{i=1}^n\E(a_i E_{m_{i-1}}g)
       \le\E(S_ng^*)\\
       &\le\|S_n\|_s\|g^*\|_{s'}
       \le s\|S_n\|_s\|g\|_{s'} .
 \end{aligned}
\]
Here $s'/(s'-1)=s$. Since $V\ge0$, duality gives
$\|V\|_s\le s\|S_n\|_s$. Combining the estimates, we obtain
\[
 \|S_n\|_s^s\asymp_s\sum_i\E a_i^s+\|V\|_s^s .
\]
The martingale square function inequality now gives \eqref{predict}.

Next, suppose $r_C(T_0)\ge\rho$. Reserve independent copies
$R^{(i)}$ of $R$ in $R$ for $i=0,1,\ldots$. Indeed, enumerating
the pairs $(i,\xi)$ gives an injection
\[
 \varphi:\{0,1,\ldots\}\times\lambda\longrightarrow\lambda,
 \qquad \xi\le\varphi(i,\xi)<\lambda ,
\]
since $[\xi,\lambda)$ is infinite for every $\xi<\lambda$. Use
the distribution-preserving embeddings of \eqref{brsdef} in these
distinct components. Denote the resulting maps by
$I_j:R\to R^{(j)}\subset R$. They preserve joint distributions
within a copy, and different copies use independent coordinates.

For successive levels $0=m_0<m_1<\cdots<m_i$ take arbitrary
$T_j:D_{m_j}\to R$ in the original tree $\mathcal U_C$,
$1\le j\le i$. For $f\in D_{m_i}$ put
$d_j=(E_{m_j}-E_{m_{j-1}})f$ for $1\le j\le i$ and define
\[
 Sf=E_0f+Y+Z,\qquad
 Y=\sum_{j=1}^i I_jT_jd_j,\qquad
 Z=I_0\Big(\sum_{j=1}^i G_j(d_j)\Big).
\]
To define the $G_j$ in $R$ before applying $I_0$, simulate the
completed input blocks by independent uniform strings
$U_j\in\{0,1\}^{b_j}$, where $b_j=m_j-m_{j-1}$. Enumerate the
nonconstant real Haar functions $(h_l)_{l\ge1}$ in order of
increasing dyadic level, with $\|h_l\|_2=1$ for the uniform
probability measure. The first $2^{b_j}-1$ form an orthonormal
basis of the mean-zero functions of the first $b_j$ digits.
For a fixed past $u$, the function $v\mapsto d_j(u,v)$ has
mean zero. Using the inner product linear in its first variable,
we put
\[
 \begin{aligned}
 c_{jl}(u)&=2^{-b_j}\sum_{v\in\{0,1\}^{b_j}}
                    d_j(u,v)\overline{h_l(v)},\\
 G_j(d_j)&=\sum_{l=1}^{2^{b_j}-1}c_{jl}(U_{<j})\varepsilon_{jl},
 \end{aligned}
\]
where the $\varepsilon_{jl}$ are independent symmetric signs,
independent also of the strings. Thus $G_j$ and $S$ are linear
over $\K$, including when $\K=\mathbb C$. We use the same signs
on all atoms of the past. Initially the
available space is $R_p^{\omega\tau}$ with $\tau=\theta$.
In group $i$ take the signs from components indexed by positive
finite ordinals. When the group ends, we may stop or choose any
$0<\tau'<\tau$. By \eqref{brsdef},
\[
 \omega\tau'+b_i<\omega\tau,\qquad
 R_p^{\omega\tau'+b_i}=L_p(\D_{b_i};R_p^{\omega\tau'}).
\]
This unused component supplies $U_i$ on its first $b_i$ digits
and $R_p^{\omega\tau'}$ for the next group conditional on the past.
For a fixed prefix, reserve one sign per Haar function in
distinct components of indices $1,2,\ldots$. Keep this assignment
throughout the group, even as its length increases. The component
indexed by $\omega\tau'+b_i$ has infinite index and is therefore
unused. We choose it only when the group closes. The coefficients
of every subsequent group are functions of the past strings.
Multiplication by these functions is allowed by the successive
$L_p(\D_{b_j};\,\cdot\,)$ representations. The same signs are used
on all atoms of these strings, independently of the strings.

If a group is extended from $b$ digits to $b'>b$ digits, an
old input is constant in the last $b'-b$ digits. In the formula
for each old coefficient, summing over these digits gives the
factor $2^{b'-b}$, which changes $2^{-b'}$ to $2^{-b}$. All
additional Haar functions have mean zero on each atom of the
first $b$ digits, so the new coefficients vanish on old inputs.
Likewise the $Y$ term extends because $T_i$ extends on its full
domain. At the start of
a new group its difference vanishes on $D_{m_{i-1}}$, so both new
terms vanish there, for every choice of the new parameter.

Put $V=\sum_{j=1}^i E_{m_{j-1}}|d_j|^2$. By Parseval's identity,
\[
 \sum_{l=1}^{2^{b_j}-1}|c_{jl}(U_{<j})|^2
   =2^{-b_j}\sum_{v\in\{0,1\}^{b_j}}|d_j(U_{<j},v)|^2
   =(E_{m_{j-1}}|d_j|^2)(U_{<j}).
\]
Summing in $j$ gives a random variable with the same law as $V$.
Conditionally on the strings, the coefficients are fixed and
the signs remain independent. Since $I_0$ preserves distributions,
Khintchine's inequality and orthogonality give
\[
 \begin{aligned}
 \|Z\|_p^p
 &\asymp_p \E\Big(\sum_{j,l}|c_{jl}(U_{<j})|^2\Big)^{p/2}
 =\E V^s=\|V\|_s^s,\\
 \|Z\|_2^2
 &=\E\sum_{j,l}|c_{jl}(U_{<j})|^2
 =\E V=\sum_{j=1}^i\|d_j\|_2^2 .
 \end{aligned}
\]
The variables $I_jT_jd_j$ are independent and centered. Rosenthal's
inequality and \eqref{strongbig} give
\[
 \sum_j\|d_j\|_p^p\lesssim_{p,C}\|Y\|_p^p
 \lesssim_{p,C}\sum_j\|d_j\|_p^p+
              \Big(\sum_j\|d_j\|_2^2\Big)^{p/2}.
\]
Independence and centering give, for $W\in\{Y,Z\}$,
\[
 W=\E(Sf\mid W)-\E(Sf),\qquad
 \|W\|_p\le\|\E(Sf\mid W)\|_p+|\E(Sf)|\le2\|Sf\|_p .
\]
Moreover, since $s=p/2>1$,
\[
 \Big(\sum_j\|d_j\|_2^2\Big)^{p/2}=(\E V)^s\le\|V\|_s^s .
\]
Combining \eqref{predict} with orthogonality yields
\[
 \begin{aligned}
 \|Sf\|_p^p
 &\asymp_p |\E f|^p+\|Y\|_p^p+\|Z\|_p^p
 \asymp_{p,C}|\E f|^p+\|f-E_0f\|_p^p\asymp_p\|f\|_p^p,\\
 \|Sf\|_2^2
 &\le |\E f|^2+(C^2+1)\sum_j\|d_j\|_2^2
 \le(C^2+1)\|f\|_2^2 .
 \end{aligned}
\]
Thus $S\in\mathcal U_{C'}$ with $C'$ independent of the number
and lengths of the groups.

It remains to verify the rank estimate. A completed prefix
specifies the maps and levels already chosen, the coordinates
assigned to the past strings and the Haar signs, and the component
reserved for the next group. Every extension preserves these
coordinate assignments. The strings and signs remain random
variables. We prove by induction on the remaining parameter
$\tau\le\theta$ that for every such prefix the corresponding map
$S_*$ satisfies
$r_{C'}(S_*)\ge\rho\tau$. At $\tau=0$ we simply stop, with no
component reserved, and the assertion follows from membership
in $\mathcal U_{C'}$. The preceding estimates apply to the whole
sum at every prefix with the same $C'$.

Suppose $\tau>0$ and fix the prefix ending at $m=m_{i-1}$.
Consider the inner order $\mathcal W_m=\{T\in\mathcal U_C:\operatorname{lev}(T)>m\}$.
It contains every strict extension of each of its nodes, so
$\mathrm{rank}_{\mathcal W_m}(T)=r_C(T)$ for $T\in\mathcal W_m$.
For any $\xi<\rho$, the limit property of $\rho$ gives
$\xi+(m+1)<\rho$. Taking $m+1$ successive witnesses yields
\[
 \begin{gathered}
 T_0\prec T_1'\prec\cdots\prec T_{m+1}',\qquad
 r_C(T_j')\ge\xi+(m+1-j)\quad(1\le j\le m+1),\\
 \operatorname{lev}(T_{m+1}')\ge m+1,\qquad
 \mathrm{rank}_{\mathcal W_m}(T_{m+1}')\ge\xi .
 \end{gathered}
\]

Associate to $T$ the map $S_T$ obtained by taking $T_i=T$ and
$m_i=\operatorname{lev}(T)$ in the current group. The placement $I_i$ is fixed.
In particular, the rank used in the inner order is that of $T$
before applying $I_i$. We need no equality between the ranks
of $T$ and $I_iT$ in $\mathcal U_C$. For $T\prec T'$ the same Haar signs are
used for the old coefficients, and the new coefficients vanish
on $D_{\operatorname{lev}(T)}$. Hence $S_*\prec S_T\prec S_{T'}$. For any
$\tau'<\tau$ we may close the group at $T$. If $\tau'>0$ the
unused component of index $\omega\tau'+(\operatorname{lev}(T)-m)$ in the current
copy of $R_p^{\omega\tau}$ supplies the next string and tail
space. This choice does not change $S_T$. The induction
hypothesis at the resulting prefix gives $r_{C'}(S_T)\ge\rho\tau'$,
also true for $\tau'=0$. We can therefore apply
Lemma~\ref{ranktransfer} at the fixed entry $S_*$ to obtain
\[
 r_{C'}(S_*)\byres{Lemma}{ranktransfer}{\ge}
 \sup_{\tau'<\tau}(\rho\tau'+\rho)
 \byeq{rankproduct}{=}\rho\tau .
\]

Taking $\tau=\theta$ proves the asserted implication. Starting
with $C_0=1$, choose $C_{n+1}=C'(p,C_n)$ at each step. Since
$\omega\theta^n$ is a nonzero countable limit ordinal, induction
gives $r_{C_n}(T_0)\ge\omega\theta^n$ for all $n<\omega$.
For each fixed $n$, scaling the entire tree by $C_n^{-1}$
preserves strict extensions. Hence
\[
 r_{C_n}(T_0)\ge\omega\theta^n
 \ \Longrightarrow\
 C_n^{-1}T_0\in H^{C_n^{-2}}_{\omega\theta^n}(R)
 \ \Longrightarrow\ h_p(R)\ge\omega\theta^n+1 .
\]
No bound on $\sup_n C_n$ is needed. Since
$\theta^n\le\omega\theta^n\le\theta^{n+1}$, we conclude that
\[
 h_p(R)\ge\sup_{n<\omega}\omega\theta^n
               =\theta^\omega=\lambda^+ .\qedhere
\]
\end{proof}

We now combine the index estimates. For $p>2$ and
$\lambda\in\mathfrak B$, Proposition~\ref{upperall} with
$\Lambda=\lambda^+$ gives $h_p(R_p^\alpha)\le\lambda^+$ for every
$\alpha<\lambda^+$. Lemma~\ref{amplarge} and monotonicity give the
reverse inequality for $\lambda\le\alpha<\lambda^+$.

\begin{proof}[Proof of Theorem~\ref{t5}]
Section~\ref{sec:sequence} gives the asserted values for $\ell_p$
and $\ell_p(\ell_2)$. For $m<\omega$, identify $R_p^m$
isometrically with $D_m$. Then
\[
 \begin{aligned}
 D_0\subset\cdots\subset D_m
 &\ \Longrightarrow\ H_m^1(R_p^m)\ne\varnothing,\\
 T\in\mathcal H_k^\delta(R_p^m)
 &\ \Longrightarrow\ 2^k\le 2^m
 \ \Longrightarrow\ k\le m .
 \end{aligned}
\]
Thus $H_{m+1}^\delta(R_p^m)=\varnothing$ for all $0<\delta\le1$,
and $h_p(R_p^m)=m+1$.

For $\alpha\ge\omega$, Proposition~\ref{oneexact} settles the
case $p=1$, and we proved \eqref{ans2} in the preceding section.
It remains to consider $2<p<\infty$.
Proposition~\ref{firstbig} gives \eqref{ans3} for
$\omega\le\alpha<\omega^2$. If $\alpha\ge\omega^2$, take
$\lambda=\max(\mathfrak B\cap[0,\alpha])$. This maximum exists
because the set is nonempty and $\tau\mapsto\omega^{\omega^\tau}$
is continuous at nonzero limits. By the definition of $\lambda^+$,
it is the least member of $\mathfrak P$ strictly larger than
$\alpha$. Since
$\lambda\le\alpha<\lambda^+$ and $\lambda^+\in\mathfrak P$, we obtain
\[
 \lambda^+\overset{\text{Lemma~\ref{amplarge}}}{\le} h_p(R_p^\lambda)
 \le h_p(R_p^\alpha)
 \overset{\text{Proposition~\ref{upperall}}}{\le}\lambda^+ .
\]
This proves \eqref{ans3}.
\end{proof}

\section{Complemented embeddings among subspaces of \texorpdfstring{$R_p^{\omega^2}$}{Rp at omega squared}}\label{s6}

As observed in the introduction, the family in Theorem~\ref{t6}
can be chosen so that all its members have the same index.
To distinguish them we use the factorization of identity
operators through coordinate subspaces of a matrix space.

We associate a matrix space with a sequence of bipartite graphs.
For the graphs in Theorem~\ref{t6}, the rows incident to a column
are overlapping windows in a finite tuple. Their common
coordinates allow us to represent each edge by a function on a
single branch of the tree for $R_p^{\omega^2}$. The same overlap
enters the lower bound for the factorization constants in
Appendix~\ref{sec:model}.

Fix $2<q<\infty$, $p=q/(q-1)$ and $1/r=1/2-1/q=1/p-1/2$.
For each $n\in\N$ take a countable bipartite graph
$G_n\subseteq I_n\times J_n$ and set
\[
 \mathcal E_n=\{(n,u,v):(u,v)\in G_n\},\qquad
 \mathcal E=\bigcup_n\mathcal E_n,\qquad
 N_n\in\{2^j:j\ge0\},\quad \delta_n=N_n^{-1/r}.
\]
Write $z_e=z_{nuv}$ for $e=(n,u,v)$ and extend arrays by zero off
$\mathcal E$. Let $Y_q$ be the completion of $c_{00}(\mathcal E)$ in
the norm
\begin{equation}\label{matrix}
 \|z\|_{Y_q}=\max\left\{
 \|z\|_q,\ \|(\delta_n\|z_{nu\cdot}\|_2)_{n,u}\|_q,\
 \|(\delta_n\|z_{n\cdot v}\|_2)_{n,v}\|_q,\
 \|(\delta_n^2 z_e)_e\|_2\right\}.
\end{equation}
The four coordinate maps yield $Y_q\hookrightarrow\ell_q(\ell_2)$.
The diagonal map into the $\ell_\infty$-sum of the four
coordinate spaces in \eqref{matrix} is an isometry. By the
Hahn--Banach theorem, every functional on $Y_q$ extends to this
sum without an increase in norm. The dual of the sum is the
$\ell_1$-sum of the four dual spaces. Restricting the four components of an
extension to $Y_q$ gives the decomposition below. Conversely,
any such decomposition defines an extension of norm at most
the sum of the four norms. Thus
\begin{equation}\label{dual}
\begin{gathered}
 \|x\|_{Y_q^*}=\inf_{x=\sum_{j=0}^3x^j}\sum_{j=0}^3 M_j(x^j),\\
 \begin{aligned}
 M_0(x)&=\|x\|_p,& M_1(x)&=\|(\delta_n^{-1}\|x_{nu\cdot}\|_2)_{n,u}\|_p,\\
 M_3(x)&=\|(\delta_n^{-2}x_e)_e\|_2,&
 M_2(x)&=\|(\delta_n^{-1}\|x_{n\cdot v}\|_2)_{n,v}\|_p .
 \end{aligned}
\end{gathered}
\end{equation}
Both spaces are reflexive with $1$-unconditional coordinate bases.
In \eqref{dual} one may require $\supp x^j\subseteq\supp x$.

For each $e\in\mathcal E_n$ choose $H_e\subseteq\N$ with
$|H_e|=k_n$, a power of two. Put $P_{nt}=\{e\in\mathcal E_n:t\in H_e\}$
and assume that
\[
 \Big|\bigcup_{e\ni w} H_e\Big|\le C k_n
       \quad(w\in I_n\sqcup J_n),
\]
where $e\ni w$ denotes incidence at level $n$. Let
$\sigma_{nt}$, $\xi_{ntu}$ and $\zeta_{ntv}$ be mutually independent
Bernoulli variables. Let $(\varepsilon_{nte})$ be a family of
independent Rademacher variables, independent of all the Bernoulli
variables. We take
\[
 \pr(\sigma_{nt}=1)=k_n^{-1},\qquad
 \pr(\xi_{ntu}=1)=\pr(\zeta_{ntv}=1)=N_n^{-1}.
\]
For $s\in\{p,q\}$ put
\begin{equation}\label{copies}
 F_s z=\sum_{n,t}N_n^{2/s}\sigma_{nt}
           \sum_{e\in P_{nt}} z_e\,\xi_{ntu}\zeta_{ntv}\varepsilon_{nte}.
\end{equation}

We shall realize the matrix space and its dual simultaneously.
The pairing in the next proposition gives a left inverse for
each map. This will also give a projection when we restrict
the ambient space to $R_s^{\omega^2}$.

\begin{proposition}\label{repl}
The maps $F_q:Y_q\to L_q$ and $F_p:Y_q^*\to L_p$ satisfy
\[
 \|F_q\|+\|F_p\|\lesssim_{q,C}1,\qquad
 \int F_p x\,\overline{F_q z}=\sum_e x_e\overline{z_e}
             \quad(x\in Y_q^*,\ z\in Y_q).
\]
For $s\in\{p,q\}$, the range of $F_s$ is complemented in every
closed subspace $Z\subseteq L_s$ that contains it. More precisely,
if $s'=s/(s-1)$ and $\ran F_s\subseteq Z$, then
\[
 P_s=(F_sF_{s'}^*)|_Z,\qquad P_s^2=P_s,\qquad \ran P_s=\ran F_s .
\]
\end{proposition}
\begin{proof}
We first compute the pairing of the two maps. For finitely
supported $x$ and $z$, orthogonality of the edge signs gives
\[
 \int F_p x\,\overline{F_q z}
 \byeq{copies}{=}\sum_n\sum_{e\in\mathcal E_n}x_e\overline{z_e}\,
   |H_e|N_n^2 k_n^{-1}N_n^{-2}=\sum_e x_e\overline{z_e}.
\]
To estimate the norm of $F_q$, we shall apply the moment
estimate \eqref{positive} first to the independent groups and
then to the row and column variables within each group.
Set $b=q/2$, $c_e=|z_e|^2$ and
$U_{nt}=\sum_{e\in P_{nt}}c_e\xi_{ntu}\zeta_{ntv}$.
Condition first on the Bernoulli variables and apply the
Khintchine inequality to the edge signs. The random variables
$\sigma_{nt}N_n^{4/q}U_{nt}$ are independent across groups. Their
expectations sum to $\sum_e\delta_n^4c_e$, since each edge at
level $n$ occurs in $k_n$ groups and
$N_n^{4/q-2}=\delta_n^4$. Hence \eqref{positive} gives
\begin{align*}
 \|F_qz\|_q^q
 &\lesssim_q\E\Big(\sum_{n,t}N_n^{4/q}\sigma_{nt}U_{nt}\Big)^b\\
 &\lesssim_q \sum_{n,t} k_n^{-1}N_n^2\E U_{nt}^b
       +\Big(\sum_e\delta_n^4 c_e\Big)^b .
\end{align*}
Fix a group $(n,t)$, restrict the sums to $P_{nt}$ and suppress
the group indices. Set $R_u=\sum_v c_e\zeta_v$. Conditional on
the column variables $(\zeta_v)_v$, the summands $\xi_u R_u$
are independent. Apply \eqref{positive} to their sum and integrate
over the column variables. We then apply \eqref{positive} to each
$R_u$ separately and to $\sum_v\zeta_v\sum_u c_e$. This gives
\begin{align*}
 N_n^2\E U_{nt}^b
 &\lesssim_q N_n\sum_u\E R_u^b+
       N_n^{2-b}\E\Big(\sum_v\zeta_v\sum_u c_e\Big)^b\\
 &\lesssim_q\sum_e c_e^b
   +\delta_n^q\sum_u\Big(\sum_v c_e\Big)^b
   +\delta_n^q\sum_v\Big(\sum_u c_e\Big)^b
   +\delta_n^{2q}\Big(\sum_e c_e\Big)^b .
\end{align*}
Here $N_n^{1-b}=\delta_n^q$. For $D\subseteq\mathcal E_n$,
\[
 \sum_t k_n^{-1}\Big(\sum_{e\in D\cap P_{nt}}c_e\Big)^b
 \le \Big(\sum_{e\in D}c_e\Big)^{b-1}
     \sum_{e\in D}\frac{|H_e|}{k_n}c_e
 =\Big(\sum_{e\in D}c_e\Big)^b .
\]
Apply this estimate in turn to a singleton, a row, a column
and a whole level. The first three contributions are bounded
by the $q$th powers of the first three norms in \eqref{matrix}.
For the fourth, use
\[
 \sum_n\delta_n^{2q}\Big(\sum_{e\in\mathcal E_n} c_e\Big)^b
 \le\Big(\sum_n\delta_n^4\sum_{e\in\mathcal E_n}c_e\Big)^b
\]
since $b=q/2>1$. This proves $\|F_qz\|_q\lesssim_q\|z\|_{Y_q}$.

For $a=p/2<1$ replace $c_e$ by $|x_e|^2$ in $U_{nt}$ and put
$S=\sum_{n,t}\sigma_{nt}N_n^{4/p}U_{nt}$. The second moment in
the signs gives $\|F_p x\|_p^p\le\E S^a$. By subadditivity and
Jensen's inequality, respectively,
\[
 \E S^a\le\sum_{n,t}k_n^{-1}\sum_{e\in P_{nt}} c_e^a=M_0(x)^p,
 \qquad
 \E S^a\le(\E S)^a=\Big(\sum_e\delta_n^{-4}c_e\Big)^a=M_3(x)^p .
\]
Applying subadditivity over rows and Jensen's inequality in $\zeta$
gives
\[
 \E S^a\le \sum_{n,t,u}k_n^{-1}N_n^{1-a}
       \Big(\sum_{v:e\in P_{nt}} c_e\Big)^a
 \le C\sum_{n,u}\delta_n^{-p}\Big(\sum_v c_e\Big)^a=C M_1(x)^p,
\]
since $N_n^{1-a}=\delta_n^{-p}$ and each row uses at most $Ck_n$
labels. Interchanging rows and columns gives $\E S^a\le C M_2(x)^p$.
For every decomposition $x=\sum_{j=0}^3x^j$, the preceding four
estimates give
\[
 \|F_px\|_p\le\sum_{j=0}^3\|F_px^j\|_p
             \lesssim_C\sum_{j=0}^3M_j(x^j).
\]
Taking the infimum over all such decompositions and using
\eqref{dual}, we obtain $\|F_px\|_p\lesssim_C\|x\|_{Y_q^*}$.
Finally, the pairing extends by density to $Y_q^*\times Y_q$.
We take the dual to consist of linear functionals, with the
bilinear pairings $(x,z)\mapsto\sum_e x_e z_e$ and
$(f,g)\mapsto\int fg$. Over $\mathbb C$, the random variables
in \eqref{copies} are real, so $F_q\bar z=\overline{F_qz}$.
Substituting $\bar z$ for $z$ in the identity of the proposition
thus gives, over either scalar field,
\[
 (F_q^*F_p x)(z)=\int (F_p x)(F_q z)
         =\sum_e x_e z_e=x(z).
\]
Taking adjoints and using the canonical identification
$Y_q^{**}=Y_q$, we obtain
\[
 F_q^*F_p=\Id_{Y_q^*},\qquad F_p^*F_q=\Id_{Y_q}.
\]
In particular, both maps are isomorphic embeddings. For
$s\in\{p,q\}$ and $s'=s/(s-1)$, we have $F_{s'}^*F_s=\Id$.
If $\ran F_s\subseteq Z\subseteq L_s$, then
\[
 P_s(Z)\subseteq\ran F_s,\qquad
 P_sF_s=F_s(F_{s'}^*F_s)=F_s .
\]
Thus $P_s$ fixes its range and projects $Z$ onto $\ran F_s$.
\end{proof}

We next give a sufficient condition for the ranges of both
embeddings to lie in the corresponding spaces at $\omega^2$.

\begin{lemma}\label{branches}
For each group $(n,t)$ suppose the variables in \eqref{copies}
are realized on a countable rooted tree $T_{nt}$ of finite height
with finitely many independent binary digits at each vertex.
If the vertices used by each product
$\sigma_{nt}\xi_{ntu}\zeta_{ntv}\varepsilon_{nte}$ lie on a single
branch of $T_{nt}$, the variables admit a joint realization with
\[
                 F_q(Y_q)\subseteq R_q^{\omega^2},\qquad
                 F_p(Y_q^*)\subseteq R_p^{\omega^2}
\]
preserving their joint law.
\end{lemma}
\begin{proof}
Let $h(v)$ be the remaining height at $v$ and $b(v)$ the number of
digits there. After adjoining unused digits, we may assume that
\[
 \alpha(v)=\omega h(v)+b(v)<\omega^2
\]
is distinct among siblings and among all group roots. Indeed, within
each of these countable families enumerate the vertices and increase
$b(v)$ to avoid the finitely many earlier choices of the same
height. There is no uniform bound on $b(v)$ required here. If $w$ is
a child of $v$, then $\alpha(w)<\omega h(v)$. For $s\in\{p,q\}$,
\eqref{brsdef} gives
\[
 R_s^{\alpha(v)}=
 \begin{cases}
  D_{b(v)},&h(v)=0,\\
  L_s(\D_{b(v)};R_s^{\omega h(v)}),&h(v)>0.
 \end{cases}
\]
Place $R_s^{\alpha(w)}$ for the children $w$ on distinct independent
coordinates of $R_s^{\omega h(v)}$. Multiplication by any function
of the $b(v)$ digits preserves $R_s^{\alpha(v)}$. If $h(v)=0$,
every product supported at $v$ belongs to $D_{b(v)}$. For
$h(v)>0$, a branch starting at $v$ meets at most one child $w$.
By induction the product below $v$ belongs to the copy assigned
to $w$. Multiplying by the factor at $v$ places the whole product
in $R_s^{\alpha(v)}$. Since $\alpha(v)<\omega^2$ for every root,
we can assign the roots to distinct independent coordinates of
$R_s^{\omega^2}$. The same choice of digits works for $s=p,q$.
\end{proof}

To finish the construction we must check that the ranges are
$\mathcal L_s$-spaces. The next lemma reduces this to finding
one copy of $\ell_s$ in each complemented range.

\begin{lemma}\label{LRaux}
Let $1\le s<\infty$ and let $X$ be a Banach space. Then
\[
 \ell_s\hookrightarrow X\comp L_s
 \quad\Longrightarrow\quad X\in\mathcal L_s .
\]
\end{lemma}
\begin{proof}
We include the finite-dimensional argument for this case of
\cite{LR}. We may identify $X$ with its complemented image in
$L_s$. Indeed, pulling back a finite-dimensional enlargement
under an isomorphism $J$ multiplies its Banach--Mazur distance
estimate by at most $\|J\|\,\|J^{-1}\|$.
Fix a projection $P:L_s\to X$ and an embedding $V:\ell_s\to X$
with $\|V\|\le1$ and $\|V^{-1}\|=K$. Let $E\subseteq X$ be
finite dimensional and nonzero, and fix a projection $P_E:X\to E$.
Choose an averaging projection $Q$ onto the step functions of a
finite partition so that
\[
 \ran Q\cong\ell_s^m\ \text{isometrically},\qquad
 \|(I-Q)|_E\|<\frac{1}{2\|P\|\|P_E\|}.
\]
Such a $Q$ exists by uniform convergence of the dyadic averages
on the compact unit ball of $E$. Since $P|_X=\Id_X$,
\[
 D=(I-PQ)P_E=P(I-Q)P_E,\qquad
 \|D\|\le\|P\|\|(I-Q)|_E\|\|P_E\|<\tfrac12 .
\]
Set $A=Q|_X$ and $B=(I-D)^{-1}P|_{\ran Q}$. Then
\[
 \|A\|\le1,\quad \|B\|\le2\|P\|,\qquad
 BAx=(I-D)^{-1}PQx=x\quad(x\in E).
\]
Choose a finite $\Phi\subseteq B_{X^*}$ with
$\max_{\phi\in\Phi}|\phi(x)|\ge\|x\|/2$ on $\ran B$.
Choose $m$ pairwise disjoint sets of coordinates, each of
cardinality $|\Phi|+1$. On each set the $|\Phi|$ homogeneous
equations $\phi(Vu)=0$, $\phi\in\Phi$, have a nonzero solution.
After normalization we obtain disjointly supported unit vectors
$u_1,\ldots,u_m$ in $\ell_s$. Define $Ue_j=Vu_j$. Then
\[
 K^{-1}\|y\|_s\le\|Uy\|\le\|y\|_s,\qquad
 \|x+Uy\|\ge\tfrac12\|x\|\quad(x\in\ran B,\ y\in\ell_s^m).
\]
Set $J=B+U(I-AB)$. Since $BA|_E=\Id_E$, we have $JA|_E=\Id_E$.
In particular, $E\subseteq J\ell_s^m$. Also,
$\|J\|\le\|B\|+1+\|A\|\|B\|\le1+4\|P\|$. For $y\in\ell_s^m$,
the preceding lower estimate gives
$\|By\|\le2\|Jy\|$. Consequently,
\begin{align*}
 \|y\|_s
 &\le\|ABy\|_s+\|(I-AB)y\|_s\\
 &\le\|By\|+K\|Jy-By\|\le(2+3K)\|Jy\|.
\end{align*}
Thus $d(J\ell_s^m,\ell_s^m)\le(1+4\|P\|)(2+3K)$, independently
of $E$.
\end{proof}

It remains to choose graphs that meet two requirements. Their
edges must admit the branch representation of Lemma~\ref{branches},
and omitting infinitely many levels must obstruct complemented
embeddings. The following choice of window lengths achieves both.

\begin{proof}[Proof of Theorem~\ref{t6}]
Fix $1<p<2$ and let $q=p/(p-1)$. We construct the two families
for $p$ and $q$ simultaneously. For $n\in\N$ set
\[
 N_n=2^{n^2},\qquad m_n=nN_n,\qquad
 d_0=1,\qquad d_n=(d_{n-1}+1)m_n .
\]
First, with $d=d_n$, $m=m_n$ and $[\N]^d$ denoting increasing
$d$-tuples, take
\begin{align*}
 I_n&=[\N]^d,\qquad J_n=[\N]^{d+m-1}\times\N,\\
 (u,(a,j))\in G_n
 &\quad\Longleftrightarrow\quad
 u\in W_d(a)=\{(a_h,\ldots,a_{h+d-1}):1\le h\le m\}.
\end{align*}
For each edge $e$ incident to $(a,j)$ let
\[
 k_n=2^{\lfloor\log_2(d-m+1)\rfloor},\qquad
 H_e=\{a_m,\ldots,a_{m+k_n-1}\}
       \subseteq\bigcap_{u\in W_d(a)}\{u_1,\ldots,u_d\}.
\]
Each column therefore uses exactly $k_n$ labels. For a fixed
row $u$, every incident label belongs to $u$. Since $d\ge2m$,
\[
 \Big|\bigcup_{e\ni u}H_e\Big|\le d\le 2(d-m+1)<4k_n .
\]
Thus the incidence condition in Section~\ref{s6} holds with $C=4$.

Next, fix $(n,t)$. Order the tree
\[
 \mathcal T_{nt}=\bigcup_{h=0}^{d-1}[\{t+1,t+2,\ldots\}]^h
\]
by extension. Write $u_{>t}$ for the suffix of $u$ consisting of
entries greater than $t$. Place $\sigma_{nt}$ at the empty string
and $\xi_{ntu}$ at $u_{>t}$ for each incident row. Each vertex
carries only finitely many row variables, since
\[
 \#\{u\in I_n:u_{>t}=w\}\le 2^t
                 \qquad(w\in\mathcal T_{nt}).
\]
For each column
$v=(a,j)$ using $t$, attach a distinct leaf $w_v$ to $a_{>t}$.
Place $\zeta_{ntv}$ and the $m$ edge signs there. With $\preceq$
denoting the tree order, we have
\[
 (n,u,v)\in P_{nt}\ \Longrightarrow\
 |a_{>t}|\le d-1,\qquad
 \varnothing\preceq u_{>t}\preceq a_{>t}\prec w_v .
\]
Indeed, $t\in H_e\subseteq\{a_m,\ldots,a_d\}$, so every window
$u\in W_d(a)$ contains $t$. Since the entries of a window are
consecutive in $a$, the entries of $u$ greater than $t$ form an
initial segment of $a_{>t}$, possibly the empty one. The last window contains all
entries of $a$ greater than $t$ as well as $t$ itself, so
$|a_{>t}|\le d-1$. Lemma~\ref{branches} now applies.

For $A\in\Ainf$ let $Y_q(A)$ be the coordinate subspace on levels
$n\in A$. Corollary~\ref{order} in the appendix gives
\begin{equation}\label{orderentry}
              Y_q(A)\comp Y_q(B)\ \Longleftrightarrow\ A\subseteq^*B,
 \qquad Y_q(A)\simeq Y_q(B)\ \Longleftrightarrow\ |A\triangle B|<\infty .
\end{equation}
We verify that both equivalences pass to the dual spaces.
Suppose that $T:Y_q(A)\to Y_q(B)$ and $R:Y_q(B)\to Y_q(A)$
satisfy $RT=\Id_{Y_q(A)}$. Taking adjoints yields
\[
 Y_q(A)^*\xrightarrow{\,R^*\,}Y_q(B)^*
          \xrightarrow{\,T^*\,}Y_q(A)^*,\qquad
 T^*R^*=\Id_{Y_q(A)^*}.
\]
Thus $Y_q(A)^*\comp Y_q(B)^*$. Conversely, for
$U:Y_q(A)^*\to Y_q(B)^*$ with bounded left inverse $V$,
reflexivity gives
\[
 VU=\Id_{Y_q(A)^*}
 \ \Longrightarrow\ U^*V^*=\Id_{Y_q(A)}
 \ \Longrightarrow\ Y_q(A)\comp Y_q(B).
\]
If $U$ and $V$ are inverses, then so are $U^*$ and $V^*$.
A coordinate restriction has a norm-one right inverse
given by extension by zero. Its adjoint therefore identifies
$Y_q(A)^*$ isometrically with the corresponding coordinate subspace
of $Y_q^*$.
Let $P_A$ denote the projection in $Y_q$ onto the levels in $A$.
Put $X_A^{(q)}=F_q(Y_q(A))$ and $X_A^{(p)}=F_p(Y_q(A)^*)$.
The corresponding projections on $L_q$ and $L_p$ are
\[
 Q_A^{(q)}=F_q P_A F_p^*,\qquad
 Q_A^{(p)}=F_p P_A^* F_q^* .
\]
The two left inverse identities give
\[
 \begin{aligned}
 Q_A^{(q)}F_q&=F_qP_A(F_p^*F_q)\byres{Proposition}{repl}{=}F_qP_A,\\
 Q_A^{(p)}F_p&=F_pP_A^*(F_q^*F_p)\byres{Proposition}{repl}{=}F_pP_A^* .
 \end{aligned}
\]
For $s\in\{p,q\}$ it follows that
\[
 Q_A^{(s)}(L_s)\subseteq X_A^{(s)},\qquad
 Q_A^{(s)}|_{X_A^{(s)}}=\Id_{X_A^{(s)}},\qquad
 X_A^{(s)}\byres{Lemma}{branches}{\subseteq}R_s^{\omega^2}.
\]
Hence $Q_A^{(s)}$ and its restriction to $R_s^{\omega^2}$ are
projections onto $X_A^{(s)}$.
Transporting the two equivalences in \eqref{orderentry} by
$F_q$ and $F_p$ proves both assertions about the order and the
isomorphism types of the ranges.
Choose one edge $e_n$ per level $n\in A$. On arrays supported on
these edges, H\"older's inequality gives
\[
 \|z\|_q\le\|z\|_{Y_q}\le
 \max\{1,\|(\delta_n^2)_{n\in A}\|_r\}\|z\|_q,\qquad
 \sum_n\delta_n^{2r}=\sum_n2^{-2n^2}<\infty .
\]
The coordinate projection onto these edges is contractive. Thus
$\ell_q\comp Y_q(A)$ and, by duality, $\ell_p\comp Y_q(A)^*$.
It follows that for $s\in\{p,q\}$,
\[
 \ell_s\hookrightarrow X_A^{(s)}\comp L_s
 \quad\overset{\text{Lemma~\ref{LRaux}}}{\Longrightarrow}\quad
 X_A^{(s)}\in\mathcal L_s .
\]

\Needspace{7\baselineskip}
Finally, fix an injection $\iota:\{0,1\}^{<\N}\to\N$ and put
$A_x=\{\iota(x|_k):k\ge1\}$ for $x\in\{0,1\}^{\N}$. By \eqref{orderentry},
\[
 x\ne y\ \Longrightarrow\ |A_x\cap A_y|<\infty
 \ \Longrightarrow\ A_x\not\subseteq^* A_y
 \ \byeq{orderentry}{\Longrightarrow}\ X_{A_x}^{(s)}\mathrel{\stackrel{c}{\not\hookrightarrow}} X_{A_y}^{(s)}
 \quad(s=p,q).
\]
Thus each family contains an antichain of cardinality $\cc$.
\end{proof}

The order in Theorem~\ref{t6} can also be expressed in terms of
projections. For $s=p,q$, choose a projection $P_A$ on $L_s$ with
range $X_A^{(s)}$. Since $\ell_s\hookrightarrow X_A^{(s)}$,
$\Id_{\ell_s}$ factors through every $P_A$
\cite[p.~1106]{JS08}. For two such projections,
\[
 \exists\,S,T\in\B(L_s)\colon P_A=SP_BT
 \quad\Longleftrightarrow\quad X_A^{(s)}\comp X_B^{(s)}
 \quad\Longleftrightarrow\quad A\subseteq^* B .
\]
Indeed, restricting a factorization to $\ran P_A$ gives a left
inverse $P_AS|_{\ran P_B}$ for $P_BT|_{\ran P_A}$. Conversely, if
$J:X_A^{(s)}\to X_B^{(s)}$ has a bounded left inverse $Q$, take
$T=JP_A$ and $S=QP_B$. Passing to the closed ideal generated
by $P_B$ allows finite sums of such products and their norm limits.
Johnson and Schechtman \cite{JS21} proved that $\B(L_s)$ has
$2^{2^{\aleph_0}}$ distinct closed ideals.

For comparison, the first infinite-dimensional member
$R_q^\omega$ is isomorphic to Rosenthal's $X_q$ \cite{KM}.
Zheng \cite{Zheng} characterized factorization through $X_q$
for operators on $L_q$ by an upper $\ell_q\oplus\ell_2$ tree
estimate after a change of density. For a projection $P$ on $L_q$
the same factorization argument gives
\[
 P\ \text{factors through }X_q
 \quad\Longleftrightarrow\quad \ran P\comp R_q^\omega .
\]

\section{Nonembedding into \texorpdfstring{$R_p^\alpha$}{Rp alpha} for \texorpdfstring{$1\le p<2$}{1 <= p < 2}}\label{s4}

The graphs in Section~\ref{s6} were chosen so that the associated
spaces embed complementably into $R_p^{\omega^2}$. We now use
complete bipartite graphs to construct a complemented subspace
of $L_p$ that does not embed into any $R_p^\alpha$,
$\alpha<\omega_1$. This proves Theorem~\ref{t4} for $1<p<2$.
We discuss the endpoint $p=1$ separately in Remark~\ref{acuend}.

Fix $1<p<2$ and put $q=p/(p-1)$, $1/r=1/p-1/2$ and $a=p/2$.
In the construction of Section~\ref{s6} take $G_n=\N\times\N$
and $\delta_n=2^{-n/r}$. To rule out an embedding of $Y_q^*$
into $R_p^\alpha$, we compare estimates on rows and columns
with those on a matching. We first describe the martingale
differences on the target space. We shall use this description
again in Section~\ref{big4}.

By \eqref{brsdef}, a successor adds one common ancestor to the
forest of independent binary digits, and a limit takes a disjoint
union of forests. Thus each Walsh monomial in the generating
family for $R_p^\alpha$ is supported on a chain. Every vertex has
only finitely many ancestors, and every branch is finite.
For a finite ordinal the target is finite dimensional and cannot
contain either of the infinite-dimensional spaces constructed
below. Hence in the nonembedding arguments we may suppose
$\alpha\ge\omega$. Attach a deterministic root $o$ for constants.
Enumerate the vertices
$t_0=o,t_1,\ldots$ with ancestors first. Write $P_t$ for the path
from $o$ to $t$ and $\E_F$ for conditional expectation on the digits
in $F$. Put $F_j=\{t_i:0\le i\le j\}$ and
\[
 \Delta_o=\E,\qquad
 \Delta_{t_j}=\E_{F_j}-\E_{F_{j-1}}\quad(j\ge1).
\]
For a Walsh monomial only the difference at its last vertex can
be nonzero. By closure,
\[
       \Delta_t R_p^\alpha\subseteq L_p(\sigma(P_t)),\qquad
       \operatorname{rank}(\Delta_t|_{R_p^\alpha})\le 2^{|P_t|},
\]
where $\sigma(P_t)$ is generated by the digits along $P_t$.

For the images of matrix units, estimates along a single row
or column will be available from the dual norm. The following
lemma finds a matching, that is, a set of entries in distinct
rows and distinct columns, on which essentially the same upper
estimate holds. On such a set the dual norm gives a stronger
lower estimate.

\begin{lemma}\label{matching}
Let $0<a<1$, $Q_{ij}=\sum_t q_{ij,t}$ for $i,j\in\N$, and suppose
\[
 \begin{gathered}
 q_{ij,t}\ge0,\qquad q_{ij,t}\ \text{is }\sigma(P_t)\text{-measurable},
 \qquad q_{ij,t}\xrightarrow[j\to\infty]{\pr}0\quad(i,t\ \text{fixed}),\\
 \lim_{H\to\infty}\sup_{i,j}\E[Q_{ij}^a\one_{\{Q_{ij}>H\}}]=0 .
 \end{gathered}
\]
Let $\pi_1,\pi_2$ denote the coordinate projections on $\N^2$.
Assume that for every finite $D\subset\N^2$,
\begin{equation}\label{line}
 \min\{|\pi_1D|,|\pi_2D|\}=1
 \quad\Longrightarrow\quad
 \E\Big(\sum_{(i,j)\in D}Q_{ij}\Big)^a\le A|D|^a .
\end{equation}
For each $k\in\N$ and $\epsilon>0$ there exists $M\subset\N^2$ with
\[
 |M|=|\pi_1M|=|\pi_2M|=k,\qquad
 \E\Big(\sum_{(i,j)\in M}Q_{ij}\Big)^a\le (2A+\epsilon)k^a .
\]
\end{lemma}
\begin{proof}
Fix $k\in\N$ and $\epsilon>0$. Choose $\rho,H,\tau,R,\eta>0$,
in this order, such that
\[
 \begin{gathered}
 \rho k+3\rho k^a<\epsilon k^a,\qquad
 \sup_{i,j}\E[Q_{ij}^a\one_{\{Q_{ij}>H\}}]<\rho,\\
 (2\tau)^a<\rho,\qquad 3(1+R)\eta+HA R^{-a}<\tau/3 .
 \end{gathered}
\]
The path space $\mathcal P=\{P_t:t\in\mathcal T\}$ is countable
and compact in $\{0,1\}^{\mathcal T}$, since every limit is a
finite ancestor-closed chain containing the root. Define
\[
 \mu_{ij}=\sum_t \E\Big(\frac{q_{ij,t}}{1+Q_{ij}}\Big)\delta_{P_t},
 \qquad \mu_{ij}(\mathcal P)=\E\frac{Q_{ij}}{1+Q_{ij}}\le1 .
\]
By compactness and diagonal selection, pass to a common subsequence
of columns and then a subsequence of rows, relabeling so that
\[
 \mu_{ij}\xrightarrow[j\to\infty]{w^*}\mu_i,\qquad
 \mu_i\xrightarrow[i\to\infty]{w^*}\mu .
\]

Take $F$ finite and ancestor-closed with $o\in F$ and
$\mu(\{P_t:t\notin F\})<\eta$. Let $\partial F$ be the vertices
immediately outside $F$. For $S\subseteq\partial F$ set
\[
 [S]=\{P_t:P_t\cap S\ne\varnothing\},\qquad
 W_{ij}(S)=\sum_{P_t\in[S]}q_{ij,t}.
\]
For finite $S$ the set $[S]$ is clopen. Select a subsequence of rows
and disjoint finite $B_i\subseteq\partial F$ so that
\begin{equation}\label{Bsets}
                 \mu_i([B_i^c])\le3\eta,\qquad B_i^c=\partial F\setminus B_i .
\end{equation}
Indeed, with $S$ the union of the preceding sets, choose $i$ larger than the preceding indices
with $\mu_i([S])<2\eta$ and then a finite $B_i\subseteq S^c$
such that $\mu_i([S^c\setminus B_i])<\eta$.
Here we use weak-star convergence only for the continuous
indicator $\one_{[S]}$ with $S$ finite. For the fixed measure
$\mu_i$, the sets $[S^c\setminus B]$ decrease to the empty set
as $B$ exhausts $S^c$ through finite sets, since each path
meets $\partial F$ at most once. Countable additivity therefore
gives the required $B_i$. The inclusion
$[B_i^c]\subseteq[S]\cup[S^c\setminus B_i]$ gives \eqref{Bsets}.

Next, write
\[
 \begin{gathered}
 A_{ij}=W_{ij}(B_i),\quad D_{ij}=Q_{ij}-A_{ij},\\
 u_{ij}=\E_F(A_{ij}\wedge H),\qquad v_{ij}=\E_F(D_{ij}\wedge H).
 \end{gathered}
\]
By finite dimensionality, further common subsequences satisfy
\[
 (u_{ij},v_{ij})\xrightarrow[j\to\infty]{L_\infty}(u_i,v_i)
                  \xrightarrow[i\to\infty]{L_\infty}(u,v).
\]
For fixed $j$, put $Z_{ij}=(A_{ij}\wedge H)-u_{ij}$.
The disjointness of the $B_i$ gives conditional independence
over the digits in $F$. Thus for any $l$-element set $I$ of rows,
\[
 \E_F Z_{ij}=0,\qquad
 \E_F\Big|l^{-1}\sum_{i\in I}Z_{ij}\Big|^2
 =l^{-2}\sum_{i\in I}\E_F|Z_{ij}|^2\le H^2/l .
\]
In the next display the sums are over $i\in I$.
Using $|x^a-y^a|\le|x-y|^a$ for $x,y\ge0$ and \eqref{line}, we get
\[
 \E\Big(l^{-1}\sum_i u_{ij}\Big)^a
 \le \E\Big(l^{-1}\sum_i Q_{ij}\Big)^a+(H/\sqrt l)^a
 \le A+(H/\sqrt l)^a.
\]
For $I=\{n+1,\ldots,n+l\}$, take the limits in the indicated
order. The $L_\infty$ convergence above gives
\[
 \E u^a=\lim_{n\to\infty}\lim_{j\to\infty}
 \E\Big(l^{-1}\sum_{i=n+1}^{n+l}u_{ij}\Big)^a
 \le A+(H/\sqrt l)^a .
\]
Letting $l\to\infty$ gives $\E u^a\le A$.

Now fix $i$. For finite $S\subseteq B_i^c$ use \eqref{line} and
\eqref{Bsets} to obtain
\begin{align*}
 \E(W_{ij}(S)\wedge H)
 &\le (1+R)\mu_{ij}([S])+H\pr(Q_{ij}>R),\\
 \limsup_{j\to\infty}\E(W_{ij}(S)\wedge H)
 &\le 3(1+R)\eta+HA R^{-a}<\tau/3 .
\end{align*}
Also $\E[(\sum_{t\in F}q_{ij,t})\wedge H]\to0$ by convergence in
probability and boundedness. Recursively, starting with $j_0=0$ and setting $S=\bigcup_{d<h}S_d$,
choose $j_h>j_{h-1}$ and then a finite $S_h\subseteq B_i^c\setminus S$
so that
\[
 \begin{gathered}
 V_h=W_{ij_h}(S_h)\wedge H,\qquad
 0\le V_h\le D_{ij_h}\wedge H,\qquad
 \E[(D_{ij_h}\wedge H)-V_h]<\tau .
 \end{gathered}
\]
Indeed, put $C_{ij}=\sum_{t\in F}q_{ij,t}$. The partition
of paths at $\partial F$ gives
\[
 D_{ij}=C_{ij}+W_{ij}(S)+W_{ij}(B_i^c\setminus S).
\]
Choose $j=j_h$ so that the expectations of $C_{ij}\wedge H$ and
$W_{ij}(S)\wedge H$ are each less than $\tau/3$. By monotone
convergence choose $S_h$ so that
\[
 \E[(W_{ij}(B_i^c\setminus S)\wedge H)-V_h]<\tau/3 .
\]
Subadditivity of $x\mapsto x\wedge H$ now gives the claimed error.
The $V_h$ are conditionally independent given $F$. Hence
\[
 \begin{gathered}
 \|v_{ij_h}-\E_F V_h\|_1<\tau,\qquad
 \Big\|l^{-1}\sum_{h=1}^l(V_h-\E_F V_h)\Big\|_2\le H/\sqrt l,\\
 \E\Big(l^{-1}\sum_{h=1}^l v_{ij_h}\Big)^a
 \le\E\Big(l^{-1}\sum_{h=1}^l Q_{ij_h}\Big)^a+(H/\sqrt l)^a+\tau^a
 \le A+(H/\sqrt l)^a+\tau^a .
 \end{gathered}
\]
Letting $l\to\infty$ and then $i\to\infty$ gives $\E v^a\le A+\rho$.
The indices $j_h$ in this argument may depend on $i$. They form
a subsequence of a row whose limit $v_i$ has already been fixed.
Thus this extra selection leaves both common limits unchanged.

Finally, choose $k$ distinct rows $i$ with
$\|u_i+v_i-u-v\|_\infty<\rho^{1/a}/2$. In each row choose a distinct
column $j$ with $\|u_{ij}+v_{ij}-u_i-v_i\|_\infty<\rho^{1/a}/2$.
The resulting matching $M$ satisfies
\[
 \max_{(i,j)\in M}\|u_{ij}+v_{ij}-u-v\|_\infty<\rho^{1/a}.
\]
By the choice of $H$, truncating the $k$ terms costs at most
$k\rho$. Applying conditional Jensen's inequality and using
$\E_F(Q_{ij}\wedge H)\le u_{ij}+v_{ij}$, we obtain
\begin{align*}
 \E\Big(\sum_M Q_{ij}\Big)^a
 &\le k\rho+\E\Big(\sum_M(u_{ij}+v_{ij})\Big)^a\\
 &\le k\rho+k^a(\E u^a+\E v^a+\rho)
 \le k\rho+k^a(2A+2\rho)<(2A+\epsilon)k^a .\qedhere
\end{align*}
\end{proof}

We apply Lemma~\ref{matching} to the square functions of the
images of the coordinate functionals. On a matching the dual
matrix norm will force a lower bound incompatible with the
estimate obtained from the rows and columns.

\begin{proof}[Proof of Theorem~\ref{t4} for $1<p<2$]
Take $G_n=\N\times\N$, $N_n=2^n$ and $H_e=\{1\}$ in
\eqref{matrix}--\eqref{copies}. By Proposition~\ref{repl} and
Lemma~\ref{LRaux}, using one edge per level as in Theorem~\ref{t6},
\[
 \ell_p\hookrightarrow B:=Y_q^*\comp\Lp,\qquad B\in\mathcal L_p .
\]
We claim that $B\not\simeq L_p$. Otherwise, by reflexivity,
$L_q\simeq B^*\simeq Y_q$. Since $Y_q\hookrightarrow\ell_q(\ell_2)$,
we would have
\[
 \omega_1=h_q(L_q)\le h_q(\ell_q(\ell_2))
    \overset{\text{Theorem~\ref{t5}}}{=}\omega^2 ,
\]
a contradiction.

Suppose $T:B\hookrightarrow R_p^\alpha$. Fix $n$, put $L=N_n$ and
write $e_{ij}^*$ for the level-$n$ coordinate functionals. Set
\[
 q_{ij,t}=|\Delta_t T e_{ij}^*|^2,\qquad Q_{ij}=\sum_t q_{ij,t}.
\]
For finite $D\subset\N^2$, let $x_\varepsilon=\sum_D
\varepsilon_{ij}e_{ij}^*$. The martingale square function inequality
\cite{Bur} and Hilbert space Khintchine give
\begin{equation}\label{equivmatrix}
 \begin{aligned}
 \E_\varepsilon\|x_\varepsilon\|_B^p
 &\asymp_{p,T} \E_\varepsilon\E
           \Big(\sum_t|\Delta_t T x_\varepsilon|^2\Big)^a\\
 &\asymp_p\E\Big(\sum_D Q_{ij}\Big)^a .
 \end{aligned}
\end{equation}
On level $n$, we have
$\delta_n^2\|z\|_2\le\|z\|_{Y_q}\le\|z\|_2$.
The level projection has norm one, so by duality the norm on
the span of the level-$n$ coordinate functionals is also
equivalent to the Hilbert norm. Thus for fixed $n$ and $i$ the
sequence $(e_{ij}^*)_j$ is weakly null. Since $\Delta_t T$ has
finite rank, for each fixed $t$ we obtain
\[
  \|\Delta_t T e_{ij}^*\|_p\longrightarrow0
  \quad\Longrightarrow\quad
  q_{ij,t}\xrightarrow{\pr}0\qquad(j\to\infty).
\]

For $|D|=k$, the coefficient array of $x_\varepsilon$ has
Hilbert norm $\sqrt k$. If $D$ lies in one row, put the entire
array in the row term of the dual decomposition. The column
case is identical. For unrestricted $D$ use the global term.
Since $p/r=1-p/2=1-a$, this gives
\[
 \|x_\varepsilon\|_B^p\byeq{dual}{\le}
 \begin{cases}
 \delta_n^{-p}k^a=L^{1-a}k^a,&D\text{ in one row or column},\\
 \delta_n^{-2p}k^a=L^{2-2a}k^a,&D\text{ arbitrary}.
 \end{cases}
\]
For fixed $L$ the second estimate and \eqref{equivmatrix} imply
uniform integrability of $\{Q_{ij}^a\}$. The singleton estimate
first gives boundedness in $L_1$. If uniform absolute continuity
of the integrals fails, it still fails after deleting finitely
many members. Thus we may choose distinct pairs $(i_h,j_h)$
and sets $E_h$ of sufficiently small measure so that, writing
$Z_h=Q_{i_hj_h}^a$,
\[
 \int_{E_h}Z_h\ge c_0>0,\qquad
 \int_{E_h}Z_d\le2^{-h-1}c_0\quad(d<h).
\]
The sets $E'_h=E_h\setminus\bigcup_{d>h}E_d$ are disjoint, and
\[
 \int_{E'_h} Z_h\ge\int_{E_h}Z_h-\sum_{d>h}\int_{E_d}Z_h
 \ge c_0\Big(1-\sum_{d>h}2^{-d-1}\Big)\ge c_0/2 .
\]
For $D_k=\{(i_h,j_h):1\le h\le k\}$, \eqref{equivmatrix} gives
\[
 kc_0/2\le\sum_{h=1}^k\int_{E'_h}Z_h
 \le\E\Big(\sum_{D_k}Q_{ij}\Big)^a
 \le C L^{2-2a}k^a ,
\]
contrary to $a<1$ as $k\to\infty$.

All truncations in this argument were made with $L$ fixed.
The constant in \eqref{line}, on the other hand, comes directly
from the first estimate and \eqref{equivmatrix}, with no
dependence on the truncations. Apply Lemma~\ref{matching} with
$A=CL^{1-a}$, $k=L^2$ and $\epsilon=1$. Since the matching $M$
meets each row and column at most once, the row and column terms
in \eqref{matrix} are bounded by $k^{1/q}$. Therefore
\[
 \Big\|\sum_M\varepsilon_{ij}e_{ij}\Big\|_{Y_q}
 =\max\{k^{1/q},L^{-2/r}\sqrt k\}=k^{1/q},
 \qquad
 \Big\|\sum_M\varepsilon_{ij}e_{ij}^*\Big\|_B\ge k^{1/p}.
\]
Indeed, $L^{-2/r}\sqrt k=k^{1/2-1/r}=k^{1/q}$ since $k=L^2$.
The two signed sums pair to $k$, so the second has norm at
least $k/k^{1/q}=k^{1/p}$. Consequently, with $c,C>0$
independent of $n$,
\[
 ck\overset{\eqref{equivmatrix}}{\le}
 \E\Big(\sum_M Q_{ij}\Big)^a
 \overset{\text{Lemma~\ref{matching}}}{\le}(2CL^{1-a}+1)k^a .
\]
Dividing by $k=L^2$ and using $a<1$, we get
\[
 0<c\le2CL^{a-1}+L^{2a-2}\longrightarrow0
 \qquad(n\to\infty),
\]
which is a contradiction.
\end{proof}

At $p=1$ the Radon--Nikod\'ym property provides a direct
obstruction to an embedding. The following argument completes
the answer to Problem~\ref{prob4} in the range $1\le p<2$.

\begin{remark}\label{acuend}
For $p=1$, let $B$ be the range of the projection in
\cite[Theorem~A]{Ac}. The space $B$ has the Schur property and
fails the Radon--Nikod\'ym property. If a separated sequence
$(x_j)\subset B$ were weakly Cauchy, then
\[
 x_{2j}-x_{2j-1}\rightharpoonup0
     \quad\Longrightarrow\quad\|x_{2j}-x_{2j-1}\|\to0,
\]
a contradiction. Applying Rosenthal's $\ell_1$ theorem \cite{Rosl}
to a separated sequence in the unit ball and using Lemma~\ref{LRaux}
gives
\[
 \ell_1\hookrightarrow B\comp L_1,\qquad
 B\in\mathcal L_1,\qquad B\not\simeq L_1,
\]
where the last assertion follows from the Schur property.
Over the real field each $R_1^\alpha$ is a separable dual
space \cite[pp.~226--227]{BRS}. All its closed subspaces have
the Radon--Nikod\'ym property \cite{DU}. The same conclusion
holds over $\mathbb C$ by the realification following
\eqref{brsdef}. Thus $B\not\hookrightarrow R_1^\alpha$ for
every $\alpha<\omega_1$.
For the complex example, complexify the real projection and
the embedding of $\ell_1$ into $B$. The resulting maps are bounded
by applying the real bounds to the real and imaginary parts.
The same argument for the inverse on its range gives a complex
embedding of $\ell_1$ into $B_{\mathbb C}$. Since
$(B_{\mathbb C})_{\mathbb R}\simeq B\oplus B$, the Schur property
and failure of the Radon--Nikod\'ym property persist. Thus
Lemma~\ref{LRaux} and the same obstruction apply over $\mathbb C$.
\end{remark}

\section{Nonembedding into \texorpdfstring{$R_p^\alpha$}{Rp alpha} for \texorpdfstring{$2<p<\infty$}{2 < p < infinity}}\label{big4}

It remains to prove Theorem~\ref{t4} for $2<p<\infty$.
We retain the description of $R_p^\alpha$ by a single forest
from Section~\ref{s4}. In the domain we use two independent
copies of a tree. The two copies allow us to vary one coordinate
while keeping the other fixed. This will give incompatible
estimates at two consecutive levels.

\subsection{The construction and localization of path functions}\label{sec:pathfunctions}
Fix $2<p<\infty$ and put $q=p/2$. We first construct the
complemented subspace $X$ of $L_p$ and show that $X\not\simeq L_p$.
We then prove a localization lemma for functions on the paths
of the target forest.

For $m\ge1$ let $\mathcal T_m=\bigcup_{j=1}^m\N^j$, ordered by initial
segment. Let $(\xi_v)_{v\in\mathcal T_m}$ be independent and uniform
on $\{0,1\}^m$. On two independent copies of this probability space set
\[
 \begin{aligned}
 V_m&=\overline{\spn}\{f((\xi_v)_{v\in C}): C\text{ a chain in }\mathcal T_m\},\\
 X_m&=\overline{\spn}\{f(s)g(t):f,g\in V_m\}\subset L_p,\qquad
 X=\Big(\bigoplus_{m\ge1}X_m\Big)_p .
 \end{aligned}
\]
Replacing each vertex by a chain of $m$ binary digits identifies $V_m$
with a Walsh space as in \cite[Theorem~3.8]{BRS}. The common projection
in \cite[Theorem~3.1]{BRS} and its restriction in \cite[Lemma~3.6]{BRS}
give projections $Q_m$ onto $V_m$ with $\sup_m\|Q_m\|\le C_p$.
Indeed, embed the digit tree into the common tree in that proof,
extend functions by ignoring the extra digits, apply the common
projection and condition back onto the embedded digit tree.
The last operation deletes every Walsh monomial using an extra
digit and fixes the monomials on chains of the embedded tree.
For complex scalars one may complexify the real projections,
increasing the bound by at most a factor of two. By Fubini,
\[
 \ran(Q_m^{(s)}Q_m^{(t)})=X_m,\qquad
 \|Q_m^{(s)}Q_m^{(t)}\|\le C_p^2 .
\]
Realize the summands on disjoint intervals, with the usual
$L_p$ normalization. The resulting projection $Q$ satisfies
\[
 Q=\bigoplus_{m\ge1}Q_m^{(s)}Q_m^{(t)},\qquad
 \|Q\|=\sup_m\|Q_m^{(s)}Q_m^{(t)}\|\le C_p^2,\qquad
 \ran Q=X .
\]
Taking the constant function in each summand gives
$\ell_p\hookrightarrow X\comp\Lp$, hence $X\in\mathcal L_p$
by Lemma~\ref{LRaux}.

For $f\in X_m$ the Walsh degree is at most $2m^2$. Hypercontractivity
\cite{Bonami} gives
\[
        \|f\|_2\le\|f\|_p\le(p-1)^{m^2}\|f\|_2 .
\]
For complex-valued $f$, use $\|f\|_p^2\le\|\Re f\|_p^2+\|\Im f\|_p^2$.
Suppose that $X\simeq\Lp$. Then $X$ itself is a complemented
copy of $\Lp$ with the unconditional decomposition $(X_m)$.
By \cite[Theorem~1.1]{BRS}, either $\Lp$ embeds complementably
in some $X_m$ or a normalized block sequence $(z_j)$ of the
decomposition is equivalent to the normalized Haar basis of $\Lp$.
For complex scalars one can apply the real theorem after
realification. The realification of complex $\Lp$ is isomorphic
to two real copies in $\ell_p$ sum and hence to real $\Lp$,
and each realified $X_m$ is still Hilbertian.
The first alternative is impossible since $\ell_p\hookrightarrow
\Lp$ and $X_m$ is Hilbertian. In the second alternative, disjoint
block supports give
\[
 \Big\|\sum_j a_jz_j\Big\|_X^p=\sum_j|a_j|^p
 \quad\Longrightarrow\quad
 L_p\simeq\overline{\spn}\{z_j:j\ge1\}\simeq\ell_p .
\]
This contradicts $\ell_2\hookrightarrow L_p$ and
$\ell_2\not\hookrightarrow\ell_p$. Thus $X\not\simeq\Lp$.

On the target forest let $\mathcal F_S$ be the $\sigma$-field
generated by the digits in $S$, and put $\E_S=\E(\,\cdot\mid\mathcal F_S)$.
For each vertex $t$ let $P_t$ be its path. Define
\[
 \mathcal C=\overline{\Big\{\sum_{t\in J}g_t:
   |J|<\infty,\ 0\le g_t\in L_q(\mathcal F_{P_t})\Big\}}^{\,L_q}.
\]

The next lemma isolates the dependence of a weakly convergent
family on the digits of the target forest. After passing to a
subsequence, we find a common finite set $F$ and pairwise
disjoint unions of subtrees $D_x$ such that $\E_{D_x^c}u_{xb}$
is close to $\E_Fu_{xb}$ in $L_q$, uniformly in $b$. The
disjointness of the $D_x$ will give conditional independence
in the proof of Theorem~\ref{t4}.

\begin{lemma}\label{chainloc}
Let $B\in\N$, $[B]=\{1,\ldots,B\}$, and suppose that
\[
 u_{xb}\in\mathcal C,\qquad \sup_{x,b}\|u_{xb}\|_q<\infty,\qquad
 u_{xb}\rightharpoonup u_b\quad(x\to\infty,\ b\in[B]).
\]
For every $\eta>0$ there exist a finite ancestor-closed set $F$,
an infinite $M\subseteq\N$ and pairwise disjoint unions $(D_x)_{x\in M}$
of complete subtrees starting immediately outside $F$ such that
for $x\in M$ and $b\in[B]$,
\[
 \|\E_{D_x^c}u_{xb}-\E_F u_{xb}\|_q<\eta,\qquad
 \|\E_Fu_{xb}\|_q\le\|u_b\|_q+\eta .
\]
\end{lemma}
\begin{proof}
Choose finite sums $g_{xb}=\sum_tg_{xb,t}$ as in the definition of
$\mathcal C$ with $\|u_{xb}-g_{xb}\|_q<\eta/8$. On the compact path
space $K=\mathcal P$ of Lemma~\ref{matching} put
\[
 \nu_x=\sum_{b,t}\Big(\int g_{xb,t}g_{xb}^{q-1}\Big)\delta_{P_t},
 \qquad \sup_x\nu_x(K)=\sup_x\sum_b\|g_{xb}\|_q^q<\infty .
\]
Pass to a subsequence converging weak-star to $\nu$ and put
$\epsilon=(\eta/8)^q/4$. Choose a finite ancestor-closed $F$
containing $o$ with $\nu(\{P_t:t\notin F\})<\epsilon$, possible
since $K$ is countable. We choose the indices $x$ of $M$ in
increasing order. At a given stage let $S\subseteq\partial F$ be
the finite set of boundary roots used at earlier stages. The
cylinder union $[S]$ is clopen and $\nu([S])<\epsilon$. Thus we
may choose the next $x$ with $\nu_x([S])<2\epsilon$. For each
endpoint outside $F$ occurring in the finite sums $g_{xb}$,
$b\in[B]$, take its first ancestor outside $F$, possibly the
endpoint itself. Use all these boundary roots except those in $S$
to form the union $D_x$ of complete subtrees. These unions are
pairwise disjoint. The only endpoints in the support of $\nu_x$
omitted by $F\cup D_x$ have paths in $[S]$. Consequently
\[
 h_{xb}=\sum_{t\notin F\cup D_x}g_{xb,t},\qquad
 \|h_{xb}\|_q^q\le\int h_{xb}g_{xb}^{q-1}
 \le\nu_x(\{P_t:t\notin F\cup D_x\})<(\eta/8)^q .
\]
Since $g_{xb}-h_{xb}$ is $\mathcal F_{F\cup D_x}$-measurable,
independence gives $(\E_{D_x^c}-\E_F)(g_{xb}-h_{xb})=0$. Hence
\[
 \|(\E_{D_x^c}-\E_F)u_{xb}\|_q
 \le 2\big(\|u_{xb}-g_{xb}\|_q+\|h_{xb}\|_q\big)<\eta .
\]
Finally, $u_{xb}\rightharpoonup u_b$ for each $b$ and $\E_F$
has finite rank. Hence $\|\E_F(u_{xb}-u_b)\|_q\to0$. Since
$[B]$ is finite, this convergence is uniform in $b$. Discarding
finitely many elements of $M$ proves the assertion.
\end{proof}

\subsection{Estimates on two consecutive levels}\label{sec:twolevels}
We now apply Lemma~\ref{chainloc} to functions obtained from
the images of indicators in $X$. We choose the successive
labels alternately from the two trees. Once the preceding
labels are fixed, the second of two successive choices is made
in a different tree from the first. This is why the sum over
the first label in \eqref{mixlower} below has a lower bound
uniform in the choice of the averaging weights.

Fix a countable ordinal $\alpha$ and suppose that
$T:X\to R_p^\alpha$ is an isomorphic embedding. We keep $T$
fixed throughout the argument. For each $m\ge1$ and $1\le r\le m$,
put $B=2^r$ and $N=2m$. Write $\sigma_1(v),\sigma_2(v)\in[B]$
for the labels determined by the first $r$ digits at $v$ in the two
forests. For $h=((x_j,b_j))_{j=1}^k\in(\N\times[B])^k$, $k\le N$,
define
\[
 \begin{aligned}
 v_j&=(x_i)_{1\le i\le j,\ i\equiv j\pmod 2},&
 \iota_j&=\begin{cases}1,&j\text{ odd},\\2,&j\text{ even},\end{cases}\\
 F_h&=\prod_{j=1}^k\one_{\{\sigma_{\iota_j}(v_j)=b_j\}}\in X_m,&
 F_\varnothing&=1,\qquad \int F_h=B^{-k}.
 \end{aligned}
\]
Here $(h,x,b)$ denotes the history obtained by adjoining $(x,b)$,
so $\sum_bF_{h,x,b}=F_h$ for $k<N$. For $|h|=N$ put
$P_h=\sum_t|\Delta_t TF_h|^2\in\mathcal C$.
Indeed, each term is a nonnegative function on a single path.
The square function belongs to $L_p$, so the partial sums
converge in $L_q$ by dominated convergence.
We apply the square function argument in \eqref{equivmatrix}
with coefficients $\sqrt{c_h}$. Since $F_h^2=F_h$, this yields
\begin{equation}\label{poscones}
 c\Big\|\sum_h c_h F_h\Big\|_q^q
 \le\Big\|\sum_h c_h P_h\Big\|_q^q
 \le C\Big\|\sum_h c_h F_h\Big\|_q^q \qquad(c_h\ge0)
\end{equation}
for finite sums over leaves, with $c,C>0$ depending only on
$p$ and $T$. Indeed, put $f_\varepsilon=\sum_h\varepsilon_h
\sqrt{c_h}F_h$ for independent symmetric signs $\varepsilon_h$.
The scalar Khintchine inequality gives
$\E_\varepsilon\|f_\varepsilon\|_p^p
\asymp_p\int(\sum_h c_hF_h)^q$. In the target, first apply the
martingale square function inequality and then the Hilbert space
Khintchine inequality to the vectors $(\Delta_tTF_h)_t$ at
each point. We obtain
\[
 \begin{aligned}
 \E_\varepsilon\|Tf_\varepsilon\|_p^p
 &\asymp_p \int\E_\varepsilon
   \Big\|\sum_h\varepsilon_h\sqrt{c_h}(\Delta_tTF_h)_t\Big\|_2^p\\
 &\asymp_p\int\Big(\sum_h c_h\sum_t|\Delta_tTF_h|^2\Big)^q
 =\Big\|\sum_h c_hP_h\Big\|_q^q .
 \end{aligned}
\]
The same two bounds for $T$ apply to every isometrically included
$X_m$, so $c$ and $C$ are independent of $m$ and $r$.

Let $\mathcal K$ be the norm-closed convex cone in the product
of the two $L_q$ spaces generated by the pairs $(F_h,P_h)$ at
depth $N$. By norm continuity, every $(f,g)\in\mathcal K$ satisfies
$c\|f\|_q^q\le\|g\|_q^q\le C\|f\|_q^q$. Since $\mathcal K$ is convex and norm closed, it is weakly
closed. Passing to weak limits of pairs in $\mathcal K$ thus
preserves both estimates, including the lower bound.

Proceed backwards from $k=N-1$ to $0$. Suppose that the pairs at
level $k+1$ belong to $\mathcal K$ and fix $|h|=k$. For every
integer $x$ put $P_{h,x}=\sum_bP_{h,x,b}$. Then
\[
 (F_h,P_{h,x})=\sum_b(F_{h,x,b},P_{h,x,b})\in\mathcal K,\qquad
 0\le P_{h,x,b}\le P_{h,x},\quad \|P_{h,x}\|_q^q\le CB^{-k}.
\]
By reflexivity and a diagonal selection over all countably many
$(h,b)$ at this depth, there is an infinite set $M_{k+1}\subseteq\N$
along which all $P_{h,x,b}$ converge weakly as $x\to\infty$.
Set
\[
 P_h=\mathop{\rm w\!-\!lim}_{x\in M_{k+1},\,x\to\infty}P_{h,x}.
\]
Weak closedness gives $(F_h,P_h)\in\mathcal K$ and $P_h\in\mathcal C$.
This completes the induction. All pairs at each depth are defined
for every history. The sets $M_j$ restrict only the limiting
indices at step $j$. In the weak limits below, $x$ ranges over
$M_{k+1}$ and $y$ over $M_{k+2}$ when $|h|=k$. We keep the original
labels for all histories at a given step.

Fix $|h|=k\le N-2$ and put $W_{xya}=\sum_bP_{h,x,b,y,a}$.
For every finitely supported probability vector $\lambda$,
\begin{align}
 \|\mathop{\rm w\!-\!lim}_x P_{h,x,b}\|_q^q
      &\le C B^{-k-q},&
 \|\mathop{\rm w\!-\!lim}_y W_{xya}\|_q^q
      &\le C B^{-k-q},\label{mixupper}\\
 \Big\|\sum_x\lambda(x)W_{xya}\Big\|_q^q
      &\ge c B^{-k-1} \qquad(y\in\N,\ a\in[B]).
                    \label{mixlower}
\end{align}
Indeed, the label at step $k+2$ belongs to the other forest.
Its vertex depends on $h,y$ alone. Thus $G_{ya}=\sum_bF_{h,x,b,y,a}$
is the product of $F_h$ and the indicator of this label being $a$,
independently of the choice of $x$. Enumerate $M_{k+1}$ and
$M_{k+2}$ in increasing order as $(x_i)$ and $(y_i)$.
For each of these two sequences, the indicators of the new
label are independent Bernoulli variables of mean $1/B$ and are
independent of $F_h$. Their averages converge to $1/B$ in $L_2$
by the variance estimate $O(1/n)$, and hence in every finite
$L_q$ by uniform boundedness. Multiplication by the common
factor $F_h$ now gives
\[
 \frac1n\sum_{i=1}^n F_{h,x_i,b}\longrightarrow F_h/B,\qquad
 \frac1n\sum_{i=1}^n G_{y_i a}\longrightarrow F_h/B
 \qquad\text{in }L_q .
\]
Apply the upper estimate on $\mathcal K$ to the two averages
of pairs and use weak lower semicontinuity of the target norm.
This proves \eqref{mixupper}. For \eqref{mixlower}, note that
$(G_{ya},W_{xya})=\sum_b(F_{h,x,b,y,a},P_{h,x,b,y,a})$
belongs to $\mathcal K$ for every $x$. All these pairs have
the same first coordinate, so their convex combination gives
\[
 \Big(G_{ya},\sum_x\lambda(x)W_{xya}\Big)\in\mathcal K .
\]
The new label is independent of $F_h$, whence
$\|G_{ya}\|_q^q=B^{-1}\|F_h\|_q^q=B^{-k-1}$.
The lower estimate on $\mathcal K$ proves \eqref{mixlower}.

To compare \eqref{mixupper} and \eqref{mixlower}, we shall
choose two consecutive levels. At the first level we need the
pieces indexed by $b$ to have small overlap. At the next level
we need to control both the individual errors and their sum
for a common choice of $y$. We obtain these two estimates by
sampling first at individual nodes and then in groups of
siblings. This will allow us to discard all but the largest
piece with a bound independent of the number of children.
The conditional expectations in \eqref{smallmeans} will be
used to separate the paths according to their endpoints.

\Needspace{7\baselineskip}
\begin{lemma}\label{flat}
For the families constructed in
\eqref{poscones}--\eqref{mixlower}, let $r\in\N$, $B=2^r$ and,
for $m\ge r$, put
\[
 N=2m,\qquad \kappa=\frac{\min\{1,q-1\}}{q},\qquad
 \rho_N=N^{-\kappa},\qquad \epsilon_N=2B^{-(4-1/q)N}.
\]
For every $m\ge r$ one can choose a history $h$, two finitely
supported probability vectors $\lambda,\gamma$ on $\N$ and a
finite ancestor-closed set $F$ such that
\[
 k=|h|\le N-2,\qquad
 \max\{\|\lambda\|_\infty,\|\gamma\|_\infty\}\le N^{-1}.
\]
One can also choose a family $(D_x)_{x\in\supp\lambda}$ of
pairwise disjoint unions of complete subtrees starting immediately
outside $F$ so that the estimates below hold. The same law
$\gamma$ is used for every $x$ and $b$. For
$(x,y)\sim\lambda\otimes\gamma$ put
\[
 \begin{aligned}
 U_{xb}&=B^{k/q}P_{h,x,b},& V_{xbya}&=B^{k/q}P_{h,x,b,y,a},\\
 R_{xby}&=\sum_a V_{xbya},& H(z)&=\Big(\sum_b z_b\Big)^q-\sum_b z_b^q
                           \quad(z\in[0,\infty)^B).
 \end{aligned}
\]
For each $x$ and each point of the target probability space,
let $b_*$ be the least index at which $\max_b U_{xb}$ is attained.
This choice is measurable and independent of the choice of $y$.
Then, with constants independent of $r$ and $m$,
\begin{equation}\label{flatness}
 \begin{aligned}
 \E_x\int H((U_{xb})_b)+
 \Big(\E_{x,y}\sum_b\|R_{xby}-U_{xb}\|_q^q\Big)^{1/q}
 &\lesssim_{q,C} \rho_N,\\
 \Big(\E_{x,y}\Big\|\sum_b(R_{xby}-U_{xb})\Big\|_q^q\Big)^{1/q}
 &\lesssim_{q,C}\rho_N,\\
 \E_{x,y}\int\Big(\sum_{b\ne b_*}R_{xby}\Big)^q
 &\lesssim_{q,C}\rho_N .
 \end{aligned}
\end{equation}
Moreover, for every $(x,y)\in\supp\lambda\times\supp\gamma$
and $a,b\in[B]$,
\begin{equation}\label{smallmeans}
 \max\left\{\|\E_{D_x^c}U_{xb}\|_q,\
       \Big\|\E_F\sum_{b'=1}^B V_{xb'ya}\Big\|_q\right\}
 \le C^{1/q}/B+\epsilon_N .
\end{equation}
\end{lemma}
\begin{proof}
\emph{Step 1.} We first choose the supports of the probability vectors.
The choices at each depth will be made simultaneously for all
histories retained at the preceding depth.
Set $\eta=B^{-4N}$. We construct $\lambda_1,\ldots,\lambda_N$ in
this order. At step $j+1$, where $0\le j<N$, the finite set
\[
 \mathcal A_j=\prod_{i=1}^j(\supp\lambda_i\times[B]),
 \qquad \mathcal A_0=\{\varnothing\},
\]
is already determined. Start with the set $M_{j+1}$ from the
backward induction. If $j\le N-2$, apply Lemma~\ref{chainloc}
successively to $(P_{h,x,b})_{x,b}$ for the finitely many
$h\in\mathcal A_j$, each time passing to an infinite subset of
the previous set. The earlier disjoint families remain disjoint
on restriction. By \eqref{mixupper} we obtain a finite
ancestor-closed $S_h$ and disjoint subtree unions $D_{h,x}$ for
each $h$, with
\[
 \|\E_{D_{h,x}^c}P_{h,x,b}\|_q\le C^{1/q}B^{-j/q-1}+2\eta
       \qquad(h\in\mathcal A_j,\ b\in[B]).
\]
For $j=N-1$ this first selection is omitted.
If $j\ge1$, all sets $S_g$ from depth $j-1$ are already fixed.
The second weak limit in \eqref{mixupper} is taken along precisely
$M_{j+1}$ at this step. Each $\E_{S_g}$ has finite rank, hence sends
that weak convergence to norm convergence. Discarding a finite
initial segment therefore ensures, simultaneously,
\[
 \Big\|\E_{S_g}\sum_b P_{g,u,b,x,a}\Big\|_q
 \le C^{1/q}B^{-(j-1)/q-1}+\eta
 \quad(g\in\mathcal A_{j-1},\ u\in\supp\lambda_j,\ a\in[B]).
\]
In the finite product with the maximum norm the vector
$(P_{h,x})_{h\in\mathcal A_j}$ converges weakly to
$(P_h)_{h\in\mathcal A_j}$. By Mazur's lemma its limit is in the
norm closure of the convex hull of every tail. Choose a finite
convex combination within $\eta$ of the limit, pass beyond its
support and repeat until there are $N$ such combinations. The
average of their coefficient vectors is a probability vector
$\lambda_{j+1}$ on the retained indices satisfying
\begin{equation}\label{mazurdepth}
 \max_{h\in\mathcal A_j}
 \Big\|\sum_x\lambda_{j+1}(x)P_{h,x}-P_h\Big\|_q\le\eta,
 \qquad\|\lambda_{j+1}\|_\infty\le1/N .
\end{equation}
The first estimate follows from convexity of the norm. For the
second, each index occurs in at most one of the $N$ combinations,
so its coefficient in the average is at most $1/N$.

\emph{Step 2.} We use the same probability vectors in two
sampling procedures. In each procedure let $\mathcal P_j$ be
a deterministic partition of $\mathcal A_j$ for $0\le j<N$.
In the first procedure all cells are singletons. In the second
we keep the singleton at the root and, for $1\le j<N$, use
the cells
\[
 G(h,x)=\{(h,x,b):b\in[B]\},\qquad
 h\in\mathcal A_{j-1},\quad x\in\supp\lambda_j .
\]
For either procedure take mutually independent random variables
$X_{j,G}$, indexed by $j<N$ and $G\in\mathcal P_j$, independent
also of the target digits. Give $X_{j,G}$ law $\lambda_{j+1}$
and set $x_h=X_{j,G}$ for every $h\in G$.
Set $\mathcal H_0=\{\varnothing\}$ and
\[
 \mathcal H_{j+1}=\{(h,x_h,b):h\in\mathcal H_j,\ b\in[B]\},
 \qquad Z_j=\sum_{h\in\mathcal H_j}P_h .
\]
For every realization, $|\mathcal H_j|=B^j$ and
$\sum_{h\in\mathcal H_j}F_h=1$ by induction, since all children
of $h$ use the same $x_h$ and their indicators sum to $F_h$.
Thus $(1,Z_j)\in\mathcal K$ and $\|Z_j\|_q^q\le C$.

In either procedure a fixed $h=((x_i,b_i))_{i=1}^j\in\mathcal A_j$
is active precisely when the samples along its successive
prefixes equal $x_1,\ldots,x_j$. Each step uses a fresh sample
and retains all $B$ values of the digit. Hence
\[
 p_h:=\pr(h\in\mathcal H_j)=\prod_{i=1}^j\lambda_i(x_i),
 \qquad \sum_{h\in\mathcal A_j}p_h=\E|\mathcal H_j|=B^j .
\]
In particular, the two procedures assign the same probability
to each history. In the second procedure each cell is either
entirely active or entirely inactive.

Here $\|\cdot\|_q$ denotes the norm in
the target digits alone. We write $\|\cdot\|_{q,\times}$ for
the joint norm, so $\|Z_j\|_{q,\times}^q=\E\|Z_j\|_q^q\le C$,
where $\E$ averages the samples. Let $\mathcal G_j$ be generated
by the target digits and the choices $x_h$ with $|h|<j$.
For each active history put
$D_h=P_{h,x_h}-P_h$ and set $D_h=0$ for inactive histories.
Since $\mathcal H_j$ is $\mathcal G_j$-measurable and $x_h$
is independent of $\mathcal G_j$ for $|h|=j$, we have
\[
 \mu_h:=\E(D_h\mid\mathcal G_j)
 =\one_{\{h\in\mathcal H_j\}}
   \Big(\sum_x\lambda_{j+1}(x)P_{h,x}-P_h\Big).
\]
The target digits are part of $\mathcal G_j$, so this conditional
expectation averages only the new choice. For each fixed
realization of the earlier choices, the triangle inequality gives
\begin{equation}\label{driftflat}
 \Big\|\sum_{h\in\mathcal H_j}|\mu_h|\Big\|_q
 \le\sum_{h\in\mathcal H_j}\|\mu_h\|_q
 \byeq{mazurdepth}{\le} B^j\eta .
\end{equation}
The same bound holds in the joint norm after integration over
the past. Since $Z_{j+1}-Z_j=\sum_{h\in\mathcal H_j}D_h$, put
\[
 e_j=\sum_{h\in\mathcal H_j}\mu_h,\qquad
 \Delta_j=Z_{j+1}-Z_j-e_j .
\]
Then $\E(\Delta_j\mid\mathcal G_j)=0$ and $\Delta_j$ is
$\mathcal G_{j+1}$-measurable.
The martingale square function inequality yields
\[
 \Big\|\Big(\sum_{j<N}|\Delta_j|^2\Big)^{1/2}\Big\|_{q,\times}
 \lesssim_q\Big\|Z_N-Z_0-\sum_{j<N}e_j\Big\|_{q,\times}
 \le 2C^{1/q}+\sum_{j<N}B^j\eta .
\]
Pointwise,
$\sum_{j<N}|\Delta_j|^q\le
 N^{\max\{1-q/2,0\}}(\sum_{j<N}|\Delta_j|^2)^{q/2}$.
Since $\sum_{j<N}B^j\eta\le B^N\eta=B^{-3N}$, integration gives
\begin{equation}\label{diffdepth}
 N^{-1}\sum_{j<N}\|\Delta_j\|_{q,\times}^q
 =O_{q,C}(N^{-\min\{1,q/2\}}).
\end{equation}

\emph{Step 3.} We estimate the contributions of the cells of
$\mathcal P_j$. For $G\in\mathcal P_j$ put
\[
 Y_G=\sum_{h\in G}D_h,\qquad m_G=\sum_{h\in G}\mu_h,\qquad
 Y'_G=Y_G-m_G .
\]
Given $\mathcal G_j$, each $Y_G$ depends only on $X_{j,G}$.
Thus the $Y'_G$ are conditionally independent and centered,
and $\sum_G Y'_G=\Delta_j$. This argument requires independence
only between distinct cells. Resample once per cell at depth
$j$ to obtain a conditionally independent copy
$(\widehat Y'_G)_G$. Given $\mathcal G_j$ and the original
samples at depth $j$, this copy has mean zero. Jensen's
inequality for the $\ell_2$ norm gives the first bound below.
Conditionally on $\mathcal G_j$, the differences
$Y'_G-\widehat Y'_G$ are independent and symmetric. Multiplying
them by independent signs therefore preserves their joint law,
so Khintchine's inequality gives the second bound. We obtain
\[
 \begin{aligned}
 \Big\|\Big(\sum_G|Y'_G|^2\Big)^{1/2}\Big\|_{q,\times}
 &\le\Big\|\Big(\sum_G|Y'_G-\widehat Y'_G|^2\Big)^{1/2}
                                              \Big\|_{q,\times}\\
 &\lesssim_q\Big\|\sum_G(Y'_G-\widehat Y'_G)\Big\|_{q,\times}
 \le 2\|\Delta_j\|_{q,\times}.
 \end{aligned}
\]
The last bound follows by the triangle inequality. Set
\[
 S_j=\Big(\sum_G|Y_G|^2\Big)^{1/2},\qquad L_j=\sum_G|Y_G| .
\]
Since $\sum_G|m_G|\le\sum_h|\mu_h|$, adding back the means gives
\[
 \|S_j\|_{q,\times}
 \le\Big\|\Big(\sum_G|Y'_G|^2\Big)^{1/2}\Big\|_{q,\times}
      +\Big\|\sum_h|\mu_h|\Big\|_{q,\times}
 \byeq{driftflat}{\lesssim}_q\|\Delta_j\|_{q,\times}+B^j\eta .
\]
By positivity and the definition of $D_h$,
\[
 L_j\le\sum_{h\in\mathcal H_j}(P_h+P_{h,x_h})=Z_j+Z_{j+1},
 \qquad \|L_j\|_{q,\times}\le 2C^{1/q}.
\]
Let $\pr_\times$ denote the joint law of the samples and the
target digits and $\E_\times$ the corresponding expectation.
For the chosen procedure put
\[
 d_j=\E\sum_{G\in\mathcal P_j}\|Y_G\|_q^q
     =\E_\times\sum_{G\in\mathcal P_j}|Y_G|^q .
\]
Suppose first that $1<q<2$. For each realization of the samples
and the target digits, H\"older's inequality in $G$ with conjugate
exponents $1/(2-q)$ and $1/(q-1)$ gives
\[
 \begin{aligned}
 \sum_{G\in\mathcal P_j}|Y_G|^q
 &=\sum_{G\in\mathcal P_j}|Y_G|^{2-q}(|Y_G|^2)^{q-1}\\
 &\le\Big(\sum_{G\in\mathcal P_j}|Y_G|\Big)^{2-q}
     \Big(\sum_{G\in\mathcal P_j}|Y_G|^2\Big)^{q-1}
 =L_j^{2-q} S_j^{2(q-1)} .
 \end{aligned}
\]
We now integrate on the joint probability space and apply
H\"older's inequality with conjugate exponents $q/(2-q)$ and
$q/(2q-2)$. This yields
\[
 \begin{aligned}
 d_j&\le\E_\times\big(L_j^{2-q} S_j^{2(q-1)}\big)\\
 &\le(\E_\times L_j^q)^{(2-q)/q}
       (\E_\times S_j^q)^{2(q-1)/q}
 \le(2C^{1/q})^{2-q}\|S_j\|_{q,\times}^{2(q-1)} .
 \end{aligned}
\]
For $q\ge2$ the pointwise comparison of the $\ell_q$ and
$\ell_2$ norms gives instead
\[
 d_j\le \E_\times\Big(\sum_{G\in\mathcal P_j}|Y_G|^2\Big)^{q/2}
     =\|S_j\|_{q,\times}^q .
\]
We now keep track of the decay in $N$. Averaging the bound for
$S_j$ and using \eqref{diffdepth}, we obtain
\[
 \begin{aligned}
 A_N:=\frac1N\sum_{j<N}\|S_j\|_{q,\times}^q
 &\lesssim_q\frac1N\sum_{j<N}\|\Delta_j\|_{q,\times}^q
                       +(B^N\eta)^q\\
 &\byeq{diffdepth}{\lesssim}_{q,C} N^{-\min\{1,q/2\}},
 \end{aligned}
\]
since $B^N\eta=B^{-3N}\le 2^{-3N}$. If $1<q<2$, then
$\theta=2(q-1)/q\in(0,1)$. By concavity of $t\mapsto t^\theta$,
\[
 \begin{aligned}
 \frac1N\sum_{j<N}d_j
 &\le (2C^{1/q})^{2-q}\frac1N\sum_{j<N}
        \big(\|S_j\|_{q,\times}^q\big)^\theta\\
 &\le (2C^{1/q})^{2-q}A_N^\theta
 \lesssim_{q,C} (N^{-q/2})^{2(q-1)/q}=N^{-(q-1)} .
 \end{aligned}
\]
If $q\ge2$, the same average is at most $A_N\lesssim_{q,C}N^{-1}$.
In particular, in both cases
\begin{equation}\label{avgflat}
 \frac1N\sum_{j<N}d_j\lesssim_{q,C}N^{-q\kappa},\qquad
 \frac1N\sum_{j<N}d_j^{1/q}
 \le\Big(\frac1N\sum_{j<N}d_j\Big)^{1/q}
 \lesssim_{q,C}N^{-\kappa}.
\end{equation}

\emph{Step 4.} From now on write $d_j$ for the quantity in
\eqref{avgflat} obtained with singletons and $\widetilde d_j$
for the one obtained by grouping siblings. Both satisfy
\eqref{avgflat} with the same constants. We use the first
procedure to estimate the overlap. Set
\[
 \Phi_j=\E\sum_{h\in\mathcal H_j}\|P_h\|_q^q,\qquad
 \Psi_j=\E\sum_{h\in\mathcal H_j}\|P_{h,x_h}\|_q^q ,
\]
where $0\le j\le N$ for $\Phi_j$ and $0\le j<N$ for $\Psi_j$.
By positivity,
\[
 \Phi_j\le\E\|Z_j\|_q^q\le C,\qquad
 \Psi_j\le\E\|Z_{j+1}\|_q^q\le C .
\]
For $j<N$, extend both families by zero off the active histories.
More precisely, in the fixed space
$\mathcal X_j=L_q(\pr_\times;\ell_q(\mathcal A_j))$ consider
\[
 \begin{aligned}
 u_j&=\big(\one_{\{h\in\mathcal H_j\}}P_h\big)_{h\in\mathcal A_j},\\
 v_j&=\big(\one_{\{h\in\mathcal H_j\}}P_{h,x_h}\big)_{h\in\mathcal A_j}.
 \end{aligned}
\]
Then $v_j-u_j=(D_h)_{h\in\mathcal A_j}$, so that
\[
 \|u_j\|_{\mathcal X_j}^q=\Phi_j,\qquad
 \|v_j\|_{\mathcal X_j}^q=\Psi_j,\qquad
 \|v_j-u_j\|_{\mathcal X_j}^q=d_j .
\]
The reverse triangle inequality in $\mathcal X_j$ and the mean
value theorem for $t^q$ on $[0,C^{1/q}]$ give
\[
 |\Psi_j^{1/q}-\Phi_j^{1/q}|\le d_j^{1/q},\qquad
 |\Psi_j-\Phi_j|\le q C^{1-1/q}d_j^{1/q}.
\]
Since each active child has a unique active parent, we have
\[
 \Phi_{j+1}=\E\sum_{h\in\mathcal H_j}\sum_{b=1}^B
                    \|P_{h,x_h,b}\|_q^q .
\]
Recalling that $P_{h,x_h}=\sum_bP_{h,x_h,b}$, we obtain
\[
 \begin{aligned}
 o_j&:=\E\sum_{h\in\mathcal H_j}\int H((P_{h,x_h,b})_b)\\
    &=\Psi_j-\Phi_{j+1}
     =\Phi_j-\Phi_{j+1}+O_{q,C}(d_j^{1/q}).
 \end{aligned}
\]
Summing the identity $o_j=\Psi_j-\Phi_{j+1}$ and using $H\ge0$,
we obtain
\[
 \begin{aligned}
 0\le\frac1N\sum_{j<N}o_j
 &=\frac{\Phi_0-\Phi_N}{N}+\frac1N\sum_{j<N}(\Psi_j-\Phi_j)\\
 &\le\frac{C}{N}+\frac{q C^{1-1/q}}{N}\sum_{j<N}d_j^{1/q}
 \byeq{avgflat}{\lesssim}_{q,C}N^{-\kappa}.
 \end{aligned}
\]

\emph{Step 5.} We select a single history for all three
estimates in \eqref{flatness}. Fix $0\le k\le N-2$. In the
following definitions $x$ and $y$ have joint law
$\lambda_{k+1}\otimes\lambda_{k+2}$. For $h\in\mathcal A_k$ put
\[
 E_b(h,x,y)=\sum_a P_{h,x,b,y,a}-P_{h,x,b}
\]
and define
\[
 \begin{aligned}
 a(h)&=\E_x\int H((P_{h,x,b})_b),\\
 d(h)&=\E_{x,y}\sum_b\|E_b(h,x,y)\|_q^q,\\
 \widetilde d(h)&=\E_{x,y}\Big\|\sum_b E_b(h,x,y)\Big\|_q^q .
 \end{aligned}
\]
We claim that, with all sums over $\mathcal A_k$,
\[
 o_k=\sum_h p_h a(h),\qquad
 d_{k+1}=\sum_h p_h d(h),\qquad
 \widetilde d_{k+1}=\sum_h p_h\widetilde d(h).
\]
Indeed, in either procedure, conditional on $h\in\mathcal H_k$,
the sample $x_h$ has law $\lambda_{k+1}$. This proves the first
identity. Given also $x_h=x$, the active children of $h$ form
$G(h,x)$. In the first procedure their samples $y_b$ each have
law $\lambda_{k+2}$. Thus the conditional expectation of their
total contribution to $d_{k+1}$ is
\[
 \sum_b\E_{y_b}\|E_b(h,x,y_b)\|_q^q
 =\E_y\sum_b\|E_b(h,x,y)\|_q^q .
\]
This calculation uses only the marginal laws. For the norm of
the sum we use the second procedure. There the entire cell
$G(h,x)$ uses a single fresh sample $y$ of law $\lambda_{k+2}$,
so $Y_{G(h,x)}=\sum_b E_b(h,x,y)$. Its conditional contribution
is exactly $\E_y\|\sum_b E_b(h,x,y)\|_q^q$. Averaging in $x$
and using the common probabilities $p_h$ from Step 2 proves
the two remaining identities.

Put $w_N=\rho_N^{1-q}$ and
$L(k)=o_k+w_N(d_{k+1}+\widetilde d_{k+1})$. Since $N\ge2$,
Step 4 and \eqref{avgflat} give
\[
 \begin{aligned}
 \min_{0\le k\le N-2}L(k)
 &\le\frac1{N-1}\sum_{k=0}^{N-2}L(k)\\
 &\le\frac2N\sum_{j<N}\big(o_j+w_N(d_j+\widetilde d_j)\big)
 \lesssim_{q,C}\rho_N+w_N\rho_N^q=2\rho_N .
 \end{aligned}
\]
Choose a minimizing $k$ and put $\lambda=\lambda_{k+1}$,
$\gamma=\lambda_{k+2}$. Both satisfy \eqref{mazurdepth}.
By the three identities just proved,
\[
 L(k)=\sum_{h\in\mathcal A_k}\frac{p_h}{B^k}\,
 B^k\big[a(h)+w_N(d(h)+\widetilde d(h))\big].
\]
The weights $p_h/B^k$ sum to one. Choose $h$ with $p_h>0$ for
which the corresponding value is at most $L(k)$. By nonnegativity,
\[
 B^k a(h)\lesssim_{q,C}\rho_N,\qquad
 B^k\big(d(h)+\widetilde d(h)\big)
 \lesssim_{q,C}\rho_N/w_N=\rho_N^q .
\]
Since $H$ is homogeneous of degree $q$ and
$R_{xby}-U_{xb}=B^{k/q}E_b(h,x,y)$, these bounds give the
first two lines of \eqref{flatness}.

We next estimate the part of the sum away from the largest
coordinate. For fixed $x$ put $S=\sum_b U_{xb}$ and
$M=U_{xb_*}=\max_b U_{xb}$. Since
$\sum_b U_{xb}^q\le M^{q-1}S$, on $\{S>0\}$ we have
\[
 \begin{aligned}
 H((U_{xb})_b)
 &\ge S^q\big(1-(M/S)^{q-1}\big)\\
 &\ge \min\{1,q-1\}S^{q-1}(S-M)\\
 &\ge \min\{1,q-1\}(S-M)^q .
 \end{aligned}
\]
Indeed, $1-t^{q-1}\ge\min\{1,q-1\}(1-t)$ for $0\le t\le1$.
For $q\ge2$ this follows from $t^{q-1}\le t$, and for $1<q<2$
it follows from the tangent line to $t^{q-1}$ at $1$.
The last bound for $H$ also holds when $S=0$. In particular,
$\E_x\int(S-M)^q\lesssim_{q,C}\rho_N$.

For fixed $x,y$ write $e_b=R_{xby}-U_{xb}$. Pointwise,
\[
 \sum_{b\ne b_*}R_{xby}=S-M+\sum_b e_b-e_{b_*},
 \qquad |e_{b_*}|^q\le\sum_b|e_b|^q .
\]
Thus we may use the estimate for the full sum of the errors
and the individual estimates for the one selected coordinate.
By convexity and the first two lines of \eqref{flatness},
\[
 \begin{aligned}
 \E_{x,y}\int\Big(\sum_{b\ne b_*}R_{xby}\Big)^q
 &\le 3^{q-1}\Big(\E_x\int(S-M)^q
         +\E_{x,y}\Big\|\sum_b e_b\Big\|_q^q\\
 &\hspace{35mm}+\E_{x,y}\sum_b\|e_b\|_q^q\Big)\\
 &\lesssim_{q,C}\rho_N+\rho_N^q\le 2\rho_N .
 \end{aligned}
\]
This proves the last line of \eqref{flatness} uniformly in $B$.

For the same $h$ take $F=S_h$ and $D_x=D_{h,x}$. At step $k+1$
we imposed the first bound below before choosing $\lambda$.
At step $k+2$ the set $S_h$ was already fixed, so the second
bound was imposed for all $x\in\supp\lambda$ before choosing
$\gamma$. Thus, throughout $\supp\lambda\times\supp\gamma$,
\[
 \begin{aligned}
 \|\E_{D_x^c}U_{xb}\|_q
 &\le B^{k/q}(C^{1/q}B^{-k/q-1}+2\eta),\\
 \Big\|\E_F\sum_{b'=1}^B V_{xb'ya}\Big\|_q
 &\le B^{k/q}(C^{1/q}B^{-k/q-1}+\eta).
 \end{aligned}
\]
Both right-hand sides are bounded by
\[
 \frac{C^{1/q}}B+2B^{N/q}B^{-4N}
 =\frac{C^{1/q}}B+\epsilon_N ,
\]
which proves \eqref{smallmeans}.
\end{proof}

We now combine Lemma~\ref{flat} with the lower bound in
\eqref{mixlower}. For the history $h$ and weights $\lambda,\gamma$
given by the lemma, we multiply \eqref{mixlower} by $B^k$, sum
over $a$ and average over $y$ with respect to $\gamma$. The resulting
lower bound $c>0$ is independent of $B$ and $N$. We shall use
\eqref{flatness} and \eqref{smallmeans} to obtain an upper bound
that tends to zero as $m\to\infty$ with $r=m$.

\begin{proof}[Proof of Theorem~\ref{t4} for $2<p<\infty$]
By Section~\ref{sec:pathfunctions}, $X$ is a complemented
$\mathcal L_p$-subspace of $L_p$ and $X\not\simeq L_p$.
Suppose that $T:X\to R_p^\alpha$ is an isomorphic embedding
for some countable ordinal $\alpha$. We separate the paths that enter
$D_x$ from those that avoid it. For the former we use conditional
independence. For the latter we separate the contribution of
$b_*$ and use the last estimate in \eqref{flatness} for
the remaining indices.

Take $r=m$, $B=2^m$ and $N=2m$. Choose $h,\lambda,\gamma,F$
and $(D_x)$ as in Lemma~\ref{flat}. With $\rho_N$ and
$\epsilon_N$ as in the lemma, we have
\[
 B^{1/q}\epsilon_N
 =2B^{1/q-(4-1/q)N}\le 2^{2-3N}\lesssim_q\rho_N .
\]
Write $\|G\|_{q,\times}=(\E_{x,y}\|G\|_q^q)^{1/q}$ for the joint
norm. For $U_b=U_{xb}$ and $R_b=R_{xby}$ we have
\[
 D:=\Big(\sum_b\|R_b-U_b\|_{q,\times}^q\Big)^{1/q}
      \byeq{flatness}{\lesssim}_{q,C}\rho_N .
\]

For each $x,b,y,a$ on the chosen supports we decompose
\[
 V_{xbya}=A_{xbya}+C_{xbya},\qquad
 0\le A_{xbya}\in L_q(\mathcal F_{F\cup D_x}),\qquad
 0\le C_{xbya}\in L_q(\mathcal F_{D_x^c}).
\]
For a finite sum of path functions, assign a term to $A_{xbya}$
if its endpoint belongs to $D_x$, and to $C_{xbya}$ otherwise.
Indeed, a path ending in $D_x$ is contained in $F\cup D_x$,
whereas a path ending outside $D_x$ misses $D_x$ altogether.
For a sequence of finite sums converging in $L_q$ to $V_{xbya}$,
both parts are bounded in $L_q$ by positivity. By reflexivity
take a common weakly convergent subsequence for the two parts.
Their positive cones in the indicated closed subspaces are
weakly closed, and their limits sum to $V_{xbya}$. There are
only finitely many indices on the chosen supports.

By positivity and contractivity,
\[
 \Big\|\sum_a C_{xbya}\Big\|_q
 \le\|\E_{D_x^c}R_{xby}\|_q
 \le\|\E_{D_x^c}U_{xb}\|_q+\|R_{xby}-U_{xb}\|_q .
\]
Taking the joint norm and then the $\ell_q$ norm in $b$ gives
\[
 \begin{aligned}
 \Big(\E_{x,y}\sum_b\Big\|\sum_a C_{xbya}\Big\|_q^q\Big)^{1/q}
 &\byeq{smallmeans}{\le} B^{1/q}(C^{1/q}/B+\epsilon_N)+D\\
 &\le C^{1/q}B^{1/q-1}+O_{q,C}(\rho_N).
 \end{aligned}
\]
Raising this estimate to the $q$th power and using
$(s+t)^q\le 2^{q-1}(s^q+t^q)$ for $s,t\ge0$, we get
\[
 \E_{x,y}\sum_b\Big\|\sum_a C_{xbya}\Big\|_q^q
 \lesssim_{q,C} B^{1-q}+\rho_N^q .
\]

To reverse the order of summation, fix $x,y$ and a point of
the target space. Write $C_{ba}=C_{xbya}$ at this point.
The index $b_*$ in Lemma~\ref{flat} is the same for every $a$.
Separating this index and using positivity gives
\[
 \begin{aligned}
 \sum_a\Big(\sum_b C_{ba}\Big)^q
 &\le 2^{q-1}\Big\{\sum_a C_{b_*a}^q
            +\sum_a\Big(\sum_{b\ne b_*}C_{ba}\Big)^q\Big\}\\
 &\le 2^{q-1}\Big\{\sum_b\Big(\sum_a C_{ba}\Big)^q
            +\Big(\sum_{b\ne b_*}R_{xby}\Big)^q\Big\}.
 \end{aligned}
\]
Indeed, $\sum_a C_{b_*a}^q\le(\sum_a C_{b_*a})^q$, and for
the second term we use
\[
 \sum_a\Big(\sum_{b\ne b_*}C_{ba}\Big)^q
 \le\Big(\sum_{b\ne b_*}\sum_a C_{ba}\Big)^q
 \le\Big(\sum_{b\ne b_*}R_{xby}\Big)^q .
\]
Integrating the pointwise estimate, averaging over $x,y$ and
using $\rho_N^q\le\rho_N$, we obtain by Jensen's inequality in $x$
\begin{equation}\label{outsidebound}
 \begin{aligned}
 \E_y\sum_a\Big\|\sum_x\lambda(x)\sum_b C_{xbya}\Big\|_q^q
 &\le\E_{x,y}\sum_a\Big\|\sum_b C_{xbya}\Big\|_q^q\\
 &\byeq{flatness}{\lesssim}_{q,C}
       B^{1-q}+\rho_N .
 \end{aligned}
\end{equation}

Finally, fix $y,a$ and put $L_x=\sum_b A_{xbya}$, $s=\min\{q,2\}$.
The $L_x$ are conditionally independent given $\mathcal F_F$, with
\[
 \|L_x\|_q^q\le B^k\|W_{xya}\|_q^q\byeq{poscones}{\le} C/B,\qquad
 \|\E_F L_x\|_q\byeq{smallmeans}{\le} C^{1/q}/B+\epsilon_N .
\]
Indeed, $0\le L_x\le\sum_b V_{xbya}=B^{k/q}W_{xya}$ and
$(G_{ya},W_{xya})\in\mathcal K$ with $\|G_{ya}\|_q^q=B^{-k-1}$.
For the second bound use positivity of $\E_F$.
To estimate the centered part, resample the digits of each
$D_x$ independently to obtain copies $L'_x$ conditional on
$\mathcal F_F$. Given the original digits, the conditional mean
of $L'_x$ is $\E_F L_x$. Moreover, given $\mathcal F_F$, the
differences $L_x-L'_x$ are independent and symmetric, so their
joint law is invariant under independent sign changes.
Conditional Jensen followed by the Khintchine inequality gives
\[
 \begin{aligned}
 \Big\|\sum_x\lambda(x)(L_x-\E_F L_x)\Big\|_q
 &\le\Big\|\sum_x\lambda(x)(L_x-L'_x)\Big\|_q\\
 &\lesssim_q
 \Big\|\Big(\sum_x\lambda(x)^2|L_x-L'_x|^2\Big)^{1/2}\Big\|_q .
 \end{aligned}
\]
For $q\ge2$ apply Minkowski's inequality in $L_{q/2}$ to
the sum under the square root. For $1<q<2$ use subadditivity
of $t^{q/2}$. In either case the last norm is at most
\[
 \Big(\sum_x\lambda(x)^s\|L_x-L'_x\|_q^s\Big)^{1/s}
 \le 2(C/B)^{1/q}\|\lambda\|_s .
\]
Since $\sum_x\lambda(x)=1$ and $\|\lambda\|_\infty\le1/N$,
\[
 \|\lambda\|_s^s\le\|\lambda\|_\infty^{s-1}\le N^{1-s},
 \qquad \|\lambda\|_s\le N^{-(1-1/s)}\le\rho_N .
\]
Indeed, $1-1/s=(q-1)/q$ for $1<q<2$, while
$1-1/s=1/2\ge1/q$ for $q\ge2$. Adding back the conditional
means and retaining the factor $B^{-1/q}$, we obtain
\[
 \begin{aligned}
 \Big\|\sum_x\lambda(x)L_x\Big\|_q
 &\le\sum_x\lambda(x)\|\E_F L_x\|_q+O_{q,C}(B^{-1/q}\rho_N)\\
 &\byeq{smallmeans}{\le} C^{1/q}/B+\epsilon_N
                        +O_{q,C}(B^{-1/q}\rho_N).
 \end{aligned}
\]
This estimate is uniform in $y\in\supp\gamma$ and $a\in[B]$.
Taking the $\ell_q$ norm in $a$ and the $L_q$ norm in $y$ thus
multiplies the right side by $B^{1/q}$. Since
$B^{1/q}\epsilon_N\lesssim_q\rho_N$, we get
\[
 \Big(\E_y\sum_a\Big\|\sum_x\lambda(x)\sum_b A_{xbya}\Big\|_q^q
       \Big)^{1/q}
 \le C^{1/q}B^{1/q-1}+O_{q,C}(\rho_N).
\]
Taking $q$th powers as above gives
\begin{equation}\label{insidebound}
 \E_y\sum_a\Big\|\sum_x\lambda(x)\sum_b A_{xbya}\Big\|_q^q
 \lesssim_{q,C} B^{1-q}+\rho_N^q .
\end{equation}
For the lower estimate, fix $a,y$. The normalization gives
\[
 \Big\|\sum_x\lambda(x)\sum_b V_{xbya}\Big\|_q^q
 =B^k\Big\|\sum_x\lambda(x)W_{xya}\Big\|_q^q
 \byeq{mixlower}{\ge}B^k cB^{-k-1}=\frac cB .
\]
We sum over the $B$ values of $a$ and average over $y$ to
obtain the lower bound $c$. For the upper bound, we apply
$(s+t)^q\le2^{q-1}(s^q+t^q)$ to the two parts of the
decomposition. By \eqref{outsidebound} and \eqref{insidebound},
\begin{equation}\label{flatcost}
 \begin{aligned}
 c&\le \E_y\sum_a\Big\|\sum_x\lambda(x)\sum_b V_{xbya}\Big\|_q^q\\
  &\lesssim_{q,C} B^{1-q}+\rho_N .
 \end{aligned}
\end{equation}
Since the constants $c,C$ in \eqref{poscones} are independent
of $m$ and $\kappa>0$, this gives the contradiction
\[
 0<c\byeq{flatcost}{\lesssim}_{q,C}
 2^{-m(q-1)}+(2m)^{-\kappa}\longrightarrow0
 \qquad(m\to\infty).\qedhere
\]
\end{proof}

\section{An Orlicz space counterexample to the direct sum problem}\label{s8}

In Sections~\ref{s4} and~\ref{big4} we constructed spaces that
do not embed into any $R_p^\alpha$ with $\alpha<\omega_1$.
We now fix the domain $L_p$ and ask whether
an embedding into a direct sum forces an embedding into one of
the summands. To prove Theorem~\ref{t8} we construct two Young
functions $M_+,M_-$ with $M_+(t)+M_-(t)=t^p$. This identity
gives the diagonal embedding into the direct sum. To exclude
embeddings into the individual summands, we make the derivatives
of $M_+$ and $M_-$ alternately small relative to $pt^{p-1}$
on successive intervals of the logarithmic scale.

Fix $1<p<\infty$, $p\ne2$, and put
\[
 0<d<\min\{p-1,|p-2|\},\qquad l=p-d,\qquad u=p+d .
\]
Choose integers $n_k\ge1$ such that $s_k=n_k(\log 2)/p$ satisfies
\[
 s_1\ge1/d,\qquad s_{k+1}-2s_k\ge(2k+1)\max\{s_k,1/d\}.
\]
Define $b$ by linear interpolation between the prescribed intervals
\[
 b(s)=
 \begin{cases}
 0,&s\le0,\\
 (-1)^k k,&s_k\le s\le2s_k\quad(k\ge1).
 \end{cases}
\]
For $\sigma\in\{-1,1\}$ set
\[
 w_\sigma(s)=\frac{1}{1+\exp(-\sigma b(s))},\qquad
 M_\sigma(t)=p\int_0^t v^{p-1}w_\sigma(\log v)\,dv\quad(t\ge0).
\]
The initial slope of $b$ has modulus $1/s_1\le d$. On the gap
$[2s_k,s_{k+1}]$ the modulus is
$(2k+1)/(s_{k+1}-2s_k)\le\min\{d,1/s_k\}$.
Write $M=M_\sigma$ and $w=w_\sigma$. The derivative $M'$ is locally
absolutely continuous on $(0,\infty)$. Almost everywhere,
\[
 |(\log w)'|\le |b'|\le d
 \quad\Longrightarrow\quad
 l-1\le \frac{tM''(t)}{M'(t)}\le u-1 .
\]
Hence $M$ is a Young function, $t\mapsto M(t^{1/l})$ is convex
and $t\mapsto M(t^{1/u})$ is concave. In particular,
\begin{equation}\label{growthM}
 \min\{c^l,c^u\}M(t)\le M(ct)\le\max\{c^l,c^u\}M(t)
                         \qquad(c,t>0).
\end{equation}
For $f\in L_M[0,1]$ write
\[
 \rho_M(f)=\int_0^1 M(|f|),\qquad
 \|f\|_M=\inf\{\lambda>0:\rho_M(f/\lambda)\le1\}.
\]
For $0\ne f\in L_M$, the function $a\mapsto\rho_M(f/a)$ is
finite, strictly decreasing and continuous on $(0,\infty)$.
Indeed, finiteness at one scale and \eqref{growthM} give an
integrable majorant on each compact interval of scales.
The limits at zero and infinity are $\infty$ and zero, respectively,
so $\rho_M(f/\|f\|_M)=1$. The same growth bounds and truncation
give density of bounded simple functions, hence $L_M$
is separable. To estimate the diagonal map put
$a=\max\{\|f\|_{M_+},\|f\|_{M_-}\}$ for $0\ne f\in L_p$.
Since $M_+(t)+M_-(t)=t^p$, we have
\[
 a^{-p}\|f\|_p^p=\rho_{M_+}(f/a)+\rho_{M_-}(f/a)\le2 .
\]
Conversely, $M_\pm(t)\le t^p$ gives $a\le\|f\|_p$. Thus
\begin{equation}\label{orliczdiag}
 2^{-1/p}\|f\|_p\le\max\{\|f\|_{M_+},\|f\|_{M_-}\}
                         \le\|f\|_p\qquad(f\in\Lp).
\end{equation}

Put $t_k=e^{s_k}=2^{n_k/p}$ and
$K_i=\{k\ge1:\sigma(-1)^k=2i-1\}$ for $i=0,1$.
For fixed $v\ge0$, $s_k+v$ eventually lies in the $k$th plateau.
For fixed $v<0$ it eventually lies in the preceding gap, where
$|b'|\le1/s_{k-1}$. Hence $b(s_k+v)-b(s_k)\to0$ and
$w(s_k+v)\to i$ along $K_i$. Since $0\le w\le1$, dominated
convergence gives
\begin{equation}\label{peaks}
 t_k^{-p}M(t_k z)=p\int_0^z y^{p-1}w(s_k+\log y)\,dy
    \ \longrightarrow\ i z^p\qquad(k\in K_i,\ z\ge0).
\end{equation}
For $k\in K_0$,
\[
 \frac{w(s_k+v)}{w(v)}\le
 \begin{cases}
 2,&v<0,\\
 1,&0\le v\le s_k,\\
 \exp\big(s_k\|(\log w)'\|_{L_\infty[s_k,\infty)}\big),&v\ge s_k .
 \end{cases}
\]
Indeed $w(v)=1/2$ for $v<0$, $w(s_k)=\min_{[0,2s_k]}w$, and
$|b'|\le1/s_k$ on $[s_k,\infty)$ almost everywhere. Thus
\begin{equation}\label{dominateM}
               t_k^{-p}M(t_k z)\le e M(z)\qquad(k\in K_0,\ z\ge0).
\end{equation}

For $p>2$ a theorem of Hern\'andez and Kalton
\cite[Corollary~7.6]{HK} gives a restriction on possible targets.
If $Y$ is a $p$-convex rearrangement-invariant space on $[0,1]$
with nontrivial concavity, then $\Lp\hookrightarrow Y$ implies
$Y=\Lp$ up to equivalence of norms. Neither of our summands is
$p$-convex. Indeed, for $k\in K_0$ and $I_k\in\D_{n_k}$,
\eqref{peaks} and \eqref{growthM} give
\[
 \rho_M(t_k\one_{I_k})=t_k^{-p}M(t_k)\to0,\qquad
 \Big(\sum_{A\in\D_{n_k}}\|\one_A\|_M^p\Big)^{1/p}
      =t_k\|\one_{I_k}\|_M\to0 ,
\]
whereas $\|(\sum_{A\in\D_{n_k}}\one_A^p)^{1/p}\|_M=\|\one\|_M>0$.
To exclude an embedding for either range of $p$, we need a
lower bound that survives taking convex combinations of dyadic
square functions. The next lemma gives this bound uniformly in
the interval and in the levels used in the combination.

\begin{lemma}\label{orlsquare}
Let $T:\Lp\hookrightarrow L_M$ and, for $A\in\D_m$, set
\[
 q_A^n=\sum_{\substack{I\in\D_n\\ I\subseteq A}}|T\one_I|^2
       \quad(n\ge m),\qquad
 \mathcal Q_A=\operatorname{conv}\{q_A^n:n\ge m\}.
\]
There exist $0<c\le C<\infty$, independent of $m,A,z_A$, such that
\begin{equation}\label{mod}
 c\le\rho_M\big(|A|^{-1/p}\sqrt{z_A}\big)\le C
 \qquad(m\ge0,\ A\in\D_m,\ z_A\in\mathcal Q_A).
\end{equation}
\end{lemma}
\begin{proof}
Write $z_A=\sum_{n=m}^N\theta_n q_A^n$ with $\theta_n\ge0$,
$\sum_n\theta_n=1$. For independent signs $\varepsilon_{n,I}$ let
\[
 g=|A|^{-1/p}\sum_{n=m}^N\sqrt{\theta_n}
               \sum_{\substack{I\in\D_n\\I\subseteq A}}\varepsilon_{n,I}\one_I .
\]
Then
\[
 \E|g|^2=|A|^{-2/p}\one_A,\qquad
 \E|Tg|^2=|A|^{-2/p}z_A .
\]
The Khintchine and Cauchy--Schwarz inequalities give
\[
 \E\|g\|_p^p\asymp_p1,\qquad
 \E\|g\|_p^{2p}\le |A|\int_A\E|g|^{2p}\lesssim_p1 .
\]
Put $W=\|g\|_p^p$. By the Paley--Zygmund inequality,
\[
 \pr(W\ge\tfrac12\E W)\ge\frac{(\E W)^2}{4\E W^2}
 \gtrsim_p 1 .
\]
Hence $\pr(\|g\|_p\ge c_0)\ge c_0$ for some $c_0>0$ independent
of $A$ and the coefficients. Put $a=\|Tg\|_M$. If $a>0$,
then $\rho_M(Tg/a)=1$. Thus \eqref{growthM} yields
\[
 \min\{a^l,a^u\}\le\rho_M(Tg)\le\max\{a^l,a^u\}.
\]
These inequalities also hold for $a=0$. Choose $c_T,C_T>0$
with $c_T\|g\|_p\le a\le C_T\|g\|_p$ and set $b=c_Tc_0$.
Since $0<l<u<2p$, we obtain
\[
 \begin{aligned}
 \E\rho_M(Tg)&\ge\pr(a\ge b)\min\{b^l,b^u\}
                \ge c_0\min\{b^l,b^u\}>0,\\
 \E\rho_M(Tg)&\le1+\E a^{2p}
                \le1+C_T^{2p}\E\|g\|_p^{2p}\lesssim_{p,T}1 .
 \end{aligned}
\]

For a scalar Rademacher sum $Z$ with $\E|Z|^2=v^2>0$, we have
\[
 M(v/2)\pr(|Z|\ge v/2)\le \E M(|Z|)
 \le M(v)\E\max\{(|Z|/v)^l,(|Z|/v)^u\}.
\]
The Paley--Zygmund and Khintchine inequalities, together with
\eqref{growthM}, show that both outer terms are comparable to
$M(v)$. If $v=0$, then $Z=0$ almost surely and the same
comparison holds trivially. Applying this pointwise to $Tg$ gives
\[
 1\asymp\E\rho_M(Tg)\asymp
 \int_0^1 M\big((\E|Tg|^2)^{1/2}\big)
 =\rho_M\big(|A|^{-1/p}\sqrt{z_A}\big).
 \qedhere
\]
\end{proof}

The diagonal embedding is now in place. To exclude an embedding
into either summand, we test the uniform bounds of
Lemma~\ref{orlsquare} on the intervals where $M(t)/t^p$ is small.
The two ranges of $p$ require different ways of passing from
square functions to these scalar estimates.

\begin{proof}[Proof of Theorem~\ref{t8}]
Let $U=L_{M_+}$ and $V=L_{M_-}$. By \eqref{orliczdiag}, the map
$Jf=(f,f)$ satisfies
\[
 2^{-1/p}\|f\|_p\le\|Jf\|_{U\oplus_\infty V}\le\|f\|_p
 \qquad(f\in L_p).
\]
Fix $\sigma\in\{-1,1\}$ and write $M=M_\sigma$. Suppose, to the
contrary, that there exists an embedding $T:L_p\hookrightarrow L_M$.
Let $F(x)=M(\sqrt{x})$ for $x\ge0$. We shall use the uniform
lower bound in Lemma~\ref{orlsquare} in both cases.

First suppose $p>2$. Then $1<l/2<u/2<\infty$. The function $F$ is
convex and superadditive, and $L_F$ is reflexive by \eqref{growthM}
and the Orlicz space reflexivity criterion \cite{KR}.
Indeed, choose $c>1$ with $c^{l/2}\ge2c$. The complementary
function $F^*$ and $F$ satisfy the doubling estimates
\[
 \begin{aligned}
 F(2x)&\byeq{growthM}{\le}2^{u/2}F(x),\\
 F^*(2t)&=\sup_{y\ge0}\{2cty-F(cy)\}\\
 &\le\sup_{y\ge0}\{2cty-c^{l/2}F(y)\}\le 2c F^*(t).
 \end{aligned}
\]

By \eqref{mod}, $\sup_n\|q_{[0,1)}^n\|_F<\infty$.
Take a weakly convergent subsequence with limit $z$. Applying
Mazur's lemma to successive tails of this subsequence gives
finite convex combinations
\[
 z_j=\sum_{n\ge j}\theta_{jn}q_{[0,1)}^n\longrightarrow z
     \quad\text{in }L_F,\qquad z\ge0.
\]
For $j\ge m$ write
\[
 z_{j,A}=\sum_{n\ge j}\theta_{jn}q_A^n\in\mathcal Q_A,\qquad
 z_j=\sum_{A\in\D_m}z_{j,A}.
\]
By \eqref{mod} and superadditivity,
\[
 c\byeq{mod}{\le} 2^{-m}\sum_{A\in\D_m}\int F(2^{2m/p}z_{j,A})
      \le 2^{-m}\int F(2^{2m/p}z_j).
\]
Fix $a>0$ and set $b_j=\|z_j-z\|_F$. For $0<2ab_j\le1$,
the growth estimate gives
\[
 \int F(2a|z_j-z|)
 \byeq{growthM}{\le}
 (2ab_j)^{l/2}\int F(|z_j-z|/b_j)
 \le (2ab_j)^{l/2}\longrightarrow0 .
\]
The integral vanishes if $b_j=0$. Since $F(2az)\in L_1$ by
doubling, convexity gives the uniformly integrable majorants
\[
 0\le F(az_j)\le\tfrac12 F(2az)+\tfrac12 F(2a|z_j-z|).
\]
For every $\varepsilon>0$,
\[
 \pr(|z_j-z|>\varepsilon)
 \le\frac{\int F(2a|z_j-z|)}{F(2a\varepsilon)}\longrightarrow0 .
\]
By continuity, $F(az_j)\to F(az)$ in measure. Vitali's theorem
therefore gives $\|F(az_j)-F(az)\|_1\to0$.
First let $j\to\infty$ with $m$ fixed. We obtain
\[
 c\le 2^{-m}\int F(2^{2m/p}z)
    =2^{-m}\int M(2^{m/p}\sqrt z).
\]
The same limit $z$ works for every $m$, since the convex
combinations were chosen for the whole interval before fixing
$m$. We may therefore take $m=n_k$ with $k\in K_0$.
By \eqref{dominateM}, the integrands below are dominated by
$eM(\sqrt z)=eF(z)\in L_1$. Thus \eqref{peaks} and the dominated
convergence theorem give
\[
 0<c\le\lim_{k\to\infty,\,k\in K_0}
 \int t_k^{-p}M(t_k\sqrt z)\byeq{peaks}{=}0 ,
\]
a contradiction.

Suppose now that $1<p<2$. Since $u<2$, $F$ is concave and
subadditive. We shall choose the convex combinations
simultaneously for all dyadic intervals so that their limits
are additive on dyadic children.

Enumerate the dyadic intervals as $(A_i)_{i\ge1}$, taking
$q_A^n=0$ if $A\in\D_m$ and $n<m$. Set
\[
 \mathcal C_j=\operatorname{conv}\{(q_{A_i}^n)_i:n\ge j\},\quad
 \Phi(x)=\sum_{i\ge1}2^{-i}\int e^{-x_i},\quad
 a_j=\inf_{x\in\mathcal C_j}\Phi(x).
\]
Choose $x^j\in\mathcal C_j$ with $\Phi(x^j)\le a_j+1/j$.
Since $\mathcal C_k\subseteq\mathcal C_j$ for $j\le k$, the
midpoint $(x^j+x^k)/2$ belongs to $\mathcal C_j$. Thus
$\Phi((x^j+x^k)/2)\ge a_j$. As $a_j\uparrow a\le1$, we obtain
for $j\le k$
\[
 \begin{aligned}
 0&\le \frac12\sum_i2^{-i}\int
             \big(e^{-x_i^j/2}-e^{-x_i^k/2}\big)^2\\
  &=\frac{\Phi(x^j)+\Phi(x^k)}2-\Phi\Big(\frac{x^j+x^k}2\Big)
    \le\frac{a_k-a_j}2+\frac1j .
 \end{aligned}
\]
In particular, for each fixed $i$ the sequence
$(e^{-x_i^j/2})_j$ is Cauchy in $L_2$. Once $j$ reaches the
level of $A_i$, we have $x_i^j\in\mathcal Q_{A_i}$, so
\eqref{mod} gives
\[
 \pr(x_i^j>H)\le C/M(|A_i|^{-1/p}\sqrt H)\longrightarrow0
 \qquad(H\to\infty)
\]
uniformly in that tail. To pass back to $x_i^j$, fix
$\varepsilon>0$. On $[0,H]$ we have
$|x-y|\le2e^{H/2}|e^{-x/2}-e^{-y/2}|$. Hence
\[
 \begin{aligned}
 \pr(|x_i^j-x_i^k|>\varepsilon)
 &\le \pr(x_i^j>H)+\pr(x_i^k>H)\\
 &\quad+4e^H\varepsilon^{-2}
     \|e^{-x_i^j/2}-e^{-x_i^k/2}\|_2^2 .
 \end{aligned}
\]
First choose $H$ so that the two tail probabilities are uniformly
small, and then let $j,k\to\infty$ with $H$ fixed. Thus
$(x_i^j)_j$ is Cauchy in measure. Since there are countably many
coordinates, a diagonal subsequence satisfies
\[
 x_i^{j_k}\longrightarrow z_{A_i}\quad\text{for every }i
 \quad\text{on a common set of full measure}.
\]
Write $A^\ell$ and $A^r$ for the two dyadic children of $A$.
For $n$ strictly larger than the level of $A$ we have
$q_A^n=q_{A^\ell}^n+q_{A^r}^n$. Each convex combination uses
the same coefficients in all coordinates, so this identity holds
for every sufficiently late member of the subsequence. Passing
to the limit gives
\[
 z_A=z_{A^\ell}+z_{A^r}\quad\text{almost everywhere for every }A.
\]

Next, fix $A$ and put $G_A(y)=M(|A|^{-1/p}\sqrt y)$.
If $\{G_A(y):y\in\mathcal Q_A\}$ were not uniformly integrable,
the disjoint-set selection in Section~\ref{s4} would give
$y_h\in\mathcal Q_A$ and pairwise disjoint $E_h$ with
$\inf_h\int_{E_h}G_A(y_h)\ge\nu>0$. By \eqref{growthM} and \eqref{mod},
\[
 C\byeq{mod}{\ge}\int G_A\Big(N^{-1}\sum_{h=1}^N y_h\Big)
 \byeq{growthM}{\ge} N^{-u/2}\sum_{h=1}^N\int_{E_h}G_A(y_h)
 \ge \nu N^{1-u/2}\longrightarrow\infty .
\]
For $A=A_i$ we have $x_i^{j_k}\in\mathcal Q_A$ for all
sufficiently large $k$. Continuity and Vitali's theorem give
\[
 G_A(x_i^{j_k})\longrightarrow G_A(z_A)\quad\text{in }L_1,
 \qquad
 c\le\int G_A(z_A)=\lim_k\int G_A(x_i^{j_k})\le C .
\]
The constants $c,C$ are those of \eqref{mod}, although the
uniform integrability argument was made separately for each $A$.

Finally, let $\widetilde M(t)=t^p-M(t)$ and $t=2^{n/p}$. Put
\[
 P_n=\sum_{A\in\D_n}z_A^{p/2}\uparrow P,\qquad
 S_n=t^{-p}\sum_{A\in\D_n} M(t\sqrt{z_A}),\qquad
 c\le\int S_n\le C .
\]
Writing $A^\ell,A^r$ for the two children of $A$, we have
\[
 \begin{aligned}
 P_n&=\sum_{A\in\D_n}(z_{A^\ell}+z_{A^r})^{p/2}
       \le P_{n+1},\\
 \int S_n&=2^{-n}\sum_{A\in\D_n}\int G_A(z_A)\in[c,C].
 \end{aligned}
\]
Since $\widetilde M$ is
the function corresponding to the opposite sign, both
$M(\sqrt{\cdot})$ and $\widetilde M(\sqrt{\cdot})$ are
subadditive. For $A\in\D_m$ and $n\ge m$, the identity
$z_A=\sum_{I\in\D_n,\,I\subseteq A}z_I$ gives
\[
 M(t\sqrt{z_A})\le\sum_{\substack{I\in\D_n\\ I\subseteq A}}
 M(t\sqrt{z_I}).
\]
Apply the same inequality to $\widetilde M$ and use
$t^{-p}\widetilde M(t\sqrt{z_I})=z_I^{p/2}-t^{-p}M(t\sqrt{z_I})$.
Summing both estimates over $A$ yields
\[
 S_n\ge t^{-p}\sum_{A\in\D_m}M(t\sqrt{z_A}),\qquad
 P_n-S_n\ge t^{-p}\sum_{A\in\D_m}\widetilde M(t\sqrt{z_A}).
\]
Fix $m$. First let $n=n_k$ with $k\in K_1$. By \eqref{peaks},
the right-hand side of the first inequality converges pointwise
to $\sum_{A\in\D_m}z_A^{p/2}=P_m$. Fatou's lemma gives
\[
 \int P_m\le\liminf_{\substack{k\to\infty\\k\in K_1}}\int S_{n_k}
 \le C.
\]
Since $P_m\uparrow P$, the monotone convergence theorem yields
$\int P=\lim_m\int P_m\le C$.
In particular $P_n$ and $P$ are integrable. For fixed $m$ and
$k\in K_0$ the second right-hand side at $n=n_k$ converges
pointwise to $P_m$, since the opposite sign is on its high
plateau. Using $0\le S_n\le P_n\le P$ and applying Fatou's
lemma to this second inequality yields
\[
 \int P_m\le\liminf_{\substack{k\to\infty\\k\in K_0}}
                \int(P_{n_k}-S_{n_k})\le\int P-c .
\]
Letting $m\to\infty$ yields $\int P\le\int P-c$, a contradiction.

Applying the argument to both signs and using separability, we
obtain from \cite{BRS}
\[
 \begin{aligned}
 L_p\not\hookrightarrow U,\quad L_p\not\hookrightarrow V
 &\ \Longrightarrow\ \max\{h_p(U),h_p(V)\}<\omega_1,\\
 L_p\hookrightarrow U\oplus_\infty V
 &\ \Longrightarrow\ h_p(U\oplus_\infty V)=\omega_1 .
 \end{aligned}
\]
The assertion about $f$ follows since its values are countable
ordinals.
\end{proof}

We finish by explaining why no copy of $L_p$ in the direct sum
of Theorem~\ref{t8} can be complemented. Let $U,V$ be Banach
spaces and suppose that $J:\Lp\to U\oplus V$ has a bounded left
inverse $Q$. Write $Jf=(J_Uf,J_Vf)$ and
$Q(u,v)=Q_Uu+Q_Vv$. Then
\[
 \Id_{\Lp}=QJ=Q_UJ_U+Q_VJ_V .
\]
By the ideal property recalled in \cite{DJS},
\[
 \mathcal I=\{A\in\B(L_p):\Id_{L_p}\text{ does not factor through }A\}
\]
is a proper ideal. Since $\Id_{L_p}\notin\mathcal I$, the two
terms cannot both belong to $\mathcal I$. If $Q_UJ_U\notin\mathcal I$,
there are $S,T\in\B(L_p)$ with
\[
 (SQ_U)(J_UT)=S(Q_UJ_U)T=\Id_{L_p},
\]
so $J_UT$ has a bounded left inverse. The other case is symmetric.
Thus
\[
 \Lp\comp U\oplus V
 \quad\Longrightarrow\quad \Lp\comp U\ \text{or}\ \Lp\comp V .
\]
For the spaces in Theorem~\ref{t8}, neither summand contains
even an isomorphic copy of $\Lp$. The implication above therefore
rules out every complemented copy of $\Lp$ in their direct sum.

More generally, suppose that a Banach space $Z$ has the primary
factorization property
\[
 \forall T\in\B(Z)\qquad
 \Id_Z\ \text{factors through }T\ \text{or}\ \Id_Z-T .
\]
Taking $T=Q_UJ_U$ whenever $\Id_Z=Q_UJ_U+Q_VJ_V$ gives
\[
 Z\comp U\oplus V\quad\Longrightarrow\quad
 Z\comp U\ \text{or}\ Z\comp V .
\]
Over the reals, Konstantos and Motakis \cite{KM} proved the primary
factorization property for $R_p^\omega$, $1<p<\infty$. For a restricted class
of operators, Lechner, Motakis, M\"uller and Schlumprecht
\cite[Theorem~2.3]{LMMS} proved that $\Id_Z$ factors through $T$
or $\Id_Z-T$ whenever $T$ is a bounded real Haar multiplier on
$Z=L_1(L_r)$ or $L_r(L_1)$, $1\le r<\infty$.

\begin{remark}\label{sumend}
In \cite[Problem~8]{BRS}, the authors also ask about
ordinal bounds for $p=2$ and $p=\infty$. For separable real spaces
the existence of a bound follows from Dodos's sum theorem
\cite[Theorem~8.1]{BCFW}. We give the comparison of indices to
make this application precise. Use the Haar basis in $L_2$ or in
$C(\{0,1\}^{\N})$, respectively, ordered by levels and with the
constant first. For $p=\infty$ we use the Cantor space model of
\cite[p.~207]{BRS}, with the sup norm on dyadic step functions.
The qualitative sum property for these two spaces, recalled in
\cite[p.~227]{BRS}, is precisely property~(S) required in
\cite[Theorem~8.1]{BCFW}.

Write $I_e$ for the Bourgain index using all initial segments of
this basis, and $h$ for the index using the dyadic lengths $2^m$.
For spaces omitting the corresponding basis space,
\[
                    h(X)\le I_e(X)\le\omega\,(h(X)+1).
\]
Indeed, the lower inequality follows by restricting the order to
dyadic lengths. At fixed equivalence constant $K$, normalize
the entire tree by the same scalar. For instance, bounds
$K^{-1}$ and $K$ become $K^{-2}$ and $1$ upon division by $K$,
and all restrictions are preserved. Assign a nonempty node
$T$ of length $2^m\le n<2^{m+1}$ the ordinal
\[
            \omega\,\mathrm{rank}(T|_{D_m})+(2^{m+1}-n),
\]
where the rank is taken in the dyadic tree. It decreases strictly
under extension, including when $m$ increases. This proves the
upper estimate, allowing for an empty root. Thus if $\psi$ is
the bound of Dodos, one may take
\[
 f(\xi,\zeta)=\sup\{\psi(\gamma,\nu)+1:
   1\le\gamma\le\omega(\xi+1),\ 1\le\nu\le\omega(\zeta+1)\}.
\]
This supremum is countable for countable $\xi,\zeta$. Zero
summands may be omitted, enlarging $f$ by $\max\{\xi,\zeta\}$ if
needed.
\end{remark}

\appendix
\section{Factorization and separation of the window spaces}\label{sec:model}

We return to the spaces $Y_q(A)$ of Section~\ref{s6}. To finish
the proof of Theorem~\ref{t6} it remains to establish the two
equivalences in \eqref{orderentry}. We prove them in
Corollary~\ref{order} for the graphs with one copy of each
vertex.

Suppose that a level is missing from the target space.
Lemma~\ref{loc} localizes the diagonal of a factorization
through that space, and Lemma~\ref{ram} controls the number
of overlapping tuples. Together they give a lower bound for
the factorization constant that grows with the missing level
(Proposition~\ref{quant}). This rules out a complemented
embedding whenever infinitely many levels are missing.

\subsection{The graph model and its coordinate projections}
Throughout this appendix, $p$ denotes the larger exponent $q$
of Section~\ref{s6}. Thus
\[
  2<p<\infty,\qquad \frac1r=\frac12-\frac1p,\qquad
  A=^*B\ \Longleftrightarrow\ |A\triangle B|<\infty .
\]

Let $L\subseteq\N$. For each $l\in L$ fix a bipartite graph
$G_l\subseteq I_l\times J_l$ on countable vertex sets and a weight
$0<\lambda_l\le1$. Extend arrays on the edge sets by zero off the
graphs. Let $Y$ be the completion of the finitely supported arrays
$z=(z_{luv})$ under the norm
\begin{equation}\label{ynorm}
 \begin{aligned}
 b(z)_{lu}&=\lambda_l\Big(\sum_v|z_{luv}|^2\Big)^{1/2},\qquad
 c(z)_{lv}=\lambda_l\Big(\sum_u|z_{luv}|^2\Big)^{1/2},\\
 H(z)&=\left(\sum_{l,u,v}\lambda_l^4|z_{luv}|^2\right)^{1/2},\\
 \|z\|_Y&=\max\{\|z\|_p,\|b(z)\|_p,\|c(z)\|_p,H(z)\}.
 \end{aligned}
\end{equation}
The four terms are called the edge, row, column and global norms.
The last is a single Hilbert norm over \emph{all} levels.
For subsets $S$ of the row set $\mathcal I_L=\{(l,u):l\in L,\ u\in I_l\}$
we use the contractive coordinate projections
\[
 S_l=\{u:(l,u)\in S\},\qquad
 (P_Sz)_{luv}=\one_S(l,u)z_{luv},\qquad
 \|P_Sz\|_Y\le\|z\|_Y .
\]

For a single graph $G$ with weight $\delta$ write $E=E(G,\delta)$.
Then
\begin{equation}\label{norm}
 \|x\|_E=
 \max\left\{\|x\|_p,\ 
 \delta\left(\sum_i\Big(\sum_j |x_{ij}|^2\Big)^{p/2}\right)^{1/p},
 \ \delta\left(\sum_j\Big(\sum_i |x_{ij}|^2\Big)^{p/2}\right)^{1/p},
 \ \delta^2\|x\|_2\right\}.
\end{equation}
Since $p>2$ and $0<\delta\le1$,
\[
   \delta^2\|x\|_2\le\|x\|_{E(G,\delta)}\le\|x\|_2
   \qquad(x\in\ell_2(G)).
\]

The four terms in \eqref{norm} arise by restricting the matrix norm
for a tensor product of two Rosenthal spaces to the entries of $G$
\cite[Section~1]{A}. In \eqref{ynorm}, the global norm $H$ couples the
different levels.

For $M\subseteq\N$ and $d,m\ge1$, set
\begin{align*}
 [M]^d&=\{(i_1,\ldots,i_d)\in M^d:i_1<\cdots<i_d\},\\
 W_d(a)&=\{(a_t,\ldots,a_{t+d-1}):1\le t\le m\},
                                 \qquad a\in[M]^{d+m-1}.
\end{align*}
We call the members of $W_d(a)$ the consecutive $d$-windows of $a$.
Define
\begin{equation}\label{graph}
 G(d,m)=\{(i,(a,j)):a\in[\N]^{d+m-1},\ i\in W_d(a),\ j\in\N\}.
\end{equation}
Every column $(a,j)$ has $m$ entries, and each $a$ occurs in infinitely
many columns. We denote the unit vector at $(i,(a,j))$ by $e_{iaj}$
and its coordinate functional by $e_{iaj}^*$.

We use the parameters
\begin{equation}\label{growth}
 N_n=2^{n^2},\quad \delta_n=N_n^{-1/r},\quad m_n=nN_n,\quad
 d_0=1,\quad d_n=(d_{n-1}+1)m_n .
\end{equation}
Let $G_n=G(d_n,m_n)$ and $E_n=E(G_n,\delta_n)$. Thus
\begin{equation}\label{conditions}
 (\delta_n/\delta_{n-1})^r\le4^{1-n}\ (n\ge2),\qquad
 \delta_n m_n^{1/r}=n^{1/r},\qquad d_l>d_n m_l\ (l>n).
\end{equation}

For $A\subseteq\N$ let $Y_p(A)$ be \eqref{ynorm} for
$(G_n,\delta_n)_{n\in A}$. The coordinate inclusions and restrictions satisfy
\begin{equation}\label{coordinate}
 J_n:E_n\to Y_p(A),\quad D_n:Y_p(A)\to E_n,\quad
 D_nJ_n=\Id_{E_n},\quad \|D_n\|=\|J_n\|=1\quad(n\in A).
\end{equation}

We shall estimate the images of several coordinate vectors at
once by randomizing their signs. The next lemma replaces the
resulting average by a single square function in either $E$ or $Y$.

\begin{lemma}\label{square}
Let $k\in\N$, $z_1,\ldots,z_k\in Y$, and let
$\varepsilon_1,\ldots,\varepsilon_k$ be independent symmetric signs.
For $Z_{luv}=(\sum_{j=1}^k|(z_j)_{luv}|^2)^{1/2}$ we have
\begin{equation}\label{sq}
   \|Z\|_Y
   \le\left(\E\Big\|\sum_{j=1}^k\varepsilon_j z_j\Big\|_Y^p\right)^{1/p}
   \le C_p\|Z\|_Y .
\end{equation}
\end{lemma}
\begin{proof}
Put $S=\sum_j\varepsilon_jz_j$ and let $\mathcal V$ consist of the
four norms in \eqref{ynorm}. For each $\nu\in\mathcal V$, use
the corresponding Hilbert space maps $A_t$ given by the entries,
weighted rows, weighted columns or the full weighted array. Then
\[
 \nu(z)^p=\sum_t\|A_tz\|_2^p,\qquad
 \|A_t Z\|_2^2=\sum_j\|A_tz_j\|_2^2=\E\|A_tS\|_2^2.
\]
Since $p/2>1$, Jensen's inequality and the Hilbert space
Khintchine inequality yield, for each $\nu\in\mathcal V$,
\[
 \nu(Z)^p=\sum_t(\E\|A_t S\|_2^2)^{p/2}
 \le \E\nu(S)^p\le K_p^p\nu(Z)^p .
\]
Taking the maximum for the lower bound and the sum for the upper
bound, we obtain
\begin{align*}
 \|Z\|_Y^p&\le\max_{\nu\in\mathcal V}\E\nu(S)^p
 \le \E\|S\|_Y^p\\
 &\le\sum_{\nu\in\mathcal V}\E\nu(S)^p
 \le 4K_p^p\|Z\|_Y^p .
\end{align*}
This proves \eqref{sq} with $C_p=4^{1/p}K_p$.
\end{proof}

\subsection{Localization of the diagonal}\label{sec:loc}

Let $E=E(G(d,m),\delta)$, $0<\delta\le1$, and let $Y$ be as in
\eqref{ynorm}. Assume that
\[
          |\{u:(u,v)\in G_l\}|<\infty
                  \qquad(l\in L,\ v\in J_l).
\]
In the following localization estimate, $U_i$ depends only on the
source row $i$, and the averaging set $J(a)$ is common to all
retained rows of $W_d(a)$.

\begin{lemma}\label{loc}
Suppose that
\begin{equation}\label{factor}
 T\in\B(E,Y),\quad R\in\B(Y,E),\qquad RT=\Id_E,\quad
 \|T\|\le1,\quad \|R\|\le K .
\end{equation}
Let $C_p$ be as in \eqref{sq}. For $0<\eta<1$ and $0<\tau\le1$ assume
\begin{equation}\label{precision}
 D=C_pK,\qquad D(4^{1/p}\tau^{2/r}+3\delta)\le\eta/2 .
\end{equation}
Set
\[
 x_{iaj}=Te_{iaj},\qquad s_l=(\delta/\lambda_l)^r,\qquad
 B=\tau^{-p}\big\lceil(2D/\eta)^r\big\rceil .
\]
There exist $I_0\subseteq[\N]^d$, $U_i\subseteq\mathcal I_L$
and $J(a)\subseteq\N$ with
\[
 \begin{gathered}
 |[\N]^d\setminus I_0|<\infty,\qquad |U_i|<\infty\quad(i\in I_0),\\
 |J(a)|=N=\lceil(2/\delta^2)^r\rceil\quad(a\in[\N]^{d+m-1})
 \end{gathered}
\]
such that
\begin{align}
 \sup_{i\in I_0}\sum_{l\in L}|(U_i)_l|/s_l&\le B, \label{budget}\\
 \#\{i\in I_0:U_i\cap F\ne\varnothing\}&<\infty
                 \quad(F\subseteq\mathcal I_L,\ |F|<\infty).\label{escape}
\end{align}
For $a\in[\N]^{d+m-1}$ and $i\in W_d(a)\cap I_0$,
\begin{align}
 \sup_{j\in\N} H(x_{iaj})&\le2\delta^2,\label{global}\\
 \frac1{|J(a)|}\sum_{j\in J(a)}
        \Rea e_{iaj}^* R P_{U_i} x_{iaj}&\ge1-\eta .\label{trace}
\end{align}
\end{lemma}
\begin{proof}
We first select the rows for which \eqref{global} holds. In
order to obtain \eqref{escape} as well, we prove the following
stronger assertion. For every finite $F\subseteq\mathcal I_L$,
\begin{equation}\label{avoid}
 \Phi_F(i):=\sup_{a,j:\ i\in W_d(a)}
 \max\{H(x_{iaj}),\|\one_F b(x_{iaj})\|_p\}\le2\delta^2
\end{equation}
for all but finitely many $i$. Otherwise, infinitely many rows
admit a coordinate vector witnessing the failure of
\eqref{avoid}. Each source column meets only $m$ rows. After
choosing finitely many vectors, discard every row meeting one
of their columns. This removes only finitely many rows, so we
can continue and obtain coordinate vectors $e_k$ in distinct
rows and columns. Pass to a subsequence on which the same term
in the maximum exceeds $2\delta^2$. By compactness of bounded
closed sets in the corresponding finite-dimensional space, we
may pass to a further subsequence such that
\[
 \begin{gathered}
 v_k=H(Te_k)\quad(k\ge1)
 \qquad\text{or}\qquad v_k=\one_F b(Te_k)\quad(k\ge1),\\
 v_k\to v,\qquad 2\delta^2\le\|v\|_p\le1 .
 \end{gathered}
\]
For $s\ge1$, put $Z_s=(\sum_{k=1}^s|Te_k|^2)^{1/2}$.
By \eqref{sq}, $\|T\|\le1$ and \eqref{norm},
\begin{align*}
 \left\|\left(s^{-1}\sum_{k=1}^s v_k^2\right)^{1/2}\right\|_p
 &\le s^{-1/2}\|Z_s\|_Y
 \byeq{sq}{\le} s^{-1/2}\Big(\E\Big\|\sum_{k=1}^s\varepsilon_k e_k\Big\|_E^p\Big)^{1/p}\\
 &=\max\{s^{-1/r},\delta^2\}.
\end{align*}
Since $v_k\to v$ in a fixed finite-dimensional space and all
coordinates are nonnegative, the coordinatewise Ces\`aro limits give
\[
 2\delta^2\le\|v\|_p
 =\lim_{s\to\infty}\Big\|\Big(s^{-1}\sum_{k=1}^s v_k^2\Big)^{1/2}\Big\|_p
 \le\delta^2 ,
\]
a contradiction.

Write $I_0=\{i:\Phi_\varnothing(i)\le2\delta^2\}=\{i_1,i_2,\ldots\}$
and choose finite sets $\varnothing=F_0\subseteq F_1\subseteq\cdots$
with $\bigcup_s F_s=\mathcal I_L$. Put
\[
 s(i_k)=\max\{0\le s\le k:\Phi_{F_s}(i_k)\le2\delta^2\},
 \qquad F(i_k)=F_{s(i_k)} .
\]
By \eqref{avoid}, $s(i_k)\to\infty$. Thus $U_i\cap F(i)=\varnothing$
will imply \eqref{escape}.

We next choose the same set $J(a)$ for every row of a fixed
$a\in[\N]^{d+m-1}$. More precisely, we require that for every
$i\in W_d(a)$,
\begin{equation}\label{rms}
 Z_{ia}=\left(N^{-1}\sum_{j\in J(a)}|x_{iaj}|^2\right)^{1/2},
 \qquad \max\{\|Z_{ia}\|_p,\|c(Z_{ia})\|_p\}\le\delta^2 .
\end{equation}
Let $Q_t$ retain the first $t$ target columns in a fixed enumeration,
with $Q_0=0$. Each $Q_t$ has finite rank. Since $E$ has an equivalent
Hilbert norm by \eqref{norm},
\[
 e_{iaj}\xrightarrow[j\to\infty]{w}0,\qquad
 \max_{i\in W_d(a)}\|Q_t x_{iaj}\|_Y\xrightarrow[j\to\infty]{}0,\qquad
 Q_tz\xrightarrow[t\to\infty]{}z\quad(z\in Y).
\]
The maximum is over a finite set of source rows. Thus one
choice of $j_k$ can make the head small for all of them, and
a subsequent single choice of $t_k$ can make all tails small.
Starting with $j_0=t_0=0$, choose $j_k>j_{k-1}$ and then $t_k>t_{k-1}$
for $1\le k\le N$ so that
\[
 \max_{i\in W_d(a)}\|Q_{t_{k-1}}x_{iaj_k}\|_Y\le\delta^2/4,
 \qquad
 \max_{i\in W_d(a)}\|(\Id-Q_{t_k})x_{iaj_k}\|_Y\le\delta^2/4 .
\]
Consequently
\[
 y_{ik}=(Q_{t_k}-Q_{t_{k-1}})x_{iaj_k},\qquad
 \|y_{ik}\|_Y\le1,\qquad\|x_{iaj_k}-y_{ik}\|_Y\le\delta^2/2 .
\]
For $J(a)=\{j_1,\ldots,j_N\}$ and $\nu=\|\cdot\|_p$ or
$\nu=\|c(\cdot)\|_p$, disjointness of the column supports and
Minkowski's inequality in $\ell_{p/2}$ give
\begin{align*}
 \nu(Z_{ia})&\le
 N^{-1/2}\left(\sum_k\nu(y_{ik})^p\right)^{1/p}
 +\left(N^{-1}\sum_k\nu(x_{iaj_k}-y_{ik})^2\right)^{1/2}\\
 &\le N^{-1/r}+\delta^2/2\le\delta^2 .
\end{align*}

It remains to choose $U_i$ independently of $a$.
Fix $i\in I_0$. For each $a$ with $i\in W_d(a)$ put
$g_a=b(Z_{ia})$. Applying \eqref{sq} to a single source row yields
\[
 \|Z_{ia}\|_Y\le N^{-1/2}
 \Big(\E\Big\|\sum_{j\in J(a)}\varepsilon_j e_{iaj}\Big\|_E^p\Big)^{1/p}
 =\max\{N^{-1/r},\delta\}=\delta .
\]
Since $g_a^2=N^{-1}\sum_{j\in J(a)}b(x_{iaj})^2$,
\eqref{avoid} and Minkowski's inequality in $\ell_{p/2}$ give
\begin{equation}\label{profile}
 \|g_a\|_p\le\delta,\qquad \|\one_{F(i)}g_a\|_p\le2\delta^2,\qquad
 \left(\sum_{l,u}\lambda_l^2g_a(l,u)^2\right)^{1/2}
     =H(Z_{ia})\le 2\delta^2 .
\end{equation}

Define a finitely additive signed measure by
\[
 \mu_a(S)=N^{-1}\sum_{j\in J(a)}\Rea e_{iaj}^* RP_S x_{iaj}
 \qquad(S\subseteq\mathcal I_L).
\]
Then $\mu_a(\mathcal I_L)=1$ by \eqref{factor}. For distinct $a_1,\ldots,a_k$ with
$i\in\bigcap_{b=1}^k W_d(a_b)$ and $S_b\subseteq\mathcal I_L$, we claim
\begin{equation}\label{average}
  \frac1k\left|\sum_{b=1}^k\mu_{a_b}(S_b)\right|
 \le C_p K\max\left\{
   \frac{1}{\delta\sqrt k}
   \left\|\left(\sum_{b=1}^k\one_{S_b}g_{a_b}^2\right)^{1/2}\right\|_p,
   2\delta\right\}.
\end{equation}
To prove \eqref{average}, let $\varepsilon_{bj}$ be independent signs and put
\[
 y=\sum_{b=1}^k\sum_{j\in J(a_b)}
            \varepsilon_{bj}P_{S_b} x_{i a_b j},\qquad
 f=\sum_{b=1}^k\sum_{j\in J(a_b)}
            \varepsilon_{bj} e_{i a_b j}^* .
\]
The row term of \eqref{norm} gives $\|f\|_{E^*}\le\sqrt{kN}/\delta$.
Since $\E(\varepsilon_{bj}\varepsilon_{b'j'})=0$ whenever
$(b,j)\ne(b',j')$, we obtain
\[
 \begin{aligned}
 N\left|\sum_b\mu_{a_b}(S_b)\right|
 &=\left|\E\Rea f(Ry)\right|\\
 &\le \|R\|\,\E\big(\|f\|_{E^*}\|y\|_Y\big)
 \le \frac{K\sqrt{kN}}{\delta}(\E\|y\|_Y^p)^{1/p}.
 \end{aligned}
\]
By \eqref{sq}, using $\sum_{j\in J(a_b)}|x_{i a_b j}|^2
=N Z_{ia_b}^2$ for each $b$,
\[
  (\E\|y\|_Y^p)^{1/p}\le C_p\sqrt N\,\|Z\|_Y,\qquad
  Z=\left(\sum_{b=1}^k|P_{S_b}Z_{ia_b}|^2\right)^{1/2}.
\]
By \eqref{rms}, \eqref{profile}, and Minkowski's inequality,
\[
 b(Z)^2=\sum_{b=1}^k\one_{S_b}g_{a_b}^2,\qquad
 \max\{\|Z\|_p,\|c(Z)\|_p,H(Z)\}\le 2\delta^2\sqrt k .
\]
Combining these bounds and dividing by $kN$ gives \eqref{average}.

We now apply \eqref{average} to a single tuple $a$. To isolate the
rows on which $g_a$ is large, put
\[
                 V_a=\{(l,u):g_a(l,u)\ge\tau\delta s_l^{-1/p}\}.
\]
Since $s_l^{-(p-2)/p}=(\lambda_l/\delta)^2$, \eqref{profile} gives
\begin{align*}
 \sum_l |(V_a)_l|/s_l
    &\le (\tau\delta)^{-p}\|g_a\|_p^p\le\tau^{-p},\\
 \|\one_{V_a^c}g_a\|_p^p
    &\le (\tau\delta)^{p-2}\delta^{-2}
                       \sum_{l,u}\lambda_l^2g_a(l,u)^2
       \le4\tau^{p-2}\delta^p .
\end{align*}
Choose a finite set $V'_a\subseteq V_a$ with
$\|\one_{V_a\setminus V'_a}g_a\|_p\le\delta^2$ and put
$D_a=V'_a\setminus F(i)$. By \eqref{profile},
\[
 \|\one_{D_a^c}g_a\|_p
 \le 4^{1/p}\tau^{2/r}\delta+3\delta^2 .
\]
Consequently \eqref{average} with $k=1$ and \eqref{precision} yield
\begin{equation}\label{small}
              |\mu_a(S)|\le\eta/2\qquad (S\subseteq D_a^c).
\end{equation}
For every $U\supseteq D_a$, finite additivity gives
\[
 U^c\subseteq D_a^c
 \quad\byeq{small}{\Longrightarrow}\quad
 |1-\mu_a(U)|=|\mu_a(U^c)|\le\eta/2 .
\]
This uses only the bound on subsets of $D_a^c$, since $\mu_a$
is a signed measure.

Finally, let $U^{(0)}=\varnothing$. If there exists $a_b$ with
$i\in W_d(a_b)$ and $\mu_{a_b}(U^{(b-1)})<1-\eta$, put
\[
 S_b=D_{a_b}\setminus U^{(b-1)},\qquad
 U^{(b)}=U^{(b-1)}\cup D_{a_b}.
\]
By additivity and \eqref{small},
\begin{align*}
 \mu_{a_b}(S_b)
 &=1-\mu_{a_b}(U^{(b-1)})-\mu_{a_b}((U^{(b)})^c)>\eta/2,\\
 \mu_{a_b}(U^{(j)})
 &=1-\mu_{a_b}((U^{(j)})^c)\ge1-\eta/2
                      \qquad(j\ge b)
\end{align*}
whenever $U^{(j)}$ is defined. Thus the selected $a_b$ are distinct.
The sets $S_b$ added in the first $k$ steps are disjoint, so
\[
 \left\|\left(\sum_b\one_{S_b}g_{a_b}^2\right)^{1/2}\right\|_p^p
 \le \sum_b\|g_{a_b}\|_p^p\le k\delta^p .
\]
Applying \eqref{average} to these $k$ sets and using \eqref{precision}, we get
\[
 \eta/2<D\max\{k^{-1/r},2\delta\},\qquad
 2D\delta\le\eta/3,\qquad k<(2D/\eta)^r .
\]
Hence the procedure terminates after $k$ steps with $U_i=U^{(k)}$ and
\[
 U_i\cap F(i)=\varnothing,\qquad
 \sum_l |(U_i)_l|/s_l\le k\tau^{-p}\le B,\qquad
 \inf_{a:\,i\in W_d(a)}\mu_a(U_i)\ge1-\eta .
\]
This proves \eqref{budget}, \eqref{escape}, and \eqref{trace}.
The choice of $I_0$ gives \eqref{global}.
\end{proof}

\subsection{A counting lemma for overlapping tuples}\label{sec:ram}

To pass from the individual row bound \eqref{budget} to a simultaneous
estimate on $W_d(a)$, we use the infinite Ramsey theorem \cite{Ram}.

\begin{lemma}\label{hom}
Let $d,m\in\N$, $H\in\Ainf$, and let $f:[H]^d\to S$ be any map.
There exists $H'\in[H]^\infty$ such that
\[
 |f([H']^d)|=1
 \quad\text{or}\quad
 \forall a\in[H']^{d+m-1}\qquad |f(W_d(a))|=m .
\]
\end{lemma}
\begin{proof}
For $x\in[H]^{d+h}$ and $1\le h<m$ put
\[
 \chi_h(x)=\one_{\{f(x_1,\ldots,x_d)=f(x_{1+h},\ldots,x_{d+h})\}} .
\]
Apply Ramsey's theorem successively to the finitely many
colorings $\chi_h$. We obtain $H'\in[H]^\infty$ on which each
$\chi_h$ is constant. If all these constants are zero, two
windows whose starting positions differ by $h$ have distinct
images for every $1\le h<m$. Otherwise, fix $h$ such that
$\chi_h\equiv1$ and put $q=\lceil d/h\rceil$. For
$x\in[H']^{d+qh}$,
\[
 i_j=(x_{1+jh},\ldots,x_{d+jh})\quad(0\le j\le q)
 \quad\Longrightarrow\quad f(i_0)=\cdots=f(i_q).
\]
Given $i,i'\in[H']^d$, take $y\in[H']^{qh}$ with $y_1>\max\{i_d,i'_d\}$.
Since $qh\ge d$, applying this identity to $(i,y)$ and $(i',y)$ gives
\[
 f(i)=f(y_{qh-d+1},\ldots,y_{qh})=f(i').\qedhere
\]
\end{proof}

At level $l$ the target graph is $G(D_l,M_l)$. Write $u\sim_l v$
for incidence and $\pi_l(u)=u$ for the row tuple. The next
lemma selects a tuple $a$ for which the sets $U_i$, $i\in W_d(a)$,
are pairwise disjoint and satisfy a uniform incidence bound at
each target level.

\begin{lemma}\label{ram}
Let $d,m\in\N$ and $I_0\subseteq[\N]^d$. Suppose
\[
 |[\N]^d\setminus I_0|<\infty,\qquad
 B\ge1,\quad s_l>0,\quad D_l>dM_l\quad(l\in L).
\]
If the finite sets $U_i\subseteq\mathcal I_L$, $i\in I_0$, satisfy
\eqref{budget} and \eqref{escape}, there exists $a\in[\N]^{d+m-1}$
such that $W=W_d(a)$ satisfies
\begin{align}
 W&\subseteq I_0,\qquad U_i\cap U_{i'}=\varnothing
                           \quad(i,i'\in W,\ i\ne i'),\label{disjoint}\\
 \sum_{i\in W}\#\{u\in (U_i)_l:u\sim_l v\}
               &\le (2B+1)s_l\qquad(l\in L,\ v\in J_l).\label{hits}
\end{align}
\end{lemma}
\begin{proof}
We first prove \eqref{disjoint}. Choose $H\in\Ainf$ with
$[H]^d\subseteq I_0$ so that, for $i,i'\in[H]^d$,
\begin{equation}\label{under}
 i_d\ne i'_d\quad\Longrightarrow\quad
 \pi_l((U_i)_l)\cap\pi_l((U_{i'})_l)=\varnothing\quad(l\in L).
\end{equation}
Indeed, discard an initial segment of $\N$ containing all entries of
the exceptional tuples. Given a finite initial choice $H_0$, take the
next element $h$ of $H$ from the remaining tail so that
\[
 F=\bigcup_{i\in[H_0]^d}U_i,\qquad
 h>\max\big(\{0\}\cup H_0\cup
          \{i_d:i\in I_0,\ U_i\cap F\ne\varnothing\}\big).
\]
Indeed, $F$ is finite and hence only finitely many $i\in I_0$
meet the condition $U_i\cap F\ne\varnothing$ by \eqref{escape}.
For each new tuple ending in $h$ the set $U_i$ therefore misses
all previously chosen sets. This proves \eqref{under}. Since
distinct windows have distinct last entries, we obtain
\eqref{disjoint} for every $a\in[H]^{d+m-1}$. We retain the notation
$H$ after passing to infinite subsets.

Next, we prove \eqref{hits} outside a finite set of levels.
For $i\in[H]^d$ put
\[
 \alpha_i(l)=|(U_i)_l|/s_l,\qquad
 \{l:\alpha_i(l)\ge1/m\}=\{l_1(i)<\cdots<l_{k(i)}(i)\}.
\]
By \eqref{budget}, $k(i)\le Bm$ and $m\alpha_i(l)\le Bm$.
Each rounded value is a multiple of $1/m$ not exceeding
$\lceil mB\rceil/m$. Thus the length and rounded values form a
finite coloring, even though the indices of the levels can be
arbitrarily large. Ramsey's theorem gives constants
$k,b_1,\ldots,b_k$ on a further infinite subset such that
\[
 k(i)=k,\qquad \frac{\lceil m\alpha_i(l_t(i))\rceil}{m}=b_t
 \quad(1\le t\le k),\qquad \sum_{t=1}^k b_t\le B+k/m\le2B .
\]
Apply Lemma~\ref{hom} successively to $l_1,\ldots,l_k$ and put
\[
 L_0=\{l\in L:l_t([H]^d)=\{l\}\ \text{for some }1\le t\le k\}.
\]
For $l\notin L_0$ and $a\in[H]^{d+m-1}$ we have
$\#\{i\in W_d(a):l_t(i)=l\}\le1$ for each $t$. Hence
\begin{align*}
 \sum_{i\in W_d(a)}\#\{u\in(U_i)_l:u\sim_l v\}
 &\le s_l\sum_{i\in W_d(a)}\alpha_i(l)\\
 &\le s_l\Big(\sum_{t=1}^k b_t
          \sum_{i\in W_d(a)}\one_{\{l_t(i)=l\}}+m/m\Big)
 \le(2B+1)s_l .
\end{align*}

Finally, fix $l\in L_0$ and write $D=D_l$, $M=M_l$. Fix once
and for all an enumeration of its countable row set and list
each $(U_i)_l$ in that order. Since
$|(U_i)_l|\le Bs_l$, Ramsey's theorem allows us to write
\[
           (U_i)_l=\{u_1(i),\ldots,u_e(i)\},\qquad e\le Bs_l ,
\]
with $e$ independent of $i$. For each $1\le t_0\le e$ let
$w(i)=\pi_l(u_{t_0}(i))$. We claim that
\[
 \sum_{i\in W_d(a)}\one_{\{w(i)\sim_l v\}}\le1
       \qquad(a\in[H]^{d+m-1},\ v\in J_l)
\]
after a further restriction of $H$. For $1\le h<m$, $0<|t|<M$,
$x\in[H]^{d+h}$ and $i=(x_1,\ldots,x_d)$,
$i'=(x_{1+h},\ldots,x_{d+h})$, color $x$ according to whether
\begin{equation}\label{shift}
       w(i)_{b+t}=w(i')_b\qquad(1\le b,b+t\le D).
\end{equation}

Ramsey's theorem makes each of these finitely many colorings
constant on a common infinite subset, still denoted by $H$.
Suppose that for some $(h,t)$, \eqref{shift} holds for every $x$.
With $q=\lceil d/h\rceil$ we have $q|t|\le d(M-1)<D$.
Choose $b$ with $1\le b,b+qt\le D$. Using the tuples $i_j$ in
the proof of Lemma~\ref{hom} gives
\[
 w(i_0)_{b+qt}=w(i_1)_{b+(q-1)t}=\cdots=w(i_q)_b .
\]
As in Lemma~\ref{hom}, a common last tuple forces $w(i)_{b+qt}$
to be constant on $[H]^d$. Yet if $t>0$, strict increase gives
\[
 \begin{cases}
 w(i')_k=w(i)_{k+t}>w(i)_k,& k\le D-t,\\
 w(i')_k>w(i')_{D-t}=w(i)_D\ge w(i)_k,& k>D-t .
 \end{cases}
\]
If $t<0$, exchanging $i$ and $i'$ gives $w(i')_k<w(i)_k$ for all
$k$. Either conclusion contradicts constancy at $k=b+qt$.

Now let $i,i'$ be distinct windows of $a\in[H]^{d+m-1}$, in
their order of occurrence. If $w(i)$ and $w(i')$ both meet
$v=(a',j')$, then for some
$1\le s,s'\le M$,
\[
 w(i)_b=a'_{s+b-1},\qquad w(i')_b=a'_{s'+b-1}
                         \quad(1\le b\le D).
\]
By \eqref{under}, $s\ne s'$. Let $h$ be the distance between
the starting positions of $i$ and $i'$ in $a$, and set $t=s'-s$.
Then $1\le h<m$ and $0<|t|<M$. The displayed identities give
\eqref{shift}, a contradiction. This proves the claim.
After the finitely many restrictions for all $l\in L_0$ and all
$t_0$, choose any $a\in[H]^{d+m-1}$. For $l\in L_0$ we conclude that
\[
 \sum_{i\in W_d(a)}\#\{u\in(U_i)_l:u\sim_l v\}
 =\sum_{t_0=1}^e\sum_{i\in W_d(a)}\one_{\{u_{t_0}(i)\sim_l v\}}
 \le e\le Bs_l .\qedhere
\]
\end{proof}

\subsection{Factorization estimates and complemented embeddings}\label{sec:sep}

For $A\in\Ainf$ and $n\in\N$ define
\[
 \gamma_n(A)=\inf\{\|R\|\|T\|: T:E_n\to Y_p(A),\ R:Y_p(A)\to E_n,\
                                          RT=\Id_{E_n}\}.
\]
For $n\in A$ we have $\gamma_n(A)=1$ by \eqref{coordinate}.

We now combine the localization and counting lemmas. When
$n\notin A$, we test a factorization $RT=\Id_{E_n}$ through
$Y_p(A)$ on a single column of $E_n$ to obtain a lower bound
for $\|R\|\|T\|$ that grows with $n$.

\begin{proposition}\label{quant}
There exists $n_0=n_0(p)\in\N$ such that
\begin{equation}\label{sharp}
 \inf_{\substack{A\in\Ainf\\n\notin A}}\gamma_n(A)
       \ge\tfrac12 n^{1/r}\qquad(n\ge n_0).
\end{equation}
\end{proposition}

\begin{proof}
First, fix $A\in\Ainf$ and $n\notin A$. Consider a factorization
$RT=\Id_{E_n}$ through $Y_p(A)$ and normalize $\|T\|=1$.
We may assume $\|R\|\le K=n^{1/r}$, since larger norms already
satisfy the bound. Put
\[
 \begin{gathered}
 (d,m,\delta)=(d_n,m_n,\delta_n),\qquad
 \lambda_l=\delta_l,\qquad s_l=(\delta/\delta_l)^r=N_l/N_n,\\
 \eta=1/2,\qquad\tau=1/n,\qquad D=C_pK .
 \end{gathered}
\]
By \eqref{growth},
\[
 \begin{aligned}
 D(4^{1/p}\tau^{2/r}+3\delta)
       &\lesssim_p n^{1/r}(n^{-2/r}+2^{-n^2/r})=o(1),\\
 B=\tau^{-p}\big\lceil(2D/\eta)^r\big\rceil
       &\lesssim_p n^{p+1} .
 \end{aligned}
\]
Thus \eqref{precision} holds for all sufficiently large $n$.
For the sets $U_i$ given by Lemma~\ref{loc} we have
\[
 B s_l\le B4^{1-n}=o(1)\quad(l\in A,\ l<n),\qquad
 (2B+1)^{1/r}\delta\to0 .
\]
Thus \eqref{budget} and $n\notin A$ give
\[
 |(U_i)_l|\le Bs_l<1\quad(l\in A,\ l<n),\qquad
 U_i\subseteq\mathcal I_L,\quad L=\{l\in A:l>n\}.
\]
The restrictions to $L$ satisfy \eqref{budget} and \eqref{escape}.
By \eqref{conditions}, $d_l>d_nm_l$ for $l\in L$.

Next, apply Lemma~\ref{ram} with $(D_l,M_l)=(d_l,m_l)$ to obtain
$W=W_d(a)$ satisfying \eqref{disjoint} and \eqref{hits}. Since
$J(a)$ is common to all $i\in W$, \eqref{trace} gives
\[
 \max_{j\in J(a)}\sum_{i\in W}\Rea e_{iaj}^* RP_{U_i}x_{iaj}
 \ge \frac{1}{|J(a)|}\sum_{j\in J(a)}
         \sum_{i\in W}\Rea e_{iaj}^* RP_{U_i}x_{iaj}
 \overset{\eqref{trace}}{\ge}(1-\eta)m .
\]
Fix a maximizing $j$ and put $z_i=P_{U_i}x_{iaj}$,
$z=\sum_{i\in W}\varepsilon_i z_i$. By \eqref{disjoint},
\eqref{global} and $\|z_i\|_{Y_p(A)}\le1$,
\begin{align*}
 \|z\|_p^p&=\sum_{i\in W}\|z_i\|_p^p\le m,\qquad
 \|b(z)\|_p^p=\sum_{i\in W}\|b(z_i)\|_p^p\le m,\\
 H(z)^2&=\sum_{i\in W}H(z_i)^2\le4\delta^4m .
\end{align*}
By \eqref{hits}, $\#\{u:z_{luv}\ne0\}\le(2B+1)s_l$.
H\"older's inequality therefore gives
\begin{align*}
 \|c(z)\|_p^p
   &\le \sum_{l,v}\delta_l^p ((2B+1)s_l)^{p/r}
                               \sum_u|z_{luv}|^p\\
   &=(2B+1)^{p/r}\delta^p\|z\|_p^p .
\end{align*}
Finally, let $f=\sum_{i\in W}\varepsilon_i e_{iaj}^*$. The column
term of \eqref{norm} gives
\[
 |f(x)|\le\sqrt m\Big(\sum_{i\in W}|e_{iaj}^*x|^2\Big)^{1/2}
                \le\delta^{-1}\sqrt m\,\|x\|_{E_n}.
\]
Averaging over independent symmetric signs yields
\begin{align*}
 (1-\eta)m
 &\le\sum_{i\in W}\Rea e_{iaj}^*Rz_i=\E\Rea f(Rz)\\
 &\le\frac{\|R\|\sqrt m}{\delta}
 \max\{m^{1/p},(2B+1)^{1/r}\delta m^{1/p},2\delta^2\sqrt m\}.
\end{align*}
We compare the last two terms in the maximum with $m^{1/p}$.
Since $\delta m^{1/r}=n^{1/r}$, their respective ratios are
\[
 (2B+1)^{1/r}\delta,\qquad
 2\delta^2m^{1/r}=2\delta n^{1/r}.
\]
Both ratios tend to zero uniformly in $A$. Hence the maximum
equals $m^{1/p}$ for all sufficiently large $n$. Recalling
$\eta=1/2$ and $\|T\|=1$, we obtain
\[
 \frac12=1-\eta\le\frac{\|R\|}{\delta m^{1/r}}
 =\frac{\|R\|\|T\|}{n^{1/r}} .
\]
The normalization preserves the product $\|R\|\|T\|$.
Taking the infimum over all factorizations and then over all
$A\in\Ainf$ with $n\notin A$ proves \eqref{sharp}.
\end{proof}

The growing lower bound rules out infinitely many missing
levels. To prove the converse, we shall absorb the finitely
many exceptional levels into a single Hilbertian level.

\begin{corollary}\label{order}
For $A,B\in\Ainf$,
\begin{align*}
 Y_p(A)\comp Y_p(B)&\quad\Longleftrightarrow\quad A\subseteq^*B,\\
 Y_p(A)\simeq Y_p(B)&\quad\Longleftrightarrow\quad A=^*B .
\end{align*}
\end{corollary}
\begin{proof}
Suppose that $RT=\Id_{Y_p(A)}$, where $T:Y_p(A)\to Y_p(B)$ and
$R:Y_p(B)\to Y_p(A)$. For $n\in A$ we have
$(D_nR)(TJ_n)=\Id_{E_n}$ by \eqref{coordinate}. Hence, for
$n\in A\setminus B$ with $n\ge n_0(p)$,
\[
 \tfrac12 n^{1/r}\overset{\eqref{sharp}}{\le}\gamma_n(B)
 \le\|D_nR\|\|TJ_n\|\byeq{coordinate}{\le}\|R\|\|T\|.
\]
In particular,
\[
 A\setminus B\subseteq
 \big\{n\in\N:n<n_0(p)\ \text{or}\ n\le(2\|R\|\|T\|)^r\big\},
\]
so $A\subseteq^* B$.

Conversely, assume $A\subseteq^*B$. Each level is
isomorphic to $\ell_2$ by \eqref{norm}. For $C\in\Ainf$, finite
$F\subseteq\N$ and $k\in C$, put $D=\{k\}\cup(F\setminus C)$.
For arrays supported on these finitely many levels, \eqref{ynorm}
gives
\[
 \Big(\min_{l\in D}\delta_l^2\Big)\|z\|_2
       \le \|z\|_{Y_p(D)}\le \|z\|_2 .
\]
The lower estimate follows from the global term and the upper
estimate from $p>2$ and $\delta_l\le1$. Thus
$Y_p(D)\simeq\ell_2\simeq E_k$.
Contractivity of the coordinate projections gives
\begin{align*}
 Y_p(C\cup F)&\simeq Y_p(C\setminus\{k\})\oplus_\infty Y_p(D)\\
 &\simeq Y_p(C\setminus\{k\})\oplus_\infty E_k\simeq Y_p(C).
\end{align*}
Taking $C=A\cap B$ and $F=A\setminus B$, we get
\[
 Y_p(A)\simeq Y_p(A\cap B)\comp Y_p(B).
\]
Finally, the finite-level argument and the first equivalence give
\begin{align*}
 A=^*B &\ \Longrightarrow\
 Y_p(A)\simeq Y_p(A\cap B)\simeq Y_p(B),\\
 Y_p(A)\simeq Y_p(B)
 &\ \Longrightarrow\ A\subseteq^*B,\ B\subseteq^*A
 \ \Longrightarrow\ A=^*B .\qedhere
\end{align*}
\end{proof}

\raggedbottom
\Needspace{6\baselineskip}
\bigskip
{\centering\scshape AI Declaration\par}
\nobreak\medskip
\noindent
During the preparation of this work, the authors used GPT-6.2 Astra to
assist with language editing and the refinement of mathematical arguments.
The authors take full responsibility for the content of this paper.
\par


\begin{thebibliography}{99}

\bibitem{Ac}
A. Acuaviva, \emph{On complemented subspaces of $L_1[0,1]$},
\href{https://arxiv.org/abs/2609.17283}{arXiv:2609.17283} (2026).

\bibitem{A}
D. E. Alspach, \emph{Tensor products and independent sums of
$\mathcal L_p$-spaces, $1<p<\infty$}, Mem. Amer. Math. Soc.
\textbf{138} (1999), no.~660, viii+77~pp.

\bibitem{AB}
J. L. Ansorena and G. Bello, \emph{Mutually non isomorphic
mixed-norm Lebesgue spaces}, J. Funct. Anal. \textbf{290} (2026),
no.~9, Paper No.~111384.

\bibitem{BCFW}
K. Beanland, R. M. Causey, D. Freeman, and B. Wallis,
\emph{Classes of operators determined by ordinal indices},
J. Funct. Anal. \textbf{271} (2016), 1691--1746.

\bibitem{Bonami}
A. Bonami, \emph{\'Etude des coefficients de Fourier des fonctions
de $L^p(G)$}, Ann. Inst. Fourier (Grenoble) \textbf{20} (1970),
no.~2, 335--402.

\bibitem{BRS}
J. Bourgain, H. P. Rosenthal, and G. Schechtman,
\emph{An ordinal $L^p$-index for Banach spaces, with application to
complemented subspaces of $L^p$}, Ann. of Math. (2) \textbf{114}
(1981), 193--228.

\bibitem{Bur}
D. L. Burkholder, \emph{Martingale transforms},
Ann. Math. Statist. \textbf{37} (1966), 1494--1504.

\bibitem{Causey}
R. M. Causey, \emph{Szlenk and $w^*$-dentability indices of $C(K)$},
J. Math. Anal. Appl. \textbf{447} (2017), 834--845.

\bibitem{CauseyHull}
R. M. Causey, \emph{The Szlenk index of injective tensor products
and convex hulls}, J. Funct. Anal. \textbf{272} (2017), 3375--3409.

\bibitem{DU}
J. Diestel and J. J. Uhl, Jr., \emph{Vector Measures},
Math. Surveys, vol.~15, Amer. Math. Soc., Providence, RI, 1977.

\bibitem{DJS}
D. Dosev, W. B. Johnson, and G. Schechtman,
\emph{Commutators on $L_p$, $1\le p<\infty$},
J. Amer. Math. Soc. \textbf{26} (2013), 101--127.

\bibitem{DK}
S. Dutta and D. Khurana, \emph{Ordinal indices of small subspaces of
$L_p$}, Mediterr. J. Math. \textbf{13} (2016), 1117--1125.

\bibitem{HOS}
R. Haydon, E. Odell, and T. Schlumprecht, \emph{Small subspaces
of $L_p$}, Ann. of Math. (2) \textbf{173} (2011), 169--209.

\bibitem{HK}
F. L. Hern\'andez and N. J. Kalton, \emph{Subspaces of
rearrangement-invariant spaces}, Canad. J. Math. \textbf{48}
(1996), 794--833.

\bibitem{JS08}
W. B. Johnson and G. Schechtman, \emph{Multiplication operators on
$L(L_p)$ and $\ell_p$-strictly singular operators},
J. Eur. Math. Soc. \textbf{10} (2008), 1105--1119.

\bibitem{JS21}
W. B. Johnson and G. Schechtman, \emph{The number of closed
ideals in $L(L_p)$}, Acta Math. \textbf{227} (2021), 103--113.

\bibitem{KM}
K. Konstantos and P. Motakis, \emph{Orthogonal factors of operators
on the Rosenthal $X_{p,w}$ spaces and the Bourgain--Rosenthal--Schechtman
$R_\omega^p$ space}, J. Funct. Anal. \textbf{288} (2025), no.~5,
Paper No.~110802.

\bibitem{KMS}
K. Konstantos, P. Motakis, and T. Speckhofer,
\emph{Bourgain--Rosenthal--Schechtman spaces in re\-arrange\-ment-invariant
and Hardy spaces}, \href{https://arxiv.org/abs/2610.13833}{arXiv:2610.13833}
(2026).

\bibitem{KR}
M. A. Krasnosel'ski\u{\i} and Ya. B. Ruticki\u{\i},
\emph{Convex Functions and Orlicz Spaces}, translated from the Russian
by L. F. Boron, P. Noordhoff, Groningen, 1961.

\bibitem{LMMS}
R. Lechner, P. Motakis, P. F. X. M\"uller, and T. Schlumprecht,
\emph{Multipliers on bi-parameter Haar system Hardy spaces},
Math. Ann. \textbf{390} (2024), 5669--5752.

\bibitem{LR}
J. Lindenstrauss and H. P. Rosenthal, \emph{The $\mathcal L_p$ spaces},
Israel J. Math. \textbf{7} (1969), 325--349.

\bibitem{Ram}
F. P. Ramsey, \emph{On a problem of formal logic},
Proc. London Math. Soc. (2) \textbf{30} (1930), 264--286.

\bibitem{Rosendal}
C. Rosendal, \emph{Incomparable, non-isomorphic and minimal
Banach spaces}, Fund. Math. \textbf{183} (2004), 253--274.

\bibitem{R}
H. P. Rosenthal, \emph{On the subspaces of $L^p$ $(p>2)$ spanned
by sequences of independent random variables}, Israel J. Math.
\textbf{8} (1970), 273--303.

\bibitem{Rosl}
H. P. Rosenthal, \emph{A characterization of Banach spaces containing
$\ell^1$}, Proc. Natl. Acad. Sci. U.S.A. \textbf{71} (1974), 2411--2413.

\bibitem{Tal}
M. Talagrand, \emph{The three-space problem for $L^1$},
J. Amer. Math. Soc. \textbf{3} (1990), 9--29.

\bibitem{Zheng}
B. Zheng, \emph{Operators on $L_p$ $(2<p<\infty)$ which factor
through $X_p$}, J. Funct. Anal. \textbf{273} (2017), 782--798.

\end{thebibliography}
\end{document}